\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1.03in,headheight=16pt,headsep=17pt,footskip=29pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype,enumitem}
\usepackage{xcolor,fancyhdr,needspace,bm,mathrsfs,booktabs}
\definecolor{ink}{HTML}{182D43}
\definecolor{sea}{HTML}{006164}
\definecolor{pale}{HTML}{E4F1F0}
\definecolor{sand}{HTML}{F5E8DE}
\usepackage[hypertexnames=false,bookmarksnumbered=true,colorlinks=true,urlcolor=sea,citecolor=sea,linkcolor=sea,
 pdfencoding=auto,psdextra,
 pdftitle={The set of partially mixing IETs has full Hausdorff dimension},
 pdfsubject={Dynamical systems and ergodic theory},
 pdfkeywords={interval exchanges, partial mixing, partial rigidity, Hausdorff dimension, Rauzy induction, translation surfaces},
 pdfauthor={Sohail Farhangi (submitting contributor)}]{hyperref}
\renewcommand{\sectionmark}[1]{\markright{\S\thesection}}
\renewcommand{\subsectionmark}[1]{}
\setlist{itemsep=3pt,topsep=5pt,leftmargin=1.8em}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\allowdisplaybreaks[2]
\theoremstyle{plain}
\newtheorem{thm}[theorem]{Theorem}
\newtheorem{lem}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}

\theoremstyle{remark}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\makeatletter
\renewcommand{\@maketitle}{%
  \begingroup\centering
  {\LARGE\@title\par}
  \vspace{8pt}
  {\large\@author\par}
  \vspace{2pt}
  {\small\sffamily\bfseries\color{sea}100\% AI generated\par}
  \vspace{2pt}
  {\small Submitting contributor\enspace$\cdot$\enspace\@date\par}
  \endgroup
  \vspace{4pt}}
\makeatother
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\Z}{\mathbb Z}

\newcommand{\E}{\mathbb E}

\newcommand{\ind}{\mathbf 1}
\newcommand{\p}{\mathbb P}

\newcommand{\dist}{\operatorname{dist}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\diam}{\operatorname{diam}}

\newcommand{\id}{\mathrm{Id}}
\newcommand{\dH}{\dim_{\mathrm H}}
\newcommand{\near}[1]{\left\|#1\right\|_{\R/\Z}}
\newcommand{\nt}[1]{\left\|#1\right\|_{\T^d}}
\newcommand{\eps}{\varepsilon}
\newcommand{\PP}{\mathsf P}

\newcommand{\cH}{\mathcal H}

\newcommand{\calB}{\mathcal B}

\newcommand{\calJ}{\mathcal J}

\newcommand{\hal}{\tfrac12}
\newcommand{\Vol}{\operatorname{vol}}

\newcommand{\HH}{\mathsf H}
\newcommand{\VV}{\mathsf V}
\newcommand{\m}{\mathfrak m}

\newcommand{\V}{\mathcal V}

\title{\bfseries\color{ink}The set of partially mixing IETs\\[2pt]has full Hausdorff dimension}
\author{Sohail Farhangi}
\date{Revised 31 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We show that for every $k\ge4$ the set of partially mixing $k$-interval exchange transformations has Hausdorff dimension $k-1$.
This result is sharp because an interval exchange transformation (IET) can never be strongly mixing, and a 3-IET can never be lightly mixing.
We also give the first order asymptotic estimate for the Hausdorff dimension of the set of $k$-IETs that are simultaneously $\alpha$-partially mixing and $(1-\alpha)$-partially rigid for a given $\alpha \in (0,1)$, and deduce that the union of all such IETs also has Hausdorff dimension $k-1$.
\end{abstract}

\section{Introduction}\label{sec:intro}

Let $I=[0,1)$ with Lebesgue probability $\mu$. An interval exchange
transformation (IET) cuts $I$ into $k$ half-open intervals of positive
length and reassembles them in another order by translations.
A standard obstruction to mixing is the return of a large part of an
interval to itself. A different question is what happens to the
\emph{rest} of the interval. Can a fixed positive proportion of the
mass distribute according to the product measure at \emph{all}
sufficiently large times, in the limiting sense below?

For $0<\alpha<1$ write $\mathcal P_k(\alpha)$ for the exchanges satisfying
\begin{equation}\label{eq:pm}
 \liminf_{n\to+\infty}\mu(A\cap T^{-n}B)\ge\alpha\mu(A)\mu(B)
 \qquad\text{for every measurable }A,B. \tag{PM}
\end{equation}
The coefficient in this definition is a lower bound, not necessarily
the largest possible one. Write $\mathcal D_k(\alpha)$ for the subset
on which there is also one sequence $q_j\to+\infty$ such that
\begin{equation}\label{eq:pr}
 \liminf_{j\to\infty}\mu(A\cap T^{-q_j}A)\ge (1-\alpha)\mu(A)
 \qquad\text{for every measurable }A. \tag{PR}
\end{equation}
The sequence may depend on $T$, but not on $A$. Interchanging the sets
covers negative time in \eqref{eq:pm}. The notation for the dimensions is
\[
 P_k(\alpha)=\dH\mathcal P_k(\alpha),\qquad
 D_k(\alpha)=\dH\mathcal D_k(\alpha).
\]
We use the Euclidean metric on the simplex of normalized lengths and
take the maximum over the finitely many orders.

\subsection{Results}

\begin{mainthm}\label{thm:free}
For every $k\ge4$,
\[
 \dH\bigcup_{0<\alpha<1}\mathcal D_k(\alpha)
 =\dH\bigcup_{0<\alpha<1}\mathcal P_k(\alpha)=k-1 .
\]
Both equalities hold even if every interior cut is required to be a
discontinuity.
\end{mainthm}

\begin{mainthm}\label{thm:exact}
For each fixed $k\ge4$ there is an $\alpha_0(k)>0$ such that
\[
                  D_k(\alpha)=P_k(\alpha)
                   \qquad(0<\alpha<\alpha_0(k)).
\]
The common value is given by the pressure formula in
Theorem~\ref{thm:transfer}, maximized over the relevant Rauzy classes.
\end{mainthm}

\begin{mainthm}\label{thm:sharp}
For each fixed $k\ge4$, as $\alpha\downarrow0$,
\begin{equation}\label{eq:claim}\tag{1.1}
 P_k(\alpha)=k-1-\big(C_k+o_k(1)\big)\alpha^{k-1}\log(1/\alpha).
\end{equation}
The constant $C_k$ is positive and finite. The same expansion holds for
$D_k(\alpha)$, and both expansions hold with genuine discontinuities.
\end{mainthm}

Theorems~\ref{thm:exact} and \ref{thm:sharp} imply
Theorem~\ref{thm:free} even by taking a sequence of coefficients tending
to zero. We give a direct proof of Theorem~\ref{thm:free} first. It
requires neither the pressure formula nor the calculation of $C_k$.
Conversely, \eqref{eq:claim} and the nesting of the $\mathcal P_k(\alpha)$
show that every \emph{fixed} positive coefficient costs dimension.
There is no monotonicity assertion for the exact levels.

Here is the finite prescription for $C_k$. Use area-one Masur--Veech
volumes $V_X$ with labelled zeros and the integral period lattice, as
in \cite{EMZ}. For $k=2g$ let $\mathscr C_k$ consist of the components
of $\mathcal H(2g-2)$. For $k=2g+1$ take all components of
$\mathcal H(a,b)$ with $a,b$ positive odd and $a+b=2g-2$; when $g$ is
odd also take $\mathcal H^{\rm hyp}(g-1,g-1)$. Use the full labelled
preimage of a component. The cases are explained in
Section~\ref{cp:classification}.

For a target $X$, reduce a specified order by two if possible, or
reduce the orders at two distinct labels by one each, even when
the two orders coincide. Keep marks of order zero.
On each resulting component $Y$, count oriented saddle connections
based at the specified mark in the first case, or between the two
specified marks in the second, with both orientations. Retain just
the ones for which gluing a torus along the corresponding slit gives
$X$. Let $c_{I,Y\to X}$ denote their Siegel--Veech constant (mean count
in a unit disk divided by $\pi$), with $I$ recording the reduction.
Then
\begin{equation}\label{eq:constant}\tag{1.2}
 C_k=\min_{X\in\mathscr C_k}
 \frac{2\sum_{I,Y}V_Y c_{I,Y\to X}}{(k-1)(k-2)(k-3)V_X}.
\end{equation}
For example,
\[
 C_4=\frac{80}{\pi^4},\qquad C_5=\frac{15}{2\pi^2},
 \qquad C_6=\frac{27}{\pi^4}.
\]
The minimization is essential: the permutation used for the direct
proof of full dimension need not realize the best small-coefficient
asymptotic.

\subsection{Mixing and rigidity}

A useful way to compare \eqref{eq:pm} and \eqref{eq:pr} is to look
at graph measures $(\id,T^n)_*\mu$. Compactify $I$ by its right
endpoint. The fixed marginals imply that weak convergence here
also gives convergence on every measurable rectangle, by approximation
in measure by finite unions of intervals. In particular \eqref{eq:pm}
means that every subsequential limit dominates $\alpha\mu\otimes\mu$.
Along the sequence of \eqref{eq:pr}, summing over finer and finer
dyadic partitions gives diagonal mass at least $1-\alpha$.
The two lower bounds exhaust the total mass, and the first marginal
fixes the distribution on the diagonal. Thus, for all measurable $A,B$,
\begin{equation}\label{eq:complement}
 \mu(A\cap T^{-q_j}B)\longrightarrow
 (1-\alpha)\mu(A\cap B)+\alpha\mu(A)\mu(B).
\end{equation}
In particular disjoint sets of positive measure rule out a larger
partial mixing coefficient. A larger partial rigidity coefficient
would contradict domination by the product part. This explains why
Theorem~\ref{thm:exact} compares a superlevel set with an exact level.

The distinction between mixing and partial mixing goes back at
least to Friedman and Ornstein \cite{FO}, who constructed examples with
prescribed optimal partial mixing coefficient. See also Friedman
\cite{Friedman} on connections with partial rigidity and factors.
Farhangi, Moreira and Zelada \cite[Definition~2 and Remark~19]{FMZ}
discuss complementary coefficients in general systems, including
an example due to Friedman. Their Theorem~6 implies disjointness
when the rigidity and partial mixing coefficients along the same
ultrafilter sum to more than one.

For IETs the starting point is Katok's nonmixing theorem
\cite{Katok}. The return-tower obstruction gives partial rigidity;
see Ryzhikov \cite{Ryzhikov}, Danilenko \cite{Danilenko} and the
discussion in \cite{FMZ}. For a lower bound on mixing, however,
one has to control correlations \emph{outside} the aligned pieces
of the tower.

There are related questions for symbolic systems of low complexity
\cite{Creutz,DMR}. Radi\'c \cite[Theorem~1.1]{Radic} showed that
the optimal partial rigidity coefficients of primitive constant-length
substitution subshifts are dense in $[0,1]$. Creutz
\cite[Theorems~1--3]{Creutznew} constructed partially mixing subshifts
of low word complexity and proved lower bounds on complexity for
lightly and partially mixing rank-one subshifts. In the IET family,
Theorems~\ref{thm:exact} and~\ref{thm:sharp} give every optimal rigidity
coefficient sufficiently close to one from below, even at fixed $k\ge4$,
with the complementary mixing coefficient attained simultaneously.

\subsection{The exceptional set and the spectral boundary}

For an irreducible permutation, Rauzy induction \cite{Rauzy,Viana,Yoccoz}
connects the metric theory of IETs with the deformation of translation
surfaces. The theorems of Masur and Veech \cite{Masur82,Veech82}
give unique ergodicity for almost every length vector. Veech
\cite{Veech84} also proved almost-sure rigidity. In particular our
full-dimensional set has measure zero: along rigidity times the
correlation of two disjoint sets tends to zero. Reducible orders have
a nontrivial invariant interval and cannot satisfy \eqref{eq:pm}.

The breakthrough of Avila and Forni \cite{AF} established almost-sure
weak mixing for irreducible orders other than rotations; compare the
earlier work of Katok and Stepin \cite{KS} and Veech \cite{Veech84}.
Avila and Leguil \cite{AL} proved that the exceptional set has positive
Hausdorff codimension, and Avila, Forni and Safaee \cite{Quant} obtained
quantitative weak mixing estimates. Weak mixing controls exceptional
times in density; it does not preclude rigidity. Our frequency estimates
must hold on every long subwindow of a selected induction history.

For comparison, fix an irreducible order of suspension genus at least
two. Fenves \cite[Theorem~1.4]{Fenves} proved that the length vectors
for which Lebesgue measure is not ergodic have Hausdorff codimension
$1/2$. If the order is of type~W, the set where weak mixing fails
has the same codimension \cite[Corollary~11.3]{Fenves}: nonergodicity
gives the lower bound on dimension, and the upper bound is due to
Al-Saqban et al.~\cite[Corollary~1.9]{AAEKMU}. For the distinct
question of failure of \emph{unique} ergodicity, the same codimension
was found by Athreya and Chaika \cite[Theorem~1.4]{AC} for the
four-interval reversal and by Chaika and Masur \cite{CM} for the
Rauzy class of the reversal on $k\ge4$ intervals.

Not every exchange is rigid, even on three intervals \cite{Yancey}.
Robertson \cite[Theorem~1]{Robertson} proved that the mildly mixing
exchanges have full Hausdorff dimension for each irreducible order of
type~W, using linear recurrence. For the associated dimension and
winning results see Kleinbock and Weiss \cite{KW} and Chaika, Cheung
and Masur \cite{CCM}. Theorem~\ref{thm:free} concerns a stronger
mixing property but takes the maximum over orders.

Partial mixing implies mild mixing: the coefficient passes to factors,
excluding nontrivial rigid factors. It also implies light mixing,
which asks only that the liminf in \eqref{eq:pm} be positive for each
pair of sets of positive measure. By Berk \cite[Theorem~1.2]{Berk},
every three-interval exchange is Furstenberg disjoint from every
lightly mixing system. The diagonal joining thus rules out light
mixing on three intervals. Since rotations are rigid, four is the
first possible size for partial mixing. 

Farhangi, Moreira and Zelada \cite[\S8, Question~1]{FMZ} asked
whether every IET is spectrally disjoint, modulo constants, from every
strongly mixing system. Berk \cite[Theorem~1.1]{Berk} proved this for
three intervals. Farhangi \cite[Theorem~A(i)]{Strong} contributed an AI-generated proof of this for
all IETs. Theorem~\ref{thm:free} shows that
\emph{strongly} cannot be replaced by \emph{partially}: for each
$k\ge4$ the counterexamples have Hausdorff dimension $k-1$.

\subsection{How the two estimates fit together}

The first part of the paper uses only the reversal order in even
size and an elementary change of origin in odd size. It proves
Theorem~\ref{thm:free}, including a local version. The reversal
has a useful simplifying feature: the height vector sees all
integral return counts. For the finer questions we need more
permutations. We keep the full parameter space for dimension estimates
but project the frequency tests to absolute homology. A choice of the
initial order ensures that two counts representing the same absolute
cycle give the same \emph{integer} time on the original exchange.

Two separate tasks then remain. To prescribe a coefficient we place
a single long excursion between two carefully selected half-histories.
The families on either side are thin, so continuity of a function on
an open simplex does not suffice to prescribe its value on their
product. A Fourier estimate supplies a measure on each desired level;
we use that measure to enforce the frequency test across the join.
Longer and longer pieces of the resulting history can be inserted
at arbitrarily small dimension cost.

To calculate the dimension loss we measure the set of induction
branches on which too much alignment occurs. The pressure calculation
converts the probability of this event per unit flow time into a loss
of dimension, with a factor of one half. The main geometric issue is
that a vertical and a horizontal trajectory may agree after very long
times. We show that, to first order, only a torus carrying nearly all
the area and attached along one slit contributes. An integral of
$dp/p$ over the admissible products of the two period coordinates
gives the logarithm in \eqref{eq:claim}. Estimates for multiple
crossings are needed to turn a count into a probability.

For comparison, Aulicino and Masur \cite[Theorem~1.1]{AMslit} fix a
slit in a nonperiodic direction on a unit-area torus. The number of
saddle connections
of length at most $L$ joining its endpoints and avoiding its interior
grows like a constant times $L\log L$. In \eqref{eq:claim} it is the
slit torus itself that varies.

\paragraph{Guide to the proof.}
Part~\ref{part:direct} suffices for Theorem~\ref{thm:free}.
For fixed coefficients, Section~\ref{sec:absolute} treats the case of
smaller homological rank and Sections~\ref{pr:section}--\ref{pr:pressure}
give the pressure formula for $P_k$ in each class. The proof then
splits: Sections~\ref{sec:stat}--\ref{sec:insertion} prove
Theorem~\ref{thm:exact} without computing $C_k$, while
Part~\ref{part:geometry} computes $C_k$ for $P_k$ independently.
Only the passage to $D_k$ uses Theorem~\ref{thm:exact}.

\clearpage
\begingroup\small
\makeatletter
\renewcommand*{\l@section}[2]{%
  \vskip 3pt\relax
  \@dottedtocline{1}{0em}{2.1em}{#1}{#2}}
\makeatother
\tableofcontents
\endgroup
\clearpage
\part{A direct proof of full dimension}\label{part:direct}
\noindent The following local assertion, proved first without prescribing
the complementary coefficient, will be strengthened in
Sections~\ref{sharpstart}--\ref{sharpfinish}.

\begin{mainthm}\label{main}
For every $N\ge4$ the set of partially mixing $N$-interval
exchanges has Hausdorff dimension $N-1$, even when all $N-1$
interior cuts must be genuine discontinuities.
More precisely, for an explicit permutation on $N$ letters,
each nonempty relatively open subset of its length simplex
and each $\eps>0$, there is a compact family in that open
set of dimension at least $N-1-\eps$ satisfying \textup{(PM)}
with a common positive coefficient.
\end{mainthm}

The upper bound is the ambient dimension. The coefficient is allowed
to decrease as $\eps\downarrow0$; one must not infer full dimension
for any fixed coefficient. The proof is for the original discrete
transformation, not just for a return map or a suspension flow. We
give the details because a change of clock at this point would
invalidate the conclusion.

\paragraph{The mechanism.}
We place very long stretches of one self-similar substitution among
many free induction choices. Each prescribed length recurs with
bounded gaps, but its bound may be as large as we please. We will
establish two facts that work together.
\begin{enumerate}
\item No terminal phase distribution of a mean-zero spectral
test can have atoms, and an arbitrary large time comparison cannot
collapse almost entirely to the diagonal when viewed at earlier
tower scales. Both facts use a frequency test on \emph{all long
subwindows}. A typical-prefix estimate alone is insufficient.
\item Inside ever longer periodic stretches every surviving
mean-zero correlation off the geometric diagonal would produce
a continuum of twisted coboundaries on one recurrent self-joining.
Two nearby twists, magnified using the transverse homological expansions,
contradict isolation of the diagonal among recurrent ergodic joinings.
Thus the mass off the geometric diagonal supplies product measure
on the original interval.
\end{enumerate}
The probabilistic construction only serves to select the parameters.
The subsequent argument works for each selected path. Throughout,
$e(t)=\exp(2\pi i t)$, $\near{t}$ denotes distance to the nearest
integer and $\nt{v}$ Euclidean distance to $\Z^d$.

\smallskip
\noindent\textbf{Reading guide.}
Sections~\ref{setup}--\ref{place} construct the parameter
families and estimate their dimension. To check the dynamical
implication first, read Section~\ref{setup} and
Proposition~\ref{params}, then go directly to
Sections~\ref{spectral}--\ref{transfer}. The explicit permutations and the passage from even to odd numbers of intervals are given in Section~\ref{finish}.
\newpage
\section{Tower conventions and the frequency tests}\label{setup}

Until Section~\ref{finish} $d=2g$ is even, $g\ge2$, and we work
in the reversal order, with top row $0,1,\ldots,d-1$ and
bottom row $d-1,\ldots,1,0$. The same construction
will allow any fixed finite initial path into this order. At one step
of ordinary right Rauzy induction, let $a$ win and $b$ lose. The
loser is placed after the winner on the losing row. With
$M=I+E_{ab}$ the old width column is $M$ times the new one before
normalization; the new height row is the old one times $M$. A word
has matrix product in reading order. Letter $0$ as an arrow denotes
a top win and $1$ a bottom win. Label indices also start at zero.

At selected stages $i$ we have $d$ towers with total base length
$\ell_i=1/H_i$, widths $\ell_i w_{i,a}$ and \emph{integer} heights
$h_{i,a}$ counting original steps. Thus $r_i=h_i/H_i$ satisfies
$r_i w_i=1$. Matrix $M_{s,j}$ takes counts at $s+j$ down to counts
at $s$. The exact formulas are
\[
 h_{s+j}=h_s M_{s,j},\qquad
 r_s M_{s,j}=(H_{s+j}/H_s) r_{s+j}.
\]
We will have an alphabet of finitely many strictly positive
return matrices. All coordinates of $w_i,r_i$ are bounded above
and bounded away from zero, and
$1<\lambda_-\le H_{i+1}/H_i\le\lambda_+<\infty$. These follow
from the positive preceding and following matrices, with any
fixed initial exceptions absorbed in the constants. Towers are
full, refine and have vanishing floor mesh. The interval map is
ergodic: an invariant measure obtained by restricting Lebesgue
to an invariant set gives constant mass to the floors in each
tower. Its column of base masses at any level belongs to the
intersection of the forward product cones, a single ray by
uniform projective contraction. Normalization and refinement
then identify this measure with Lebesgue.

There are finite lists $\calB_i$ of $d$ return counts forming
unimodular bases, with uniformly bounded entries and inverses.
In every word of level $i+K$ over level $i$, each $b\in\calB_i$
is the count from one occurrence of a letter to just before a
second occurrence of the same letter. Indeed the base after
a fixed $s$ more steps lies inside the leftmost letter at $i$,
by uniform shrinkage, since all inductions are on the right.
Thus each of the $d$ level-$(i+s)$ words starts there, and
each occurs nonfinally inside every word two levels higher,
by positivity. Take the $d$ columns of $M_{i,s}$ and $K=s+2$.
Consequently $\nt{v}$ and $\max_{b\in\calB_i}\near{vb}$ are
comparable with uniform constants. The same argument works
for limiting towers.

\subsection{Charts}

Here and below a two-sided limit means a limit viewed from
stages tending to infinity, retaining each fixed finite window
on both sides. The finite alphabet and projective contraction
give the width and height data in these limits. We recall the
geometric conventions from the zippered-rectangle construction
and Rauzy induction \cite{Viana,Yoccoz}. In particular we
use the suspension recut in \cite[\S7.4, pp.~25--27]{Yoccoz}
and \cite[\S3.6, (10)]{AL}: before renormalizing the base,
one arrow preserves the translation surface, changing
the height column by $M^\top$ (their $B_\gamma$ in
\cite{AL}) and the width column by $M^{-1}$.
The new return of the losing letter concatenates the two
old returns, in the order dictated by the cut. This is
why the matrix acting on count columns from the new basis
to the old one is $M$, not $M^\top$.

At reversal let $\Omega$ have entries $+1$ strictly above
the diagonal, $-1$ below, zero on it. Suspension data
$\tau$ are strict when their proper nonempty top prefix sums
are positive and their bottom prefix sums negative. The height
column is $r^\top=-\Omega\tau$. The charts chosen below have
heights in a compact subset of this cone. The area-one surface
is in $\cH(2g-2)$ with one zero of order $2g-2$.
Indeed the Pfaffian of the reversal matrix is one by expansion
along the first row and induction. Thus its rank is $2g$,
so the usual rank formula for suspensions gives genus $g$.
The count of marked points $d-2g+1$ gives one. Equivalently,
the top and bottom edge identifications at reversal give a
single vertex class: in the top broken line vertex $i$ is
identified with $i+2$ for $0\le i\le d-2$, and vertex zero
with $d-1$. The intersection
matrix of the $d$ return loops is unimodular up to sign
($\det\Omega=1$). The loops, using paths along the base, thus
give an integral homology basis. In rectangle coordinates a
forward roof crossing adds the deck label of the exited letter.
The vertical period row is $r$; with base translations $\delta_i$
on the individual letters, the horizontal period row is $-\delta$.
In particular, a vertical segment of time $t$ whose count is $c$
changes local height by $t-rc$ and bottom coordinate by $\delta c$.
The signed counts form an additive cocycle for all real times.

In a two-sided limit the affine identification from a later
chart back to an earlier one has derivative
$\diag(\Theta^{-1},\Theta)$, where $\Theta$ is the ratio
of their inverse base lengths in the limit. It is exactly
unstacking the words in the rectangles; from the later chart
to the earlier, its homology map is the count product.
Write $V_t$ and $H^s$ for vertical and horizontal flow
(the latter is not the scalar $H_i$).
Here compactness of marked charts always uses the current
rectangle marking, not the cumulative transport of a fixed
initial homology marking. The surfaces and the geodesic arcs between successive
stages stay compact in the stratum, since the data are compact
and strict, and the intervening diagonal times bounded.
Neither axis has a saddle connection, as its length would
shrink to zero in one direction. In taking limits, compact pieces of regular trajectories
and flat distances converge in the marked charts; one can use
a fixed triangulation by saddle connections near each limit
and maps affine on its triangles tending to isometries.
Discontinuity sets for fixed-time maps consist of singular
trajectories, and for counts also rectangle cuts, all area-null.
In particular compactness applies to weak limits of pair laws
with area marginals. No assertion that the original integer
roof one is a strict suspension datum is needed.

Here is a direct verification of area ergodicity. Transport
a vertically invariant indicator $f$ from a limit chart to
successively later charts by the recodings of derivatives
$\diag(S,S^{-1})$ with $S\to\infty$. For the transported
function $f_S$,
\[
 \sup_{|t|\le R}\|f_S\circ H^t-f_S\|_2
       =\sup_{|t|\le R}\|f\circ H^{t/S}-f\|_2\to0
\]
for each fixed $R$, by strong continuity. Pass to convergent
charts. In any small regular axis-parallel box carried from
the limit, $f_S$ depends only on the horizontal coordinate
almost everywhere by vertical invariance and Fubini.
Integrating the squared estimate over all shifts up to the
box width in either direction bounds the integral of squared
differences between every pair of horizontal coordinates
at a common height. Thus the variance in that box tends to
zero. Choose finitely many boxes with connected positive-area
overlap graph covering all but $\epsilon$ of the limit area:
cover a compact subset first and connect the boxes by chains
along regular paths. Overlaps persist, so all their means
differ by $o(1)$ by Cauchy--Schwarz. The global variance is
at most $\epsilon+o(1)$ and is unchanged by transport. Let
$\epsilon\downarrow0$. For horizontal ergodicity transport
to earlier charts instead.

\subsection{Frequency hypotheses}\label{tests}

A lower bound on a count will be called \emph{superlogarithmic}
in $n$ when its ratio to $\log n$ tends to infinity, uniformly
over the indicated choices. We impose the following:
\begin{itemize}
\item[(I)] For each $\delta_0>0$ there is $\eta>0$ such that
$\#\{0\le i<n:\nt{\omega h_i}>\eta\}$ is superlogarithmic
for $\near{\omega}\ge\delta_0$.
\item[(W)] For some $s_0$ and $\eta>0$ the count
\[
 \#\{0\le j<n:\nt{u h_{s+j}/H_s}>\eta\}
\]
is superlogarithmic for every $s\ge s_0$ and
$1\le |u|\le\lambda_+$.
\item[(U)] For every two-sided limiting chart history put $\Theta_i$
equal to the limiting ratio of $H_i$ to the initial scale
(the index is now relative). For each compact annulus
$0<a\le |u|\le b<\infty$ there is $\eta>0$ such that
\[
 \#\{0\le j<n:
   \nt{u(\Theta_{s+j}/\Theta_s) r_{s+j}}>\eta\}
\]
is superlogarithmic, uniformly in those histories, every $s$
and the indicated $u$.
\end{itemize}
The first test includes a genuine condition on initial integer
heights. The last two are window tests; the first test does not
imply them by a translation of indices. We shall arrange slightly
stronger versions in Section~\ref{place}.

\section{An arithmetic estimate for the long prescribed word}
\label{arith}

We need to allow stretches of a single matrix whose lengths are
unbounded. For these stretches an estimate just proportional
to $\log n$ would not suffice for our spectral application.

\begin{lem}\label{lac}
Let $\lambda$ be an algebraic unit of degree $d=2g$ with conjugates
$\lambda=\lambda_1>\beta=\lambda_2>\cdots>\lambda_g>1$
and their reciprocals, all positive (take just
$\lambda>\beta>1$ if $g=2$). Put $L_*=\prod_{a=1}^g\lambda_a$.
There is $\eta>0$ such that, uniformly on any compact annulus
$0<a\le |u|\le b<\infty$,
\[
    \frac1{\log n}\#\{0\le j<n:\near{u\lambda^j}>\eta\}
                   \longrightarrow+\infty .
\]
This applies also to any fixed positive power with the threshold
chosen for that power.
\end{lem}

\begin{proof}
Use the number-field Subspace Theorem in the archimedean
specialization of \cite[p.~328]{CZ}. In a totally real field
$K$, take at each embedding $\sigma$ a system of $h$ independent
linear forms with coefficients in $\sigma K$. For integral tuples
$x\in\mathcal O_K^h$ put
$H_*(x)=\prod_\sigma\max(1,\|\sigma x\|_\infty)$.
For every $\delta>0$ and $h\ge2$ the nonzero solutions of
\[
        \prod_{\sigma,i}|L_{\sigma,i}(\sigma x)|
                              < H_*(x)^{-\delta}
\]
lie in finitely many proper $K$-subspaces. Indeed divide by the
product of the archimedean sup norms to power $h$; their product
dominates projective height by integrality. The common degree
normalization of absolute values cancels.

Take the integer companion matrix $D$ with
$R=(1,\lambda,\ldots,\lambda^{d-1})$, $RD=\lambda R$. In
$K=\mathbb Q(\beta)$ choose a nonzero column $v\in\mathcal O_K^d$
with $Dv=\beta v$. Thus $Rv=0$ and $kv\ne0$ for every nonzero
integer row $k$, by the conjugate eigenbasis. Let $k_j$ be
the componentwise nearest integers to $u\lambda^j R$ and set
$e_j=k_j-k_{j-1}D$ for $j\ge1$. The corrections range over
a fixed finite set and vanish if indices $j-1,\ldots,j+d-1$
have rounding errors $\le\eta$, for sufficiently small $\eta$,
by integrality. For $j$ large uniformly, $k_j\ne0$ and
\[
  X_j=\beta^{-j} k_j v
     =k_0v+\sum_{i=1}^j\beta^{-i}e_i v
\]
is a nonzero algebraic integer with $|X_j|\le C\beta^{-j}$.
At any other embedding with $\sigma\beta>1$ the sum is
bounded by $C$; for $\sigma\beta=\lambda_a^{-1}$ it is bounded
by $C\lambda_a^j$.

Suppose for arbitrarily large $n$, with $u$ allowed to vary,
at most $A\log n$ corrections through $n-d$ are nonzero.
Choose an integer $Q>3$ with
$Q\log\beta>2\log L_*$. Among disjoint blocks
$(m,Qm]$ with $m$ a power of $Q$, $m\ge\sqrt n$ and
$Qm\le n-d$, there are $\gg_Q\log n$ choices. Hence along
a sequence $m\to\infty$ one such block has only a bounded
number of nonzero corrections. In $[m,2m]$ take $m'$ at
the beginning of a gap of length at least $c m$ with
$c>0$ fixed, so the next nonzero correction is far away.

Pass to a subsequence fixing the number and values of the
nonzero corrections after $m'$ through $Qm$, with each
successive index difference fixed or tending to infinity.
Combine groups at fixed distances, omitting groups that
cancel. Thus
\[
 X_{m'}+\sum_{i=1}^{h-1} c_i\beta^{-t_i}
        =X_{Qm}=O(\beta^{-Qm}),
\]
with fixed $c_i\in K\setminus\{0\}$ and indices $m',t_1,\ldots,
t_{h-1}\le Qm$ increasing with diverging gaps.
Use the tuple $(X_{m'},\beta^{-t_1},\ldots,\beta^{-t_{h-1}})$
and coordinate forms at every embedding except that the first
form at the indicated real place is the displayed sum.
The product of the forms is
$\le C\beta^{-Qm}L_*^{2m}$ since the powers are units.
It is exponentially small, while $H_*\le\exp(C_Qm)$.
If $h=1$ this contradicts the norm bound from below by one.
Otherwise the theorem gives a fixed nontrivial linear relation on
a subsequence. At the place sending $\beta$ to $\lambda^{-1}$
the last participating power dominates every earlier term,
including $O(\lambda^{m'})$ from $X_{m'}$. A relation involving
only $X_{m'}$ is impossible too. This contradiction proves the
lemma since each bad scalar index accounts for at most $d+1$
possible corrections. Distinct powered conjugates preserve the
degree.
\end{proof}

\section{Induction branches and the periodic word}\label{branches}

\subsection{A supply of symplectic matrices}
Let $t,b$ denote a top and a bottom win respectively. At reversal
the form $\Omega$ is the one in Section~\ref{setup}. For general
orders it is the skew matrix with entry $+1$ if $i$ precedes $j$
above and follows it below, $-1$ in the opposite case, and zero
otherwise. Each arrow satisfies
$\Omega_{\rm new}=M^\top\Omega_{\rm old} M$, so loops act in
$G=\mathrm{Sp}(\Omega)$. As usual we use words for their
matrices as well. Put $N_i=e_i e_i^\top\Omega$.
The labelled loops
\[
 D=t^{d-1},\qquad
 D_i=t^i b^{d-1-i}t^{d-1-i}\quad (0\le i\le d-2)
\]
satisfy $D=I-N_{d-1}$ and $D_i D^{-1}=I+N_i$.
Indeed after $i$ top wins the bottom ends in $i$, and the
matrix so far is $R_i=I+e_{d-1}\sum_{j<i}e_j^\top$.
A bottom tour then returns the order and has matrix
$I+e_i\sum_{j>i}e_j^\top$. Conjugating this by $R_i$
gives the formula.

These loops generate a Zariski-dense semigroup in $G$.
The Zariski closure of a semigroup in an algebraic group
contains the inverses of its elements: the closures of the
tails of the powers of a fixed element stabilize by
Noetherianity, and translating back gives the assertion.
Hence it contains the whole one-parameter subgroups
$I+zN_i$, by integer powers and polynomial continuation.
The Lie algebra contains $N_i$ and
\[
 [N_i,N_j]=\Omega_{ij}(e_i e_j^\top+e_j e_i^\top)\Omega
                       \qquad(i\ne j).
\]
These span all symmetric matrices times $\Omega$.
The symplectic group is connected, proving the claim.

\subsection{The reverse section and its strict interior}

Let $\mathcal C$ be the strict suspension-height cone at
reversal, normalized to coordinate sum one. It is nonempty:
take $\tau=(1,0,\ldots,0,-1)^\top$ before normalization.
Write $g_M$ for projective right multiplication of a row by
$M$. Strictness persists through induction and the inverse
arrow can be recovered on its image. Here are details.
For an arrow $M$ the
suspension column changes by $M^{-1}$ before normalization, so
the loser entry is subtracted from the winner entry. After a
top win the new sum is the old proper bottom sum up to but not
including its last letter, hence negative; after a bottom win
it is positive. Strictness persists: in the top case proper
top sums are unchanged. On the bottom the insertion of the
loser after the winner preserves the required signs before
and after the pair; at the intervening position the new winner
itself is negative by the sign of the new total and the old
proper top prefix. The bottom case is symmetric.

The sign recovers the last winner row. Move the letter just
after the winner in the other row to the end of that row to
obtain the unique predecessor. The skew form is nonsingular
at every step by congruence. 

Choose a positive labelled loop $W$ by the density just proved:
nonnegative matrices are automatic and the nonvanishing of
all entries is a nonempty Zariski open condition, since no
entry vanishes identically and $G$ is irreducible.
Its positive left Perron row $h$ lies projectively in
$\overline{\mathcal C}$ by forward invariance and iteration.
Choose a loop $R$ ending in $b$ such that $hR$ misses all
the finitely many defining walls of the cone. This is
possible since the dense semigroup followed by $b^{d-1}$
is still Zariski dense, and $G$ is transitive on nonzero rows.
As $hR$ belongs projectively to the closure it is strictly
inside. Perron convergence on the whole nonnegative normalized
simplex is uniform by positivity. Thus $V=W^m R$ for sufficiently
large $m$ maps even the closed simplex of heights strictly
inside $\mathcal C$ and is positive.

\subsection{Split returns and a totally real period}

Put $A=t^{H(d-1)} V$ and $B=V$, with $H$ sufficiently large.
The delimiter $AB$ has a unique longest run of $t$'s at the
start and ends in $b$. Thus it has no nonempty proper prefix
which is also a suffix: a shorter suffix of just $t$'s
cannot end in $b$, and a longer one would repeat the initial
run. Take $H$ so large that $D,D_i$ are shorter than $AB$.

Take the section at the split between $A$ and $B$.
If $\Sigma$ is the open normalized width simplex and
$f_M(x)=Mx/(\ind^\top Mx)$, the section has width domain
$\Delta=f_B(\Sigma)$, with closure in $\Sigma$. Its first return
words are $B E A$, where $E$ is a labelled reversal loop
(possibly empty) and $AB E AB$ contains no intervening labelled
occurrence of $AB$. These words make a countable full-branch
system on $\Delta$.

Indeed prepend $A$ to any point of $\Delta$ by the inverse
branch $f_A$. Disjoint successive occurrences of $AB$ are
now recognizable. The specified first return words give disjoint
images on $\Delta$ by forward itinerary uniqueness, including
the trailing $B$. They may be concatenated freely because the
delimiter cannot overlap itself. They cover up to measure zero
by conservativity and ergodicity of ordinary labelled Rauzy
induction with its invariant measure equivalent to Lebesgue
\cite[Theorem 3.3]{AL}; $f_A$ is nonsingular. Both ends of
every branch are fixed positive matrices. Every infinite
code has a unique limit in all its open cylinders: use the
contraction below and $f_{BEA}(\overline\Delta)\subset\Delta$.

For $E$ in the list consisting of the empty word, $D$, and
all the $D_i$, the words $B E A$ are split returns:
an extra occurrence of $AB$ could neither overlap the two
existing ones nor fit inside $E$. Their semigroup is
Zariski dense, since the ratios $(B E A)(B A)^{-1}$ give
the preceding generators up to common conjugacy.

Apply Prasad--Rapinchuk \cite[Theorem 2]{PR} with field
$\mathbb Q$ to this finitely generated semigroup. The group
$G$ is connected and absolutely simple as a semisimple group.
We obtain a regular $\R$-regular element $Q$ whose connected
centralizer is a $\mathbb Q$-irreducible maximal torus.
We explain the implications since the theorem is not
formulated in terms of characteristic polynomials.

The adjoint representation is the symmetric square of the
natural representation by the symplectic form. In its spectrum
there are always at least $g$ eigenvalues of modulus one,
coming from the $g$ reciprocal pairs. This minimum is achieved
by a diagonal element in symplectic coordinates with distinct
positive expanding entries and their reciprocals. By
$\R$-regularity $Q$ achieves the minimum. A unit-modulus
eigenvalue or two equal moduli in the natural representation
would produce extra products of modulus one. Thus all moduli
are distinct and none is one; complex conjugation makes the
eigenvalues real.

Over the algebraic closure the weights of this torus in the
natural representation are $\{\pm e_1,\ldots,\pm e_g\}$
in a character basis. There is no nonzero proper rational
Galois-stable subspace of the character space: its common
kernel would give, on taking the identity component, a
proper positive-dimensional rational subtorus. Thus any
orbit of weights must meet every opposite pair. If it
contains both signs of one pair it equals its negative and
contains them all. Otherwise it contains one sign of each,
and their sum spans an invariant line, impossible for $g\ge2$.
The weights therefore form one orbit. Evaluation on the
rational element $Q$ and on every positive power is injective
on this orbit by the distinct moduli. It follows that the
characteristic polynomials are irreducible over $\mathbb Q$.

Set $P=Q^2$, a positive word of $R_*$ split returns.
Its eigenvalues now satisfy Lemma~\ref{lac}. Group $k R_*$
split returns into each symbol, where $k$ will be large.
Include $\PP=P^k$ and every $(B E A)(B A)^{k R_*-1}$
from our list. Again the ratios show Zariski density.

\subsection{Heights, widths and distortion}
Use the reverse section $\cH_0=g_A(\mathcal C)$,
whose closure lies inside $\mathcal C$ by the final $V$.
Every split return takes an arbitrary positive height row
projectively into $\cH_0$: the initial $B$ ensures strictness
and the middle loop preserves it. Thus distinct strings of the
same number of split returns give disjoint sets
$g_M(\cH_0)$. Indeed one can decode back through the preceding
$A$ at the initial section, and append the common $B$ at the
final section. Reading the marked delimiters backwards is
unambiguous even for unequal raw lengths. More explicitly,
two putative histories of $n$ returns would give two strings
$AMB$ and $AM'B$ with the same terminal data. Uniqueness
of reverse arrows makes the shorter a labelled suffix of
the longer. Each contains exactly $n+1$ marked occurrences
of $AB$, including the initial one. A proper suffix would
give the longer string at least one extra occurrence.

For a product $M$ of $n$ split returns let $\Delta_M=f_M\Delta$
and $\cH_M=g_M\cH_0$. With $m_\Delta,m_{\cH}$ the two normalized
$(d-1)$-dimensional volumes, there are constants independent of
$n$ and of the chosen words such that
\begin{align}
 \max(\diam\Delta_M,\diam\cH_M)&\le C e^{-a_0 n},\qquad a_0>0,
                                                        \label{diam}\\
 m_\Delta(\Delta_M)&\asymp
       \left(\sum_{ij} M_{ij}\right)^{-d}
                  \asymp m_{\cH}(\cH_M),                  \label{vol}\\
 D^{-1}m_\Delta(E)
 &\le m_\Delta(f_M E)/m_\Delta(\Delta_M)
                      \le D m_\Delta(E)\quad(E\subset\Delta).
                                                        \label{bdi}
\end{align}
Indeed for normalized positive vectors the projective Jacobian
is $|\det M|/(\ind^\top Mx)^d$, by differentiating or comparing
pyramids. Both sections are compactly inside the positive simplex
after closure, so the denominator before taking $d$th powers is
comparable to the sum of entries for either orientation. For
diameter, use the Hilbert metric
$\log(\max x_i/y_i)-\log(\min x_i/y_i)$.

Nonnegative matrices without zero rows are nonexpanding since
the new ratios are weighted averages. For a fixed positive
matrix all rows of weights dominate the same distribution
$c y_j/\sum y_i$ for some $c>0$. The oscillation shrinks by
$1-c$, so an input distance $z$ yields distance at most
$\log(1+(1-c)(e^z-1))$. On a bounded range of distances this is
at most a fixed fraction of $z$. Use the fixed positive ends and
bounded Hilbert diameters to prove \eqref{diam}.

Choose a finite dictionary of $kR_*$-return symbols containing
the specified words and having total $m_\Delta$-mass
$Z\ge1/2$. Give independent free letters the probabilities
$m_\Delta(\Delta_i)/Z$. Other positions, specified in advance,
will be forced to be $\PP$. For $n$ consecutive symbols, $r$
of them forced, the probability of the word $M$ satisfies
\begin{equation}
 \p[M]\ \le\ \exp(C_0n+C_1kr)\, m_\Delta(\Delta_M)
    \ \le\ C\exp(C_0n+C_1kr)\,m_{\cH}(\cH_M).
                                                        \label{word}
\end{equation}
Here $C_0=\log(2D)$ and $C_1=d|P|\log 2$ suffice. Indeed
a forced letter costs at most $2^{dk|P|}$ since each raw arrow
increases a positive column's coordinate sum by at most two.
Apply \eqref{bdi} successively and \eqref{vol} only once.
All constants in \eqref{diam}--\eqref{word} are independent
of $k$ and the truncation. Switching normalized heights to unit
Euclidean length changes volume and diameter by bounded factors.

\section{Frequency estimates for the free choices}\label{free}

Fix the finite dictionary. Let $B_*\ge2$ bound every symbol
norm and inverse norm, and put $M_j=D_1\cdots D_j$, $M_0=I$.
The matrices $D_i$ are independent free choices except at
specified forced positions. Our proof adapts the affine-line
method of Avila--Forni and its quantitative refinement
\cite{AF,Quant}. We give details because robustness under
deterministic interruptions is needed.

\begin{lem}\label{iid}
There are $c,\eta,\gamma>0$ such that if at most $cn$ of $n$
positions are forced, the event that for some allowed $t$
\[
        \#\{0\le j<n:\nt{t h M_j}>\eta\}\le cn
\]
has probability at most $C e^{-\gamma n}$, in each of these cases:
\begin{enumerate}
\item $h$ is a unit nonnegative row, $a\le|t|\le b$ a fixed
compact annulus and $\min_{a\le|t|\le b}\nt{th}\ge\kappa>0$.
The constants are uniform for such rows.
\item $h$ is a fixed primitive positive integral row and
$e^{-cn}\le t\le1-e^{-cn}$.
\end{enumerate}
In the first case we may condition on a prefix determining $h$.
\end{lem}

\begin{proof}
First consider the wholly free law. For an affine line $L$ in
a nonnegative direction let $d(L)$ be its distance to zero.
We claim there are $m\ge1$ and $\theta>0$ such that
\begin{equation}
     \E d(L M_m)^{-\theta}\le\tfrac12 d(L)^{-\theta}
                          \qquad(d(L)>0).                  \label{neg}
\end{equation}

Write the initial line direction as a unit row $p\ge0$, its
closest point as $d(L)v$ with $v\perp p$ unit. On this compact
space a step normalizes $pD$ and normalizes the projection
of $vD$ orthogonal to $pD$. The logarithmic distance increment is
\[
 g(D;p,v)=\log\|pD\wedge vD\|-\log\|pD\|,
                       \qquad |g|\le\log B_* .
\]
It is a continuous additive cocycle. The free walk has positive
second exponent $\chi_2$. Indeed the primitive exterior square,
the quotient by the invariant symplectic bivector, is strongly
irreducible and has a proximal element $\PP$ (its top eigenvalue
is simple and strictly dominant). For clarity, in a symplectic
basis $e_i,f_i$ the diagonal torus has one-dimensional
nonzero weight spaces on the quotient, all the cross-pair
wedges, and a zero-weight space spanned by $e_i\wedge f_i$
modulo their sum. An invariant subspace splits into weight
spaces or subspaces of them. Symplectic permutations and
swaps interchange all cross-pair lines. The shear
$e_i\mapsto e_i+e_j,\ f_j\mapsto f_j-f_i$ takes a
zero-weight vector with unequal coefficients at $i,j$ to
one with a nonzero cross-pair term. Applied to
$e_i\wedge f_j$, it supplies in weight zero the difference
$e_j\wedge f_j-e_i\wedge f_i$. Such differences span the
zero-weight quotient. This proves irreducibility. An invariant finite
family of proper nonzero subspaces is impossible by the Zariski
density already proved and connectedness; equivalently take the
maximal-dimensional members of a putative invariant finite union.

The Guivarc'h--Raugi simplicity theorem for strongly irreducible
proximal products (see \cite{AG}) applies since the support is
finite. The exponents are $\chi_1,\ldots,\chi_g,-\chi_g,\ldots,-\chi_1$
with $\chi_1\ge\cdots\ge\chi_g\ge0$ and $\chi_1>0$ by positivity.
If $\chi_2=0$ the quotient has top exponent $\chi_1$ of
multiplicity $d-2\ge2$, since the removed line has exponent zero.

Under any stationary law of $(p,v)$ its projective wedge image
in the quotient charges no proper linear subspace. It is
defined everywhere since a simple wedge has rank two, not $d$.
Take the least dimension of a projective subspace of positive
mass. Distinct spaces of that dimension intersect in null sets,
so the positive maximum mass is attained by finitely many.
Stationarity forces all inverse generators to preserve this finite
family, impossible. With stationary initial state independent of
the future, the multiplicative ergodic theorem now gives growth
$\chi_1+\chi_2$ for the wedge almost surely: the exceptional proper
subspace for each typical future has zero initial mass.
Use the quotient for the lower bound and the operator norm
for the upper bound. Consequently the stationary mean of $g$
is at least $\chi_2$ by bounded convergence. Uniformly over
initial states the expected $m$-step sum is at least
$m\chi_2/2$ for all large $m$: otherwise the expected occupation
probabilities over a violating sequence have a stationary weak
limit with smaller mean by compactness and telescoping. Fix such
an $m$. Boundedness and Taylor's formula give a uniform bound
strictly below one for the negative exponential moment at small
$\theta>0$. Iterating a fixed number of times and renaming $m$
proves \eqref{neg}.

Check indices spaced $m$ letters apart. A checkpoint is good
if the phase is within $\eta$ of the lattice. Choose
$\eta<1/8$ with $(B_*^m+1)\eta<1$. At a good checkpoint $j$
with nearest integer row $z_j$, track the line
$L=\R h M_j-z_j$ with weight $d(L)^{-\theta}$.
For consecutive good checkpoints $m$ apart the integer evolves
by the exact matrix product $D$ over the gap, by integrality.
Thus $L'=L D$ and, if the gap uses only free letters, the
expected total surviving weight contracts by \eqref{neg}.

Over a gap of length $l$ between successive retained good
checkpoints, if there were failures or a forced letter,
the child has form $L'=LD-z$, $z$ integral. Some $x\in L$
has $\|x\|\le\eta$, $\|xD-z\|\le\eta$. At most $C B_*^{dl}$
corrections are possible. For $z=0$,
$d(L')\ge B_*^{-l}d(L)$. Otherwise project $z$ orthogonally
onto $LD$ at $x'D$. Then $\|(x'-x)D\|\le\eta$ and
$\|x'-x\|\le\eta$ since the line direction is nonnegative
up to sign. As $zD^{-1}$ is a nonzero integral vector,
$d(L')\ge(1-2\eta) B_*^{-l}$. Thus the sum of all child
weights is at most $\exp(C_2 l)d(L)^{-\theta}$. In this tree
it only enlarges the bound to allow a new witnessing $t$
at each extension.

In case 1 start at the first good checkpoint, allowing zero.
There are at most $C_b B_*^{dj}$ candidates for its integer.
If $\eta<\kappa/2$ then its line has distance at least
$(\kappa/2)B_*^{-j}$: projection onto $\R h M_j$ pulls
back within $\eta$ of $t h$, while $z_j M_j^{-1}$ is integral.
In case 2 start checking at $\lceil cn\rceil$. There are
at most $C_h B_*^{dj}$ candidates. The height $hM_j$ is
primitive, with norm at least $d^j\|h\|_1/\sqrt d$ by positivity.
Thus $z_j$ cannot be collinear, since every parallel integer
is a whole multiple, at distance at least $e^{-cn}\|hM_j\|$
from $t hM_j$. For large $n$ this exceeds one. Wedge
integrality gives line distance at least $1/\|hM_j\|$.

For a fixed pattern with at most $cn$ bad checkpoints the first
good one is at $j\le (m+1)cn+O(m)$. Initial total weight is
therefore at most $C\exp(C_3cn)$. Exceptional gaps have total
length at most $3mcn$: a gap with $r\ge1$ failures costs
$(r+1)m\le2rm$ and at most $cn$ other gaps contain a forced
symbol. Both end losses together cost $O(mcn+m)$.
Independence of unrevealed letters gives expected final weight
$\le C\exp(-(\log 2)n/m+C_4cn)$, using the contraction on
ordinary steps and the exceptional bound on the others.
A feasible tree has final weight at least one. There are at
most $\exp(n\mathfrak h(c))$ patterns, where
$\mathfrak h(c)=-c\log c-(1-c)\log(1-c)$ for $c<1/2$.
Taking $c$ sufficiently small proves the lemma. There was
no assumption that the failures themselves were independent.
\end{proof}

For $h=h_s/\|h_s\|$ after any sufficiently long prefix, the
hypothesis on $\kappa$ holds automatically. Choose $s_0$ with
$2^{-s_0} b\le 1/2$. Pulling back $t h$ through the last
$s_0$ steps gives norm at most $1/2$ because positive integral
matrices expand a nonnegative row in Euclidean norm by at
least two. A nonzero lattice competitor pulls back to norm
at least one. Thus $\kappa=\min(a,B_*^{-s_0}/2)$ suffices.

\section{Prescribing the periodic stretches without losing dimension}
\label{place}

Here we prove the parameter part of the argument.
\begin{prop}\label{params}
For any $\eps>0$ and any fixed initial path to reversal, there
is a compact family of dimension at least $d-1-\eps$ in the
width section satisfying \textup{(I), (W), (U)}. For each
$L$, every sufficiently long window, of length bounded in
terms of $L$ and the construction, contains $L$ consecutive
copies of the symbol $\PP=P^k$.
\end{prop}

\subsection{Where to put the words}

Fix a small $\delta>0$ to be chosen last. Use runs of forced
symbols $\PP$ of lengths $L_i=2^i$, $i\ge1$. Choose $C_*>0$
large and even integers $D_i$ sufficiently large so that
$3\sum_i L_i/D_i<\delta/2$, $D_i\to\infty$, and
$4/C_*<\delta/2$. Place candidate runs starting at
$D_i/2+jD_i$, $j\ge0$. First work with finitely many sizes.
Retain runs from largest to smallest, retaining a candidate
exactly if its gap to all already retained runs is at least
$C_* L_i$. Same-size candidates are well separated by choice
of $D_i$. Take a diagonal limit over sizes. A rejected candidate
still has a witness to its rejection since only finitely many
larger candidates can meet its fixed enlarged neighborhood.
Thus every interval of length $D_i+2(C_*+3)L_i$ contains $L_i$
successive forced positions, in a run of that size or a larger one.

Every prefix of length $n$ has at most $\delta n$ forced sites:
at size $i$ there are none unless $n>D_i/2$, then at most
$3n/D_i$ candidates start before $n$. In any window of length
$n$, discard the intersection with \emph{one longest} retained
run meeting it (compare full lengths). Then at most $\delta n$
forced sites remain. Indeed all remaining runs have length at
most $n/C_*$ by separation, and their number at size $i$ is
at most $2+n/D_i$. Sum the geometric series of lengths and use
the choice of $D_i$.

\subsection{Starting near a long forced run}

Write $b_1=\log\lambda$, $d_1=\log\beta$ for the logarithms of
the two largest expanding eigenvalues of $P$. Choose an integer $T_0$
so that $a_0 T_0>b_1+d_1+1$. Choose $k$ large enough that
$C_0 T_0<kd_1/8$ and for the dimension bound below.
Choose $\delta_1\in(0,1/4)$ so that $C_1\delta_1<d_1/8$.
Now fix the finite dictionary and $B_*$. Write
$\widehat h_s=h_s/\|h_s\|$. Use an annulus $a\le|u|\le b$
containing $[1,B_*]$ in absolute values and all
$|u'|\|r_s\|$ for $1\le|u'|\le \lambda_+$; such bounds
follow from compactness. Fix $0<\zeta<1/4$ with
$\zeta\log B_*<kd_1/8$.

Consider $p\le\zeta m$ arbitrary symbols followed by $m$
prescribed symbols $\PP$, starting the combined word at $s$.
Assume $s\ge T_0m+1$ and that at most $\delta_1 m$ of the
$T_0m$ immediately preceding symbols are forced. We claim
that the test
\begin{equation}
 \#\{0\le j<p+m:\nt{u\widehat h_s M_{s,j}}>\eta_1\}
       >\rho(p+m)\quad\text{for all }a\le|u|\le b                \label{dense}
\end{equation}
fails with probability at most $C e^{-kd_1m/2}$ conditional
on any prefix ending just before the $T_0m$ earlier symbols.
Here $\eta_1,\rho>0$ can be taken sufficiently small, fixed
once and for all.

Indeed condition further on the entire future word of length
$p+m$. Its matrix $Q=E P^{km}$ satisfies
\[
 \sigma_1(Q)\le C e^{k(b_1+d_1/8)m},\qquad
 \sigma_2(Q)\ge C^{-1}e^{7kd_1m/8}
\]
for the first two singular values, by diagonalizability and
$\|E^{\pm1}\|\le B_*^p$. On the unit sphere in $\R^d$ we have,
uniformly in $z$, with $R_d=1+\sqrt{d}/2$,
\begin{equation}
 \Vol\{x:\|u x Q-z\|\le R_d\text{ for some }a\le|u|\le b\}
                              \le C/\sigma_2(Q).              \label{slab}
\end{equation}
Vary a witnessing $u$ over an interval of length at least
$\min(1,a/2)/\sigma_1(Q)$, keeping $a/2\le|u|\le b+1$.
The error increases by at most one. In the ball of radius
$b+1$ the condition $\|yQ-z\|\le R_d+1$ costs $d$-volume at
most $C/(\sigma_1\sigma_2)$ by the first two singular axes.
Use polar coordinates to get \eqref{slab}.

On failure of \eqref{dense}, follow a nearest integer row
$z_j$ to the successive phases including the endpoint.
The difference $z_{j+1}-z_j D_{j+1}$ (local numbering of
letters) takes only $C_{B_*}$ possible values. It vanishes
if both endpoint errors are $\le\eta_1$ for
$(1+B_*)\eta_1<1$. Thus apart from the last step, at most
$2\rho(p+m)$ differences are nonzero. There are boundedly
many initial integers. The number of possible final integers
is at most
\[
 C\exp\{(p+m)(\mathfrak h(2\rho)+2\rho\log C_{B_*})\}
                     \le C e^{kd_1m/8}
\]
when $\rho$ is sufficiently small. In the height cylinder
of the $T_0m$ earlier symbols, the final phase for this $u$
changes by at most $Cb e^{-a_0 kT_0m}\sigma_1(Q)=o(1)$.
The Euclidean rounding error at the untested final endpoint
is at most $\sqrt d/2$, so the extra unit in $R_d$ absorbs
this variation. The actual incoming row lies in the cylinder because
$s-T_0m\ge1$. Hence the \emph{whole} cylinder is in the
union of the slabs \eqref{slab} for this list of integers;
we do not need every point of it to fail the test.
By disjointness of the height cylinders and \eqref{word},
their combined probability is at most
\[
 C\exp\{-6kd_1m/8+C_0T_0m+C_1 k\delta_1m\}
                  \le C e^{-kd_1m/2}.
\]
Averaging over the conditioned future proves the claim.

\subsection{Exhausting the windows}

Fix $0<\zeta_0<\delta_1/2$. If a window starts already
$h\ge\zeta_0 m$ symbols into a prescribed run and at least
$m$ prescribed symbols remain, then for $j<\omega_0m$,
\[
 u\widehat h_s M_{s,j}=u\lambda^{kj}r_*+
         O\big(b e^{-k(b_1-d_1)\zeta_0m+kb_1\omega_0m}\big).
\]
Here $r_*$ is the positive unit left Perron row and
$0<\omega_0<1$ satisfies $2b_1\omega_0<(b_1-d_1)\zeta_0$.
This is uniform because a nonnegative unit incoming row has
uniformly positive pairing with the positive right Perron
vector. Lemma~\ref{lac} on the first coordinate, with base
$\lambda^k$, now provides a superlogarithmic count with half
its threshold.

Choose $c\le1/4$ from Lemma~\ref{iid} and finally take
\[
 0<\delta<\min\left\{c/2,\,c^2\zeta/2,\,
  (\delta_1-\zeta_0)/(T_0+2),\,1/(2(T_0+2))\right\},
\]
decreasing it further for the dimension bound. Impose:
\begin{enumerate}
\item At the root use case 2 of Lemma~\ref{iid} for each
prefix, since prefixes are sparse. The row $h_0$ is primitive
as it is the all-ones row multiplied by a unimodular matrix.
\item At every $s\ge s_0$ use case 1 of Lemma~\ref{iid}
for $\widehat h_s$ on all windows with $\le cn$ forced sites.
\item Impose \eqref{dense} whenever its hypotheses hold,
counting its start at $s-T_0m$ and its length as
$(T_0+1)m+p$.
\end{enumerate}
Only impose tests of total length at least a common large $L$.
At each start and fixed length $l$, the conditional probability
of any failure given any prefix is at most $p_l=C e^{-\gamma l}$
for some $\gamma>0$ ($p_l=0$ for $l<L$). Indeed in the last
case there are at most $(l+1)^2$ choices and $m\ge l/(T_0+2)$.

On a surviving path (I) follows immediately. For an arbitrary
large window $[s,s+n)$ with $s\ge s_0$, only the case of
more than $cn$ forced sites needs explanation. The overlap
$m$ with the longest intersecting run is at least $cn/2$.
Write $p$ for the length preceding it inside the window,
$h$ for the length of the same run before $s$ (zero if $p>0$).
If $p>\zeta m$, the first $p$ sites have at most
$\delta n<cp$ prescribed positions, so use test 2.
If $h\ge\zeta_0 m$, use the Perron estimate above.
Otherwise $s\ge T_0m+1$ by the prefix bound applied at
$s+p+m$. In $[s-T_0m,s+p+m)$ the indicated run must be
the one discarded in the longest-run bound, since
$\delta(T_0+2)m<m$. Therefore at most
$h+\delta(T_0+2)m<\delta_1m$ sites of the preceding $T_0m$
are forced. Test 3 applies. All lengths used for counts are
comparable to $n$. This proves the annulus assertion for the
unit rows uniformly, hence (W).

The unit-row bound passes to all two-sided limits by continuity
on each finite block, halving the threshold. For (U) start
with the vector $u r_s$. Under forward products its norm
grows each step by a factor in $[2,B_*]$. Going backwards
on the chosen history divides it by such factors. Shift to
the first index with norm at least one, hence at most $B_*$.
The shift is bounded in terms of the compact annulus of (U).
Apply the unit-row bound there and allow a bounded loss at
the ends. This proves (U).

\subsection{Simultaneous avoidance and dimension}

Choose $0<\xi<\min(1,\gamma)$, then $L$ so large that
$\sum_{l\ge1}e^{\xi l}p_l\le e^\xi-1$. We show there is a
probability $\nu$ on surviving paths satisfying
\begin{equation}
            \nu[v]\le e^{\xi |v|}\p[v]                     \label{cap}
\end{equation}
on every cylinder. Give each safe vertex of the finite tree
through depth $N$ the capacity on the right.
For a cut blocking depth $N$ but missing the root let $s_j$
be $e^{\xi j}$ times the probability of reaching depth $j$
safely and uncut. If $c_j$ is the cut capacity there, then
\[
 s_j\ge e^\xi s_{j-1}-c_j-
                 \sum_{l=1}^j e^{\xi l}p_l s_{j-l}.
\]
A first failure ending at step $j$ needs a safe uncut start
$j-l$; condition only up to that start. Sum the inequalities
for $s_j-s_{j-1}$, using $s_0=1,s_N=0$, to see that
$\sum c_j\ge1$. Hence one unit of flow can be sent to depth
$N$ (at an internal vertex take the minimum of its capacity
and the sum of child maxima). A diagonal limit gives
\eqref{cap}. Survivors are compact since failures are
detected by finite prefixes.

Push $\nu$ to widths. For a ball of radius $r$, take
$n=\lceil \log(C/r)/(a_0 k)\rceil$. Depth-$n$ width cylinders
meeting it have diameter at most $r$ and are disjoint up to
boundaries. Their volumes sum to $O(r^{d-1})$, whatever their
eccentricities. By \eqref{word}, \eqref{cap} and the prefix bound,
\[
 \nu(B(x,r))\le C' r^{d-1} e^{(\xi+C_0+C_1 k\delta)n}.
\]
The mass distribution principle thus gives
\[
       \dH\ \ge\ d-1-\frac{1+C_0}{a_0k}-\frac{C_1\delta}{a_0}.
\]
First $k$ and then $1/\delta$ may be taken arbitrarily large.
A fixed initial projective map is bi-Lipschitz on this compact
region. This proves Proposition~\ref{params}.

\section{Two spectral consequences of the window estimates}
\label{spectral}

There are two quite different clocks here. The discrete one
counts actual iterates on the interval. The continuous one
measures vertical distance on a limit surface. We need the
following conclusion on the first clock.
\begin{prop}\label{old}
The interval exchange is weakly mixing. If $\sigma$ is the
spectral measure of any mean-zero $L^2$ function for the
interval exchange, every weak limit as $N\to\infty$ of
\[
       (\omega\longmapsto \omega h_N\bmod\Z^d)_*\sigma
\]
on $\T^d$ is atomless.
\end{prop}
The second conclusion, for the flow, is an intermediate
estimate \eqref{terminal} below. It will exclude near-complete
rigidity in \emph{varying} charts.

\subsection{A common tower estimate}

Use the notation $(S_i,l_i)$ for $(H_i,h_i)$ in the discrete
case and $(\Theta_i,\Theta_i r_i)$ on a two-sided limit with
$\Theta_0=1$ in the flow case. In the first case let $f$ be
the indicator of one floor at a fixed stage $p$. In the
second take $p=0$ and the indicator of an entire initial
rectangle. Denote its spectral measure by $\sigma_f$,
using the convention that composition by a time $t$ has
multiplier $e(\omega t)$. We work on $[0,1)$ in the first
case and on any fixed bounded frequency interval in the second.
Write
\[
     a_i(\omega,\tau)=\ind_{\{\nt{\omega l_i}>\tau\}} .
\]
Let $P_m(\omega)$ have entry $(J,L)$ equal to the sum of
$e(-\omega v)$ over occurrences of tower $L$ at stage $p$
in tower $J$ at stage $m$, where $v$ is the starting height
of the occurrence, multiplied by $l_{p,L}/l_{m,J}$. Use
the maximal absolute row-sum norm. For fixed $\tau>0$ we have
\begin{align}
 \|P_m(\omega)\|&\le C\|P_s(\omega)\|
         \exp\left(-c\sum_{s\le i<m}a_i(\omega,\tau)\right),
                    &&p\le s\le m,                    \label{loss}\\
 \sigma_f(E)&\le C\sup_E\|P_m\|^2,
                    &&\diam E\le S_m^{-1},            \label{pulse}\\
 \sum_I\sup_I\|P_s\|^2&\le C,
                    && I\text{ grid cells of length }S_s^{-1}.
                                                         \label{grid}
\end{align}
The constants are uniform on our compact families for fixed $p$.
Indeed these matrices factor by intermediate stacks and
each factor has norm at most one. When $a_i=1$ a count in
$\calB_i$ separates two terms in the same column in every
row of the factor from $i$ to $i+K$ by a fixed positive angle.
Their weights are bounded below. This costs a fixed factor
strictly less than one. Greedily taking disjoint blocks
captures at least the bad count divided by $K$, less one
end block. This gives \eqref{loss}.

For \eqref{pulse}, in each stage-$m$ tower containing $L$ take the bottom
pulse of one floor, or of height $l_{p,L}$ for the selected
rectangle $L$ in the flow case. Its squared norm is
$O(S_m^{-1})$. Its first $M\asymp S_m$ consecutive translates
in steps of its height are disjoint; take a small constant so
the total translating time is at most $S_m/8$. Align their
phases at one frequency of $E$. The multiplier has modulus at
least $M/2$ throughout $E$ while the squared norm increases
only by the factor $M$. Thus the pulse has spectral mass
$O(S_m^{-2})$ there. Summing translates at the actual
occurrences reconstructs $f$, with multiplier the corresponding
unnormalized entry (and a fixed phase for the floor offset).
The spectral projection triangle inequality over $d$ towers
gives \eqref{pulse}. Bounded initial scales can be handled by
one pulse and enlarged constants.

For \eqref{grid}, an unnormalized sum has $O(S_s)$
uniformly separated exponents of size $O(S_s)$. Its squared
integral on an enlarged bounded interval is $O(S_s)$:
majorize by a smooth compactly supported cutoff, expand,
and sum the rapidly decaying Fourier transform on differences.
For its derivative the bound is $O(S_s^3)$. Use
$\sup_I|g|^2\le 2|I|^{-1}\int_I|g|^2+
2|I|\int_I|g'|^2$ entrywise, sum and include normalization.

Already (I), \eqref{loss} and \eqref{pulse} exclude any atom
at a nonzero frequency of the discrete spectrum, by density
of floor indicators. Ergodicity was proved in
Section~\ref{setup}; hence the map is weakly mixing.

\subsection{From a terminal block to earlier blocks}

In the flow case, take an annulus $\Omega=\{a\le|\omega|\le b\}$
on which $\sigma_f$ has mass bounded below, and let $\pi$ be
its restriction normalized to a probability. In the discrete
case fix $\delta_2>0$ and let $\pi$ be the restriction of
$\sigma_f\otimes\sigma_f$ to $\near{x-y}\ge\delta_2$.
Take the test variable $z=\omega$ or $z=x-y$, respectively.
Choose $\eta>0$ so that $2\eta$ is at most the thresholds in
(U) on both $\Omega$ and $1\le|u|\le\lambda_+$, or in
(I) at $\delta_2$ and (W), as appropriate.
Set $b_i(z)=a_i(z,\eta)$.

Put $s_*=\max(p,s_0)$ in the discrete case, zero otherwise.
For real $L>1$ write
\[
 E_L(N)=\Big\{\sum_{N-L\le i<N-L/2} b_i(z)\le A\log L\Big\}.
\]
For $A$ sufficiently large and fixed, then all large $L$,
\begin{equation}
  \pi(E_L(N)\setminus E_{2L}(N))\le C L^{-2}
                    \qquad (2L\le N-s_*).               \label{cascade}
\end{equation}

To see this, let $m=\lceil N-L\rceil$, $q=\lceil N-L/2\rceil$.
On the indicated event one can choose a suffix $[s,m)$ of
$[\lceil N-2L\rceil,m)$ with exactly $D=\lfloor A\log L\rfloor$
bad indices. Fix $s$. In the discrete case one coordinate
has at least $D/2$ bad indices at threshold $\eta/2$ there.
Fix that choice and hold the other coordinate constant;
write $x$ for the variable coordinate, or for $\omega$ in the
flow case. Within a grid cell of length $S_s^{-1}$ all eligible
$x$ have diameter at most $S_m^{-1}$. Otherwise for two choices
$x,x'$ take the first $k\in[s,m]$ with
$1\le S_k|x-x'|\le\lambda_+$. On $[k,q)$ the total bad counts
for their two test variables are at most $4A\log L$.
But (W) or (U) for $u=S_k(x-x')$ gives more than that many
violations at threshold $2\eta$ for their difference, since
$q-k\ge L/2-1$. This contradicts the triangle inequality.

By \eqref{loss} and \eqref{pulse} the mass in that cell is at
most $Ce^{-cD}\sup_I\|P_s\|^2$. Use \eqref{grid}, integrate in
the held coordinate if present, and sum over at most $L+2$
suffixes and two choices. This proves \eqref{cascade} for
$cA>4$.

Now $E_{N-s_*}(N)$ is empty on the indicated frequency domain
for large $N$ by (I) or (U), since ignoring the first $s_*$
indices costs only a constant. For a large fixed $L_0$ choose
$L\in[L_0,2L_0)$ by halving $N-s_*$ repeatedly. Telescoping
\eqref{cascade} gives $\pi(E_L(N))\le C'L_0^{-2}$.
In the flow case this proves, for every sufficiently large
fixed $L_0$ and all sufficiently large $N$,
\begin{equation}
 \sum_{N-2L_0\le i<N-L_0/2}\int b_i\,d\pi\ \ge\ \hal .  \label{terminal}
\end{equation}

\subsection{Proof of Proposition~\ref{old}}

If $\nt{(x-y)h_N}$ is small enough in terms of $L_0$, the
last $\lceil2L_0\rceil+2$ indices are good by the bounded
integral inverse matrices. Thus the phase difference has
$\pi$-mass at most $C'L_0^{-2}$ in a fixed open neighborhood
of zero. Let $\nu$ be a phase limit for the continuous part
$\sigma_f^c$ of the floor spectral measure. Its self-difference
law is the corresponding limit for the product of two copies
of $\sigma_f^c$. By the open-set bound, at zero its mass is
at most $C'L_0^{-2}$ plus the product mass of
$\near{x-y}<\delta_2$. First let $L_0\to\infty$, then
$\delta_2\downarrow0$. The omitted product mass tends to zero
by continuity. Hence $\nu$ has no atoms.

Take a summable strictly positive combination of the continuous
parts for all the countably many floors. All its phase limits
are atomless by diagonal extraction and the uniform tail
bound. This combination dominates in measure class all
mean-zero spectral measures, since the centered floors span
a dense subspace there. Truncating the Radon--Nikodym density
and using domination of weak limits finishes the proof.
\hfill$\square$

\section{A uniform lower bound on geometric displacement}
\label{noncol}

For the rest of the proof $m$ denotes area on a surface and
$\dist$ intrinsic flat distance. We shall need more than absence
of a single rigidity sequence on a single fixed surface.

\begin{prop}\label{nc}
On every two-sided limit of the constructed family, at any
initial stage, there are common $\kappa_0>0$ and $R<\infty$
such that
\[
 D(t):=\int \dist(p,V_t p)\,dm(p)\ge\kappa_0
                       \qquad (|t|\ge R).
\]
This includes the purely periodic two-sided history of
$\PP$, by centering in longer and longer forced runs.
\end{prop}

\begin{proof}
Otherwise choose varying histories with $N\to\infty$ and
$1\le t_N\le\lambda_+$ for which $D(\Theta_N t_N)\to0$;
every large positive time has this form, and $D$ is even.
Write $X_i$ for the charts, $G_i:X_i\to X_0$ for the affine
identifications. Extract converging initial charts. For the
rectangle indicator in Section~\ref{spectral}, some compact
frequency annulus has spectral mass bounded below along this
sequence. Indeed fixed-time correlations converge by regular
chart convergence. The limit indicator is nonconstant and
the flow ergodic; integrate a smooth spectral cutoff away
from zero using Fourier inversion. Thus \eqref{terminal}
applies.

Let $R_{i,a}(u)$ be the $d-1$ outgoing vertical rays at the
zero of $X_i$, parametrized by distance $u$. Write
$D_i^*(u)=\max_{a,b}\dist(G_i R_{i,a}(u),G_i R_{i,b}(u))$.
First,
\begin{equation}
                  \int_0^{1/2}D_N^*(u)\,du\to0 .          \label{rays}
\end{equation}
Two consecutive outgoing rays around the zero are the two possible
one-sided continuations of one incoming ray. For $u$ in a
compact subinterval of $(0,1/2]$, start at horizontal
offsets $\pm h$ from that incoming ray at distance $t_N-u$
before reaching the zero. For a uniform $0<h<\rho$ the
two trajectories at time $t_N$ are at offsets of size $h$
from the two outgoing points at distance $u$. To justify
uniformity pass to limits of the top charts and $t_N$:
a cone disk handles the passage at the zero, and the remaining
compact ray segments are regular since there are no vertical
saddle connections. The incoming strips have coordinates
$du\,dh$ and uniformly bounded multiplicity by subdivision
into finitely many regular boxes. After applying $G_N$ the
distance between the two outgoing points is bounded by the
two displacement errors at time $\Theta_N t_N$ plus
$4h/\Theta_N$. Integrate, divide by $\rho$, sum over consecutive pairs (these control every pair by the triangle inequality),
and remove the truncation at zero by bounded diameter.
This proves \eqref{rays}.

Let $T_*$ bound $r_i b$ for $b\in\calB_i$. For every
fixed $j$ so large that $\lambda_-^{-j}T_*<1/2$ and
$i=N-j$,
\[
                \int_0^{T_*} D_i^*(u)\,du\longrightarrow0.
\]
Indeed both maps send rays onto the $d-1$ rays of $X_0$,
up to order. Substitute $u\Theta_i/\Theta_N$ in
\eqref{rays}; the inverse factor is at most $\lambda_+^j$.

For $b\in\calB_i$, let $T_i=r_i b$. There is a patch in
$X_i$ where $V_{T_i}$ is a bounded horizontal translation
within one rectangle: take corresponding occurrences of the
same letter at distance $T_i$ in a level-$(i+K)$ tower.
The subcolumn has width bounded below by a positive constant
times $\lambda_+^{-K}$. We may use a smaller rectangular
patch of uniformly positive dimensions. On this patch
$\dist(G_i V_{T_i}p,G_i p)\to0$ uniformly.

For each fixed horizontal time $s$ we have
\begin{equation}
 \int \dist(G_i V_{T_i}H^s p,G_i V_{T_i}p)\,dm(p)
 \le |s|/\Theta_i+(d-1)|s|\int_0^{T_i}D_i^*(u)\,du.          \label{cuts}
\end{equation}
Indeed smooth pieces of the horizontal segment have total
image length at most $|s|/\Theta_i$. Each cut occurs at a
trajectory through the zero, and the jump is between outgoing
rays at the remaining time $u$. Parametrize starting points
by the horizontal position of this cut and the incoming
distance $T_i-u$ on one of the $d-1$ incoming rays; this
has area Jacobian one and counts with multiplicity.

It follows that the displacement tends to zero in integral
on each fixed horizontal translate of the patch. Pass to
converging charts $X_i$ and subpatches. Rational horizontal
translates of the limiting open patch cover almost every point
by horizontal ergodicity and strong continuity. Finitely many
cover all but any prescribed small area. The same finite
collection works up to twice that error on late charts, by
convergence off the fixed-time cuts and boundaries.
Using bounded diameter and the subsequence criterion proves
\[
             D(\Theta_i r_i b)\longrightarrow0
\]
for any choices of $b$ in the finite lists. The initial
rectangle boundary has uniformly vanishing tube area.
Consequently for its indicator $f$,
\[
 \int |e(\omega\Theta_i r_i b)-1|^2\,d\sigma_f(\omega)
       =\|f\circ V_{\Theta_i r_i b}-f\|_2^2\longrightarrow0 .
\]
Since the return bases have uniformly bounded inverses and
the annular masses are bounded below, $\int b_i\,d\pi\to0$.
Take $L_0$ in \eqref{terminal} so large that every one of
its finitely many offsets $j=N-i$ qualifies. This contradicts
\eqref{terminal}.
\end{proof}

\section{Recurrent self-joinings of the periodic surface}
\label{isolation}

From now on $M$ is the periodic surface for $\PP=P^k$.
Within Sections~\ref{isolation}--\ref{twists} write
$\Lambda=\lambda^k$, $\mathfrak b_j=\lambda_j^k$ for $2\le j\le g$,
and $\mathfrak b=\mathfrak b_2$.
The one-step unstacking $G$ has derivative
$\diag(\Lambda^{-1},\Lambda)$, and $F=G^{-1}$.
On homology $G_*=\PP$ in the count basis. The height row $r$
and horizontal return translation row $\delta$ are left
eigenvectors of eigenvalues $\Lambda,\Lambda^{-1}$.
Each has rationally independent entries: its rational kernel
is a rational invariant space, impossible by irreducibility.
Thus periods are injective on integer homology.

A self-joining $J$ here has area marginals and is invariant
under the simultaneous vertical flow. Put
$\mathcal A J=(F\times F)_*J$. Call $J$ \emph{recurrent}
if $\mathcal A^{n_j}J\to J$ weakly for some $n_j\to\infty$.
Ergodicity of $J$ always refers to the simultaneous vertical
flow. We shall prove:
\begin{prop}\label{isolate}
There exists $\epsilon_0>0$ such that every recurrent ergodic
self-joining except the diagonal satisfies
$\int \dist(p,q)\,dJ\ge\epsilon_0$.
\end{prop}

The recurrence proviso is essential: graphs of arbitrarily
small fixed vertical time shifts would otherwise be a problem.
Our first step is a geometric fact about local translations.

\subsection{A translation correspondence cannot carry the joining}

The argument here is independent of the number of prongs.
The main point is to obtain finite-energy harmonic primitives
on a possibly incomplete surface of pairs. We formulate it
for arbitrary zeros.

Let $(M,\omega)$ be a compact connected translation surface of genus $g\ge2$, normalized to flat area $m(M)=1$. Write $Z$ for its finite set of zeros, $M^\circ=M\setminus Z$, and
\[
 \Pi=\left\{\int_\gamma \omega:\gamma\in H_1(M;\mathbb Z)\right\}
 \subset\mathbb C .
\]
Assume the absolute period homomorphism $H_1(M;\mathbb Z)\to\Pi$ is injective. No discreteness of $\Pi$ is assumed. For a pair $x,y$ in $M^\circ$ write $[y-x]$ for the class modulo $\Pi$ of the integral of $\omega$ along any path from $x$ to $y$. This is only used as a class, not as a point in a Hausdorff quotient.

\begin{lem}\label{pair} Suppose $J$ has marginals $m$, is invariant under both simultaneous horizontal and simultaneous vertical flow, and has $[y-x]=[u]$ almost surely for one fixed $u\in\mathbb C$. Then $J$ is diagonal.

\end{lem}

\begin{proof}
\textit{The surface of pairs.}

Let $Y$ be the set of ordered regular pairs satisfying $[y-x]=[u]$, $x\ne y$. Give it the following topology, not necessarily the subspace topology. Use a countable atlas of regular translation disks in $M^\circ$ with coordinates obtained by path integration from a fixed basepoint. In a pair of disks the condition is that the coordinate difference lies in the countable set $u+\Pi$. For each such difference take the open graph of the corresponding local translation as a chart, omitting diagonal pairs. On overlaps the coordinate changes are translations, with the two graph conditions agreeing locally if they agree at one point. These charts define a second-countable translation surface, Hausdorff because the inclusion into $M^\circ\times M^\circ$ is continuous and injective. All its charts have Borel images, and the inclusion has measurable inverse on its image. Write $p,q:Y\to M^\circ$ for the first and second projections. They are local translations, with
\[
 p^*\omega=q^*\omega.
\]
Let $dA$ be their common flat area element.

Restrict the joining off the diagonal and lift it to $Y$. In each small graph chart it has a density over source area since $p$ is injective on the chart and the first marginal is $m$. Both simultaneous invariances make that density invariant under sufficiently short horizontal and vertical translations on smaller boxes. More precisely the ambient flows act by the common translation on the graph while the shifted box stays in the two regular disks, and these time maps are invertible off marginally null sets. By testing against compactly supported smooth functions in the box, both distributional derivatives of the density vanish. Thus the density is constant on each connected chart and the constants agree on overlaps.

If $J$ gives mass off the diagonal there is a component $Y_0$ of positive constant density $c$ (the set of components is countable). It has finite area, and on $Y_0$ the pushforwards satisfy
\[
       p_*dA,\ q_*dA\ \le\ c^{-1}m .\tag{P}
\]

\textit{Cutoffs at the missing ends.}

For every compact $K\subset M^\circ$,
\[
         \{y\in Y_0:p(y),q(y)\in K\}
\]
is compact on the graph surface. Choose $r>0$ such that at every point of $K$ there is a translation disk of radius $4r$ centered there. Every pair over $K$ then admits a simultaneous translation disk of radius $4r$ in $Y_0$. Throughout this disk the coordinates stay distinct: if they met at any displacement the reversed straight paths would be regular and have the same endpoint at displacement zero. The disk is embedded by its first projection. All paths from its center of length less than $2r$ stay in its radius-$2r$ subdisk by local uniqueness of the developed lift. Hence a maximal collection of centers over $K$ separated in the intrinsic metric by $2r$ is finite, since their disjoint $r$-disks have fixed area and $Y_0$ has finite area. Its finitely many closed radius-$2r$ disks are compact in $Y_0$ and cover the set, which is closed. This proves compactness without assuming a finite ramified covering or properness of either projection individually.

Use a function $0\le\chi_\epsilon\le1$ on $M$ that vanishes at flat radius at most $\epsilon^2$ from each zero and equals one beyond radius $\epsilon$. Interpolate linearly in log radius on disjoint cone annuli. A cone of angle $2\pi l$ contributes exactly $2\pi l/|\log\epsilon|$ to its Dirichlet energy. On $Y_0$ take
\[
        \xi_\epsilon=(\chi_\epsilon\circ p)(\chi_\epsilon\circ q).
\]
These functions have compact support by the preceding paragraph, converge pointwise to one, and have squared Dirichlet norm $O_c(1/|\log\epsilon|)$ by (P) and the product rule. One can use Lipschitz test functions by local smoothing.

\textit{Pullback of holomorphic differentials.}

For any holomorphic differential $\alpha$ on $M$ the holomorphic form $\beta=p^*\alpha-q^*\alpha$ on $Y_0$ has all periods zero. Indeed for any loop in $Y_0$, its two projected loops have the same $\omega$-period and therefore represent the same class in $H_1(M;\mathbb Z)$ by injectivity. Hence $\beta=dU$ with $U$ a single-valued holomorphic function. Its Dirichlet energy is finite by (P), because the squared norm of a holomorphic form integrated against area is conformally invariant and integrable through the finitely many zeros of $\omega$ on the compact surface $M$.

Write $u_0=\operatorname{Re} U$. Integrating the harmonic equation for $u_0$ against $\xi_\epsilon^2\arctan u_0$ gives
\[
 \int_{Y_0}\xi_\epsilon^2\frac{|\nabla u_0|^2}{1+u_0^2}\,dA
 \le \pi\|\nabla \xi_\epsilon\|_2 \|\nabla u_0\|_2
 \longrightarrow0 .
\]
By Fatou, $u_0$ is constant. Thus $U$ is constant, and $p^*\alpha=q^*\alpha$ for every holomorphic differential $\alpha$.

\textit{Riemann--Roch finishes the argument.}

In particular the two projections have equal canonical images, since in the common flat coordinates the ratios $\alpha/\omega$ agree. Choose $\alpha$ not proportional to $\omega$ ($g\ge2$). The nonconstant meromorphic function $f=\alpha/\omega$ is locally injective except at finitely many critical points. As $q$ is open, take a pair $(x_0,y_0)$ in the component for which $f$ is locally injective at $y_0$. Here $x_0\ne y_0$. The equality of the evaluations of all forms in flat coordinates means that the space of holomorphic differentials vanishing at both points has dimension $g-1$ (the rank is one, not zero, thanks to $\omega$). Riemann--Roch for the divisor $D=x_0+y_0$ gives
\[
              h^0(D)=2+1-g+(g-1)=2.
\]
There is a nonconstant meromorphic function with at most simple poles there and no other poles. It has degree two, since a degree-one function would make $M$ a sphere. Its sheet exchange $\iota$ is a holomorphic involution (it extends by the coordinate $z\mapsto-z$ at each branch point) swapping $x_0,y_0$.

An $\iota$-invariant holomorphic differential descends to the sphere and is therefore zero; at a branch point it has the form $z a(z^2)\,dz$, so the descent is holomorphic there as well. Thus $\iota^*$ negates every holomorphic differential, in particular $f\circ\iota=f$. Locally near the chosen pair,
\[
                f\circ q=f\circ p=f\circ\iota\circ p
\]
and both $q$ and $\iota\circ p$ take values near $y_0$. Local injectivity forces $q=\iota\circ p$ there. But then $q^*\omega=-p^*\omega$, a contradiction to their equality and nonvanishing. No component can carry positive mass, proving the lemma.
\end{proof}

\subsection{What countably many local offsets imply}
\begin{lem}\label{offsets}
Suppose a recurrent ergodic self-joining has only countably
many differences of local heights almost surely on each
rectangle pair. Then it is the diagonal.
\end{lem}
\begin{proof}
Label a pair by its rectangles and height difference.
Under simultaneous vertical motion, the coordinate differences
change by a period vector, by subtracting the two return
counts. Form a countable graph of the positive-mass labels,
with edges for the positive-probability transitions at
rational times, using the associated count differences
and including inverses. This graph is connected by ergodicity:
invariance for rational times gives full invariance by strong
continuity.
 On a loop the vertical increment vanishes, so
the count difference summed around it is zero by rational
independence of $r$. The horizontal increments therefore
come from a potential on the labels. The horizontal difference
minus this potential is invariant and constant almost surely.
We obtain countably many local translation graphs, all with
one displacement class modulo $\Pi$: use the same lifted
base to measure the two bottom coordinates, so the local
pair displacement represents exactly the development difference
modulo periods. Their densities over
source area are absolutely continuous by the first marginal.

The variation distance to a simultaneous horizontal translate
now tends to zero as its time tends to zero. Approximate in
variation by densities on finitely many compact pieces of
regular local graphs and use continuity of translations in
$L^1$. For $\mathcal A^n J$ at fixed horizontal time $s$
the variation distance is that for $J$ at time $\Lambda^{-n}s$.
Along a recurrent subsequence horizontal translation passes
to the weak limit since both marginals miss the singular
cuts. Thus $J$ is also horizontally invariant.

The common displacement class and both invariances now
allow us to apply Lemma~\ref{pair}.
\end{proof}

\subsection{Comparing two nearby offsets}

We first record an averaging fact for $d_b(x)=\dist(x,V_b x)$.
If $L\to\infty$ and $|b|=o(L)$, its mean on a regular orbit
segment of length $L$ differs from $D(b)$ by $o(1)$ uniformly
for trajectories avoiding the singular and vertical-side
orbits of all the towers (a conull restriction). Choose
powers with
\[
 1+|b|\ll \Lambda^a\ll\Lambda^{a'}\ll L
\]
where each successive ratio tends to zero. In a stage-$a$
tower outside a fraction $O(|b|/\Lambda^a)$ near its ends,
both points stay in that tower. At that height the
oscillation of $d_b$ across the tower is at most twice its
width. Thus any complete traversal tests its tower mean up
to $o(1)$. Within a stage-$a'$ traversal the time fractions
of the smaller towers approach their areas uniformly by
Perron--Frobenius applied to $\PP^{a'-a}$ (multiply the
counts by the corresponding heights and normalize).
The two incomplete large traversals cost $o(1)$.

\begin{proof}[Proof of Proposition~\ref{isolate}]
Choose $0<2\epsilon_0<\kappa_0$ in Proposition~\ref{nc}.
Suppose $J$ is recurrent ergodic and $\int\dist\,dJ<\epsilon_0$.
Along its recurrence times $n$, fix $c>0$ and $B$ larger
than twice the maximum initial height. On sets of pairs of
$J$-mass tending to one, every simultaneous orbit interval
inside $[-B\Lambda^n,B\Lambda^n]$ of length at least
$c\Lambda^n$ has mean distance at most $\epsilon_0+o(1)$.
Indeed the two-sided ergodic theorem gives error
$o(\Lambda^n)$ uniformly over these endpoints for primitives
based at zero; take differences and then bounds in probability.

For rectangle labels $i,l$ in the recoded coordinates of
$\mathcal A^n J$, let $a$ be second height minus first.
The available source heights form
$[0,r_i]\cap[-a,r_l-a]$. We claim the limiting law $J$ has
only finitely many support values of $a$ on this pair of
rectangles for which that length exceeds $2c$. Otherwise
choose pairs of distinct such values at separations tending
to zero. Take neighborhoods of radii smaller than a tenth
of their separation, of positive limiting mass in the two
rectangle interiors. For each choice take $n$ sufficiently
late along the recurrent sequence to obtain good recoded
pairs in both neighborhoods, also making $\Lambda^n$ times
the separation tend to infinity. Here we use weak convergence
on open sets and nullity of rectangle boundaries.

Pull both pairs back by $G^n$ and align their source points
at equal heights along a common interval of length at least
$c\Lambda^n$. Their horizontal distance there is
$O(\Lambda^{-n})$. Let $b$ be the difference of the two
actual target offsets, that is, $\Lambda^n$ times the
recoded difference of offsets. Then $|b|\to\infty$ and
$|b|=o(\Lambda^n)$. The first target moved by $b$ stays in
its tower and is within $O(\Lambda^{-n})$ of the second
target. The triangle inequality bounds the mean of $d_b$
along the first target by $2\epsilon_0+o(1)$. The averaging
fact contradicts Proposition~\ref{nc}. This proves finiteness.
Let $c$ decrease to zero through a sequence; almost every
pair lies in interiors. Now use Lemma~\ref{offsets}.
\end{proof}

\section{Why transverse twists cannot survive}\label{twists}

A \emph{strip observable} is a bounded real function depending
only on local height within each of finitely many vertical
strips partitioning the rectangles.
\begin{lem}\label{strip}
If a recurrent ergodic self-joining satisfies $g(p)=g(q)$
almost surely for a nonconstant strip observable $g$, then
it is diagonal.
\end{lem}
\begin{proof}
Smooth $g$ by convolution along $V$ with a smooth compactly
supported kernel so that the derivative along the flow is
nonzero on a positive-area set. Otherwise an approximate
identity would make $g$ flow invariant, hence constant.
Subdivide the rectangles according to the finitely many
itineraries and strips possible in that bounded time range:
one can include all words through a fixed number of crossings
in either direction, since the roof has positive minimum.
The smoothed functions are smooth functions of height alone
on these vertical strips.

For almost every pair the two smoothed functions along the
orbits agree for all times, by invariance, Fubini and
continuity. A typical pair visits at a rational time two strip
interiors where the common derivative is nonzero, by ergodicity
and continuity there. On a short interval choose a rational
first height where this remains true. The possible corresponding
second heights with the same value and nonzero derivative are
isolated, hence countable. Thus the height offset comes from
a countable list. Undoing the visit adds only countably many
roof differences. Apply Lemma~\ref{offsets}.
\end{proof}

We also recall precisely how recurrence of components will be
used. If a law on self-joinings is $\mathcal A$-invariant, its
barycenter is invariant under $F\times F$. Map a regular
pair to the limit of its vertical empirical measures,
using continuous tests from a countable dense set. This map
exists almost everywhere for each joining and gives its
ergodic decomposition. The component marginals are area
by ergodicity of the individual flow. The map intertwines
$F\times F$ with $\mathcal A$ by constant time rescaling.
Thus under the barycenter its image law is stationary, and
almost every component is recurrent by Poincar\'e recurrence
on a countable base. By Fubini this holds for almost every
sampled joining and almost every component of that joining.
This full set is obtained \emph{before} any auxiliary phase
law is chosen.

Let $c_t(p)\in\Z^d$ be the signed column of roof crossings,
counting the exited letter in forward time, and put
$d_t'=c_t(p)-c_t(q)$. Fix a nonzero real right eigenvector
$v$ of $\PP$ for $\mathfrak b$. Identify phases in $\T^d$
with rows in $[0,1)^d$.
\begin{prop}\label{twist}
Let $J$ be a nondiagonal recurrent ergodic self-joining
and $\zeta$ a finite phase measure whose real projection
$\theta\mapsto\theta v$ has no atoms. A bounded measurable
field satisfying for all rational $t$
\begin{equation}
 W_\theta(V_t p,V_t q)=e(\theta d_t')W_\theta(p,q)
                    \quad(\zeta\otimes J)\text{-a.e.}      \label{tw}
\end{equation}
must vanish almost everywhere. The same holds with the
opposite sign by conjugation.
\end{prop}

\begin{proof}
For each $2\le j\le g$ choose a real right eigenvector
$v_j$ for $\mathfrak b_j$, taking $v_2=v$, and its dual
left row $s_j$ with $s_j v_j=1$. Temporarily suppress $j$
and use $s,\mathfrak b$ for that row and eigenvalue.
On the abelian cover there is a continuous function $S$ with
deck periods $s$ and $S(Gx)=\mathfrak b S(x)$ for the lift
fixing one lifted zero. Indeed, start with a primitive $S_0$
of a closed form representing $s$. The defect
$S_0(Gx)-\mathfrak b S_0(x)$ descends and is bounded.
So $\mathfrak b^{-n}S_0(G^n x)$ converges uniformly by
geometric summation, with unchanged deck periods. This
limit is constant along horizontal arcs by contraction
and uniform continuity on bounded coordinate disks up to
deck translations. For the complementary left
$\mathfrak b^{-1}$-row $s'$ reverse the map to get a
primitive constant along vertical arcs.

Define $g_t(p)=S(V_t\widetilde p)-S(\widetilde p)$ on regular
lifts. The choice of lift cancels. From the bounded sections
of the $d$ rectangles and their count labels,
\begin{align}
 s d_t' &=g_t(p)-g_t(q)+O(1),\qquad
 r d_t',\ \delta d_t',\ s'd_t'=O(1),                    \label{defect}\\
 g_{\Lambda^n t}(p)&=\mathfrak b^n g_t(F^n p).
                                                            \label{scale}
\end{align}
In particular the vertical time terms cancel on subtraction.
All errors are uniform in time: they are differences of
endpoint values in bounded lifts of the individual rectangles.
For fixed $t$, $g_t$ is a strip observable, continuous off
marginally null cuts, by horizontal constancy and the finite
itineraries over bounded times.

Suppose \eqref{tw} is nonzero on a set of positive phase
mass. For each such typical phase normalize to modulus one
by ergodicity. The identities extend to all times in
$L^2(J)$ by strong continuity and nullity of the fixed-time
seams. The map $\theta\mapsto(\theta,W_\theta)$ is measurable
into the separable product of cube coordinates and $L^2(J)$.
Choose a typical image point $(\psi,W_\psi)$ in the support
of its image measure. By the atomless projection there are
$\theta_i\to\psi$ with $W_{\theta_i}\to W_\psi$ in $L^2(J)$
and $a_i=(\theta_i-\psi)v\ne0$. Dividing the two equations,
using invariance and modulus one, gives
\[
 \sup_t\|e((\theta_i-\psi)d_t')-1\|_{L^2(J)}
                    \le2\|W_{\theta_i}-W_\psi\|_2\to0 .
\]
Restore the indices, writing $g_{j,t}$ for the corresponding
functions. Put $a_{i,j}=(\theta_i-\psi)v_j$. In particular
$a_{i,2}=a_i\ne0$. Choose $k_i$ to be the first nonnegative
integer with $\max_{2\le j\le g}|a_{i,j}|\mathfrak b_j^{k_i}\ge1$.
Then $k_i\to\infty$, the maximum is at most $\mathfrak b_2$
for large $i$, and on a subsequence
$a_{i,j}\mathfrak b_j^{k_i}\to A_j$ with some $A_j\ne0$.
In the left eigenbasis the coefficients of $s_j$ are exactly
$a_{i,j}$. The other coefficients tend to zero and multiply
uniformly bounded projections of $d_t'$ by \eqref{defect}.
Use times $\Lambda^{k_i}t$ in the preceding estimate and
\eqref{defect}--\eqref{scale}, and take a weak limit $J_*$
of $\mathcal A^{k_i}J$. The limiting pair law is again a
joining since the fixed-time cuts are marginally null.
For every rational $t$, simultaneously almost surely, it satisfies
\[
 e\left(\sum_{j=2}^g A_j(g_{j,t}(p)-g_{j,t}(q))\right)=1 .
\]
Along regular orbits the sum is continuous in time and zero
at zero, so it vanishes for all real $t$.

There is no need to assume a unique largest term at the
chosen scale. Let $j_0$ have the largest $\mathfrak b_j$
among nonzero $A_j$. By using $\Lambda^n t$ in this equality
and applying \eqref{scale}, the joining $\mathcal A^n J_*$
shares the observable
\[
    \sum_{j=2}^g A_j\,(\mathfrak b_j/\mathfrak b_{j_0})^n
                                         g_{j,t}.
\]
Every limit $J_{**}$ as $n\to\infty$ therefore shares
$g_{j_0,t}$, first for rational $t$ by the area marginals,
then for all $t$. This last single-coordinate equality
is preserved by $\mathcal A$ and by weak limits. Suppress
the index $j_0$ again.

Some rational $g_t$ is nonconstant. Otherwise the area means
would be additive, hence linear by boundedness on compact
time intervals, with slope zero by \eqref{scale} since
$\Lambda\ne\mathfrak b$. All increments would vanish almost
everywhere for rational times. By continuity in regular boxes
this would make $S$ locally constant vertically as well as
horizontally, contrary to its periods.
Average the forward $\mathcal A$-orbit of $J_{**}$ and take a
limit. This is an affine-invariant vertical joining sharing
that nonconstant strip observable. Its components are recurrent
almost surely by the preceding observation, so
Lemma~\ref{strip} makes the average limit diagonal.
But all $\mathcal A^nJ$ are recurrent, ergodic and nondiagonal.
Proposition~\ref{isolate} bounds their distance integrals below
by $\epsilon_0$, hence also those of every $\mathcal A^jJ_*$ and $\mathcal A^jJ_{**}$
and of the average limit. This is impossible.
\end{proof}

\section{Returning to arbitrary integer times}
\label{transfer}

We now prove (PM). Fix one of the constructed paths. Take
\emph{any} sequence $q_j\to+\infty$ along which the old graph
laws $(x,T^{q_j}x)_*\mu$ converge weakly on $[0,1]^2$ to
$\rho$. Choose $n_j$ so $1\le\ell_{n_j}q_j\le\lambda_+$
by the last crossing of one. Pass to a subsequence with this
product tending to $t$ and with convergence of the marked
data at all fixed integer displacements from $n_j$.
The aim is a lower bound on $\rho$ by a fixed multiple of
$\mu\otimes\mu$, uniform in the sequence.

\subsection{The joint law and the two limits}

At stage $m$ sample $x$ uniformly on the old interval and
$z$ independently uniformly in $[0,1)$. In tower $i$, floor
$l$ of $x$, use its bottom coordinate divided by $\ell_m$
and height $\ell_m(l+z)$ to form a point $p$ in the
normalized rectangles. This is exactly area measure:
the two coordinate changes have reciprocal Jacobians.
Do the same for $y=T^{q_j}x$ with the \emph{same} $z$
to obtain $p'$. Record the joint law of $(x,y,p,p')$.
In these coordinates $p'$ is exactly $V_{\ell_m q_j}p$ for
the suspension at level $m$. Advancing by a symbol recodes
both points by the same stacking map, with the fractional
height retained; subtract or add the whole prefix heights
and rescale. This becomes the affine map from the earlier
to the later limiting chart. All one-step cuts are null
for the area marginals.

First, for fixed $a\ge0$ and $m=n_j-a$ the limiting geometric
pair is the actual graph of vertical time
$t\lim_j(\ell_{n_j-a}/\ell_{n_j})$ on the chart at $-a$.
The time is bounded for each fixed $a$; its cuts are
marginally null. By Proposition~\ref{nc}, the integral of
the flat distance against that graph is at least $\kappa_0$
for every $a$ above a common bound.

Second, in this limiting symbolic past take stretches of
$\PP$ arbitrarily far back whose lengths tend to infinity.
They exist by the bounded-gap assertion of
Proposition~\ref{params}, which passes to the limit for
each prescribed length. Average point masses on the shifted
histories over central subintervals of these stretches,
with lengths and distances to both ends tending to infinity.
Take a weak limit of those averages. Include in each history
the full array of joint laws and the phase data specified
below, at every integer displacement; include them already
in the first extraction. These are countably many bounded
measures on fixed compact spaces, using the disjoint closed
rectangles with coordinates divided by their respective
dimensions if necessary. Thus the extractions are metrizable
compactness arguments. Almost every state of the resulting
law is realizable by a diagonal sequence of actual levels
$m\to\infty$ and times $q_j$, since it belongs to the closure
of the shifted first limits. There is no uniform long-time
continuity assumption in this step.

The state law is stationary by telescoping. Its geometric
model is the periodic $M$ by contraction on both sides. Write
$\calJ$ for the joint law at a sampled state, $J_0$ for its
geometric projection. The old projection is $\rho$, and
$J_0$ is a vertical self-joining with
\begin{equation}
                \int\dist\,dJ_0\ge\kappa_0.                  \label{off}
\end{equation}
Fixed-time invariance passes from the graphs by the area
marginals. The law of $J_0$ is $\mathcal A$-invariant by
one-step recoding. Thus almost surely almost every vertical
ergodic component of $J_0$ is recurrent by
Section~\ref{twists}.

\subsection{From phase laws to the transverse projection}

Use a countable uniformly dense family of continuous
mean-zero tests on $[0,1]$. For each $f$ on the list record
the weak limit $\nu_f$ of $(\phi_m)_*\sigma_f$ where
$\phi_m(\omega)=\omega h_m\bmod\Z^d$. For each realizing
sequence this is atomless by Proposition~\ref{old}.
It advances to the next state by right multiplication by
$\PP$ on the torus.

Put $L=\{\theta\in\R^d:\theta v=0\}$ and let $\pi$ denote
reduction modulo one. By irreducibility $L$ contains no
nonzero integral row. At each state take the difference of
two independent samples from $\nu_f$, that is, use the
difference pushforward of $\nu_f\otimes\nu_f$ without needing
normalization. Average these measures over the stationary law.
The result is invariant under $\PP$. Its restriction to $\pi L$
lifts uniquely to a finite invariant measure on $L$: this is
a measurable inverse by compact exhaustion and intertwines
both actions. A hyperbolic linear map on real space has only
zero recurrent, by its stable and unstable decomposition.
Thus the restriction is concentrated at zero. Yet the product
at each state gives no mass to equality. We conclude that
almost surely $\nu_f$ gives zero mass to \emph{every} coset
of $\pi L$: a single positive-mass coset would give positive
pair mass to the difference event. This avoids intersecting
uncountably many full-measure sets. Since $rv=0$, arbitrary
translations by real multiples of $r$ preserve this conclusion.

\subsection{A domination estimate for the floor sums}

For the true level $m$ and label $i$ let $f_i(l)$ denote
the average on floor $l$, starting at zero, extended by
zero outside the tower. For an interval $I$ of a fixed mesh
in first height, write
\[
  P_{i,f}^{I}(\omega)=\sum_{\ell_m l\in I} f_i(l)e(-l\omega)
\]
and omit $I$ for the full sum. For $f,g$ on our list and
labels $i,k$ record the complex measures
\begin{equation}
 M_m^{I}=(\phi_m)_*
 \left[\ell_m e(q_j\omega)
      \overline{P_{i,f}^{I}(\omega)}P_{k,g}(\omega)\,d\omega\right],
                                                            \label{matrix}
\end{equation}
as well as their total variations and the diagonal positive
measures formed with $\ell_m|P_{i,f}^{I}|^2$ and
$\ell_m|P_{k,g}|^2$ under the same pushforward. Here
$d\omega$ is probability Haar measure on the circle.
Use all intervals for a sequence of meshes decreasing to
zero. Variations are bounded by Parseval. We claim that at
almost every state every recorded limit $\zeta$ of the
variations charges no coset of $\pi L$. In particular the
projection in Proposition~\ref{twist} is atomless.
It suffices to prove the assertion for the diagonal measures
since half the sum dominates the variation.

Here is the domination proof. Fix a realizing sequence,
$h=h_{m,i}$, and replace the cutoff by $\psi(l/h)$ for a
fixed $\psi\in C_c^\infty(0,1)$. Write $P^\psi$ for the
corresponding polynomial. Consider
\[
 S_s(\omega)f(x)=\sum_{a\in\Z}
        \psi(a/h+s)e(-a\omega) f(T^a x).
\]
Its average on floor $l$ at $s=l/h$ is $e(l\omega)P^\psi(\omega)$,
since the contributing iterates all stay in the tower.
Jensen's inequality, disjointness of floors and the
one-dimensional Sobolev bound for the supremum over $s$ yield
\[
 h\ell_m w_{m,i}|P^\psi(\omega)|^2
 \le C\int_0^1(\|S_s(\omega)f\|_2^2+
                   \|\partial_s S_s(\omega)f\|_2^2)\,ds.
\]
For $\psi$ or $\psi'$ the multiplier at frequency $u$ is
bounded by $C_\psi h(1+h\near{u-\omega})^{-2}$ by the trivial
bound and two finite differences of the weights, with
$\ell^1$ norm of second differences $O(h^{-1})$. The spectral
theorem gives
\[
 \ell_m |P^\psi(\omega)|^2\le C_\psi\int
       h(1+h\near{\omega-u})^{-4}\,d\sigma_f(u).
\]

After pushforward, integrating a continuous test $B$ against
the majorant without $C_\psi$ gives
\[
 \int\!\int_{-h/2}^{h/2}
   B(\phi_m(u)+z h_m/h)(1+|z|)^{-4}\,dz\,d\sigma_f(u).
\]
This tends by bounded tails and weak convergence to the
integral of $B(\theta+z r/r_i)$ against
$d\nu_f(\theta)(1+|z|)^{-4}\,dz$. This average of translates
charges no coset as proved above. Thus neither does any
smoothed diagonal limit.

For sharp $I$, approximate the relative-height cutoff for
$r_i x\in I$, $0<x<1$, by smooth functions between zero
and one, differing only on collars of total length $\epsilon$.
Since $\ell_m h\to r_i$ the additional endpoint discrepancy
is $o(1)$ in relative length. Parseval and bounded floor
values bound the squared $L^2$ error of the polynomials
multiplied by $\sqrt{\ell_m}$ by $O_f(\epsilon)+o(1)$.
Cauchy--Schwarz gives a variation error $O_f(\sqrt\epsilon)$
between limiting diagonal measures, after further extraction
for the smoothings. This proves the claim, including the
case of an unrestricted sum.

\subsection{Twisting the comparison before passing to a limit}

Fix one state satisfying all the preceding full-measure
conditions and a realizing sequence. For the true comparison
graph $J_m$ put $C_m(p)=c_{\ell_m q_j}(p)$ in that stage's
count coordinates. For each \eqref{matrix} take a further
weak limit of
\begin{equation}
  e(-\theta C_m(p))\,M_m^{I}(d\theta)\,J_m(dp,dp').
                                                             \label{joint}
\end{equation}
Its variation is dominated by $\zeta\otimes J_0$, since
this is the limit of the products of the two positive
majorants at the fixed state. This use of a fixed state
matters: averaging changing products first need not give a
product of their averages.

For fixed time $b$ simultaneous vertical motion preserves
$J_m$ and
\[
 C_m(V_b p)=C_m(p)+c_b(p')-c_b(p).
\]
Consequently, if $L_m$ denotes \eqref{joint} and $R_b$ acts
by the simultaneous flow, then
\[
 \int B\,dL_m=
 \int (B\circ R_b)e\big(\theta(c_b(p)-c_b(p'))\big)\,dL_m .
\]
Pass to the limit for continuous $B$: short counts and flows
converge off fixed-time cuts missed by the area marginals,
and the variation majorants allow removal of arbitrarily
small neighborhoods of those cuts. No limit of the large
counts is asserted. Thus the limiting density relative to
$\zeta\otimes J_0$ satisfies \eqref{tw} for rational $b$.
Disintegrate over the vertical ergodic components of $J_0$.
The countable equations persist there, the components are
almost surely recurrent, and Proposition~\ref{twist} proves
that every limit of \eqref{joint} vanishes off $p=p'$.

\subsection{Recovering the original correlations}

For every continuous $\Psi$ of the geometric pair supported
off the diagonal, we claim
\begin{equation}
  \int \overline{f(x)}g(y)\Psi(p,p')\,d\calJ=0.             \label{recover}
\end{equation}
Use local rectangle coordinates rescaled to the limiting
rectangles for $\Psi$; seams are marginally null. In the
actual comparisons replace $f,g$ by their floor means with
vanishing uniform error, since the floor meshes shrink.

Freeze a first bottom coordinate in label $i$. As the
initial height varies, it breaks into boundedly many intervals
on each of which the final occurrence, label $k$, bottom
coordinate and count $C$ are fixed. Indeed varying that
height only adds a bounded length to a single itinerary
whose roofs are bounded below. The second height is the first
plus $\ell_m(q_j-h_m C)$. On a complete mesh cell $I$ of
length $\eta$ inside such an interval the integral in height
of the old product therefore differs by $O_{f,g}(\ell_m)$
from
\begin{equation}
 \ell_m\sum_{\ell_m l\in I}
       \overline{f_i(l)}\,g_k(l+q_j-h_m C)
             =\int e(-\theta C)\,dM_m^{I}(\theta).          \label{cell}
\end{equation}
The error is at the two endpoints only, because the same
fractional coordinate was used for both towers.
The equality follows by expanding \eqref{matrix}; the
frequency to be set to zero is $l-l'+q_j-h_m C$.

Replace the product pointwise on a cell by $\eta^{-1}$
times the right side of \eqref{cell} at the actual labels
and counts. Its modulus is bounded by
$(1+2\ell_m/\eta)\|f\|_\infty\|g\|_\infty$, even on
incomplete cells by zero extension. The incomplete cells,
including those meeting a target seam, have total height
$O(\eta)$. On complete cells the oscillation of $\Psi$ is
at most a common modulus $\omega_\Psi(C'\eta)$.
Thus the total integral error is
$O_{f,g,\Psi}(\eta+\omega_\Psi(C'\eta)+\ell_m/\eta)$.
After integrating over bottom points the replacement is
the sum over $i,k,I$ of \eqref{joint} tested against
\[
 \eta^{-1}\Psi(p,p')\,\ind_{\{p\text{ in }i,\ 
       \text{height}(p)\in I,\ p'\text{ in }k\}} .
\]
These tests have null discontinuity sets for the limiting
variation majorant. At fixed mesh each term tends to zero
by the preceding subsection. Let $\eta\downarrow0$ to
obtain \eqref{recover}.

Finally the law $\calJ$ is invariant under $T\times T$
on the two old coordinates alone. In the actual laws
applying $T$ simultaneously just moves both geometric
coordinates by time $\ell_m$, giving vanishing displacement
in probability by the area marginals; the cuts of $T$ are
also null. Thus both old conditional marginals given the
geometric pair are Lebesgue almost surely, by ergodicity
and extremality of $\mu$ among invariant probabilities.
Now \eqref{recover}, density and disintegration say that
the conditional old pair is product Lebesgue almost surely
where $p\ne p'$. By \eqref{off} this region has mass at
least $\kappa_0/\diam M$. Hence
\begin{equation}
               \rho\ \ge\ \frac{\kappa_0}{\diam M}
                               \,\mu\otimes\mu .            \label{rho}
\end{equation}
This holds for every old graph limit and is uniform over
the selected compact parameter family. Approximate measurable
indicators in $L^1$ by continuous functions in $[0,1]$;
the fixed marginals make the error uniform over all these
couplings. This proves (PM) for all integer times in the
stated liminf sense.

\section{Genuine cuts and the passage to odd sizes}
\label{finish}

\subsection{Even permutations and localization}

First take $N=d=2g\ge4$. We have proved the required
dimension and partial mixing for reversal. In fact the
construction works inside every nonempty open set of any
permutation admitting a finite Rauzy path to reversal, with
relabelling allowed. Indeed by \cite[Theorem 3.3]{AL}
almost every starting point there visits the labelled
reversal cylinder $\Delta$ (using a fixed corresponding
labelling) infinitely often. The successive inverse branches
to these visits have images of $\Delta$ shrinking to the
starting point: take disjoint occurrences of the positive
word $B$ and use projective contraction. Choose a sufficiently
late visit to lie inside the specified open set with its
entire inverse image of $\Delta$.

Use this path as the initial path throughout the proof;
in particular the heights in (I) count original iterates
through that path. Proposition~\ref{params} and
\eqref{rho} give the desired compact families.
We have not used a claim that partial mixing is preserved
by inducing. In particular we may take the bottom order
\begin{equation}
                   d-1,\ 0,\ d-2,\ d-3,\ldots,1,          \label{even}
\end{equation}
with top $0,1,\ldots,d-1$. This order is reached from
reversal by one top win, and $d-2$ more top wins lead back
to reversal. There are no adjacent increasing consecutive
labels in the bottom row, so every interior cut is genuine.

\subsection{Odd permutations by changing the origin}

A mere subdivision would give an additional parameter but
no new discontinuity. Instead put $N=d+1$ with $d$ even
as above. For \eqref{even} let the length vector be
$x=(x_0,\ldots,x_{d-1})$. On the circle the last and first
pieces have a common translation by $x_{d-1}$ modulo one:
the image of the last piece starts at zero and the image
of the first immediately follows it. Choose $0<b<x_0$.
Move the origin by $b$, that is, replace $T$ by
$R_{-b}TR_b$, where $R_s$ is rotation by $s$ on the unit circle.
With the new cut the resulting interval exchange has lengths
and bottom order
\begin{align}
 y&=(x_0-b,\ x_1,\ldots,x_{d-2},\ b,\ x_{d-1}),          \label{oddx}\\
 &\hspace{12mm}d,\ 0,\ d-2,\ d-3,\ldots,1,\ d-1 .        \label{oddp}
\end{align}
Indeed put $S=1-x_{d-1}$. In the new coordinates the
common circular translation applies on $[S-b,1)$ and
$[0,x_0-b)$. Its representative jumps from one to zero
at $S$. Thus $[S-b,S)$ maps to $[1-b,1)$ and $[S,1)$
maps to $[0,x_{d-1})$. The new initial piece maps to
$[x_{d-1},x_{d-1}+x_0-b)$; the remaining images, shifted
by $-b$, fill the gap in decreasing label order.
This verifies both formulas even when $b>x_{d-1}$.
No consecutive labels occur adjacently in increasing order
in \eqref{oddp}. For example the passage from four to
five pieces sends $3021$ to $40213$.

Formula \eqref{oddx} is an affine bijection onto the full
open $(d+1)$-length simplex: recover $b=y_{d-1}$,
$x_0=y_0+y_{d-1}$, $x_{d-1}=y_d$ and leave the middle
coordinates unchanged. Its inverse is Lipschitz as well.
The preimage of a nonempty open set contains a product
of a nonempty open set in $x$ and a closed nontrivial interval
of $b$'s. On the first choose one of the even families;
on the second use normalized Lebesgue measure. Their product
gains a power of the radius in the ball estimate of
Section~\ref{place}, giving dimension at least
$d-\eps=N-1-\eps$. The common coefficient is unchanged
by conjugation. This proves Theorem~\ref{main}.
\hfill$\square$

\subsection{What the dimension statement says}

Let $E_\alpha$ be the lengths satisfying (PM) with the
specified coefficient in an open set of one of the two
displayed orders of the appropriate size, or in the whole
parameter space. Nesting and countable stability give
\[
 \dH\!\left(\bigcup_{\alpha>0} E_\alpha\right)
   =\lim_{j\to\infty}\dH E_{1/j}=N-1 .
\]
Indeed every constructed compact family lies in some
$E_{1/j}$, and the ambient dimension is $N-1$.
If total length is free, normalizing the measure on each
interval, dilation is a conjugacy and a product with the
scale interval $[1,2]$ gives dimension $N$ in the length cone.

For perspective, in the indicated even classes partial
mixing has zero Lebesgue measure. Almost every path visits
the cylinder $V$ followed by reversal widths $w_{d-1}>1-u$
infinitely often for each $u=1/j$, $j\ge3$, by the same
recurrence theorem. After $V$, every old height is at most
$C h_{d-1}$ by entrywise comparison of its columns.
At least $1-2u$ of the normalized base returns from the
last letter to itself by the induced map. Through all
$h_{d-1}$ floors this gives old displacement at most the
base length on a set of measure at least
$(1-2u)/(1+(C-1)u)$. Taking $u\downarrow0$ through later
visits gives rigidity, excluding (PM). The odd order has
the same nullity by \eqref{oddx} and Fubini.

\section{Separating the return counts}\label{sharpstart}

We now return to the even construction,
including the option of a fixed initial path. In particular $d$ is
even, and $k$ is the grouping parameter of Section~\ref{place}, not
the number of intervals. We need one refinement of the parameter
selection. The point is not to separate the entries of a single
integer height row, but to rule out any fixed integral relation
\emph{in any limiting normalized height row}.

\begin{prop}\label{rowind}
Proposition~\ref{params} holds with the additional requirement
\[
       r_i v\ne0\qquad (0\ne v\in\Z^d)
\]
at every stage of every two-sided limiting history. This does
not change the dimension conclusion.
\end{prop}
\begin{proof}
As in Section~\ref{place}, write $\widehat h_s=h_s/\|h_s\|$.
Take $k$ large enough that $C_0<a_0 k/8$. Fix a small $c'>0$
with $C_1c'<a_0/8$ and decrease the final forced-density
parameter $\delta$ so that $2\delta<c'$. Here the constants
are those of \eqref{diam}--\eqref{word}. In addition to the
tests there, impose the following one on every window starting
at $s\ge1$ of length $n\ge L$ with at most $c'n$ forced symbols:
\begin{equation}\label{rowtest}
 |\widehat h_{s+n}v|>e^{-a_0kn/2}
       \quad\text{for every }v\in\Z^d,\quad 0<\|v\|\le n.
\end{equation}

Condition on any prefix up to $s$. The incoming row is
projectively in $\cH_0$ by the first split return. For a
fixed $v$ causing failure, the \emph{entire} reverse height
cylinder of the window, normalized on the unit sphere, lies
in the strip
\[
          |xv|/\|v\|\le 2 e^{-a_0kn/2}.
\]
Indeed the diameter is at most $C e^{-a_0kn}$ since a symbol
has at least $k$ split returns. The strip has volume at most
$C' e^{-a_0kn/2}$ uniformly in $v$: rotate the sphere to
a coordinate equator and use the bounded density there.
The change of normalization on the compact section has
bounded distortion. Reverse cylinders of the same length
are disjoint up to boundaries. Summing \eqref{word} over them
and then over the vectors gives conditional failure probability
\[
 C n^d \exp\{(C_0+C_1 k c'-a_0k/2)n\}
             \ \le\ C n^d e^{-a_0kn/4}.
\]
This is one more exponentially small term in the failure budget
at that start and length. The same tree-capacity argument works
after decreasing $\gamma,\xi$ and increasing $L$ if necessary.
The ball estimate is unchanged since it used only $\xi<1$.
This is a simultaneous avoidance argument, not a conclusion
about typical paths after conditioning on survival.

Keep the binary forced/free marks when taking two-sided limits,
passing to a further subsequence if necessary. Fix any endpoint
in such a limit and examine the $n$ symbols immediately preceding
it. If there are arbitrarily long windows of this form with at
most $c'n$ forced symbols, choose one such finite $n$ exceeding
$L$ and $\|v\|$. The non-strict version of \eqref{rowtest}
passes to the limit for this fixed window, proving the assertion
for $v$. The unit normalization and the area normalization differ
only by a positive scalar.

In the other case, all sufficiently long such windows have more
than $c'n$ forced symbols. From Section~\ref{place}, after
deleting one consecutive run of forced symbols at most $\delta n$
forced symbols remain. This finite-window fact passes to the limit.
Consequently one run supplies more than $(c'-\delta)n$ symbols
and all others combined supply at most $\delta n$.
For large $n$, $(c'-\delta)n>\delta(n+1)$, so the dominant run
cannot change when we add one symbol at the left. More explicitly,
the old run must be contained in the dominant maximal run of the
longer window. Its right end is fixed and its length tends to
infinity. Thus the past consists of an infinite tail of copies of
$\PP$ followed by a finite suffix. At the end of the tail
the incoming row is the Perron row by contraction. Its entries
are rationally independent by irreducibility, as in
Section~\ref{isolation}. Multiplication by the unimodular
suffix preserves this property.
\end{proof}

\section{Exact alignments and singular mass}\label{exacttransfer}

Fix one of the even exchanges just selected. Write
$\Pi_0=\mu\otimes\mu$ and $\Delta_\mu=(\id,\id)_*\mu$.
The following argument needs the full conditional conclusion
of Section~\ref{transfer}, not merely the positive lower bound
in \eqref{rho}. In fact, the upper bound on singular mass
proved in this section does not need Proposition~\ref{rowind};
independence enters only when we realize the bound in Section~15.

\subsection{The two kinds of diagonal}

Take any $q_j\to+\infty$ with graph laws converging to $\rho$,
and make the first extraction in Section~\ref{transfer} at
$n_j$, with $q_j/H_{n_j}\to t\in[1,\lambda_+]$.
Thus we have a limiting chart $X_0$ with area $m_0$ and
earlier charts $X_{-a}$ corresponding to $n_j-a$.
Write $G_a:X_0\to X_{-a}$ for unstacking, and put
\[
 S_a=\lim_j H_{n_j}/H_{n_j-a},\quad
 DG_a=\diag(S_a^{-1},S_a),\qquad
 d_a(p)=\dist_{X_{-a}}\big(G_a p,G_a V_t p\big).
\]
In particular $S_0=1$ and $V_{S_a t}G_a p=G_a V_t p$.
All assertions about trajectories omit the common null set of
cuts at countably many stages. For any additional descent of
$l$ levels write $S_{a,l}=S_{a+l}/S_a$. Every one-step ratio
is in $[\lambda_-,\lambda_+]$.

Call $p$ \emph{aligned at depth $a$} if $G_a p$ and $G_a V_t p$
have the same rectangle label and exactly the same local height.
Their horizontal coordinates need not agree. Write $E_a$ for
this set. Further unstacking chooses the same subword occurrence
for both points because that choice depends only on label and
height. Consequently
\[
 E_a\subset E_{a+1},\qquad E=\bigcup_{a\ge0} E_a,\qquad
                 A=m_0(E)=\lim_a m_0(E_a).
\]
On $E_a$, the horizontal distance contracts at all further
steps, so $d_b(p)\to0$ as $b\to\infty$. We call $A$ the
\emph{alignment mass} of this comparison. In contrast, the old
diagonal $\Delta_\mu$ refers to equality of points in the
\emph{original} interval.

\begin{prop}\label{exactbound}
The original limit satisfies $\rho\ge (1-A)\Pi_0$.
\end{prop}

Here is the issue. At a very late stage the geometric pair
may be close to the diagonal with no equality of heights at
any fixed stage. We first show that a singular part in the old
coordinates requires just such closeness along a subsequence,
and then prove that it cannot be supported on these inexact
returns.

\subsection{What the conditional product conclusion implies}

In the first limiting law let $p$ denote the geometric source
at depth zero. The entire geometric pair at depth $a$ is a
function of $p$, namely $(G_a p,G_a V_t p)$, while the old
pair $(x,y)$ is retained. This follows by the one-step recoding
and marginally null cuts in Section~\ref{transfer}. Decompose
$\rho$ with respect to $\Pi_0$ and choose a Borel set $Z$
of $\Pi_0$-measure zero carrying its whole singular part.
Define a measurable function $0\le f\le1$ by
\[
 f(p)=\Pr\{(x,y)\in Z\mid p\},\qquad
                 \int f\,dm_0=\rho(Z).
\]
There is a sequence $a_j\to\infty$ with
\begin{equation}\label{singdist}
                 \int f\,d_{a_j}\,dm_0\longrightarrow0 .
\end{equation}
Indeed, average over the interiors of the long prescribed runs
in the limiting past as in Section~\ref{transfer}. At almost
every state of the resulting stationary law the old pair,
conditionally on a nondiagonal geometric pair, has law
$\Pi_0$ by \eqref{recover} and the paragraph following its proof.
Thus the integral of $\ind_Z(x,y)\dist(p_1,p_2)$ is zero at
almost every such state, since on the diagonal the distance
itself vanishes.

To justify passage through the averages, approximate $\ind_Z$
in $L^1(\rho)$ by continuous functions. Every state, before and
after taking limits, has old marginal $\rho$, and chart diameters
are bounded by a constant $D$. The integral error is therefore
at most $D$ times the approximation error, uniformly. The
distance integrals with continuous old tests pass to the limit
by chart convergence and null seams. Hence the averages of
$\int f d_a\,dm_0$ tend to zero along the extracted runs.
Nonnegativity gives \eqref{singdist}. In particular we only
conditioned \emph{after} the first limit: no uniform approximation
of $\ind_Z$ under the original graph measures is asserted.

\subsection{A small nonzero height error must separate}

Let $0<r_-\le r_+$ bound the rectangle heights from below and
above, and let $M_*$ bound the entries of the positive one-symbol
matrices. All normalized widths are at most one. Use the constants
$\kappa_0,R$ of Proposition~\ref{nc}.

\begin{lem}\label{escape}
There exist $\delta_0,\eta>0$ with the following property.
At depth $a$ take two vertical segments in the same rectangle
of height $r$, at any two regular bottom coordinates. Compare
heights $u$ and $u+b$ over their full overlap
\[
           J=(0,r)\cap(-b,r-b),\qquad 0<|b|<\delta_0 .
\]
After every sufficiently long additional descent, the mean
distance of the resulting pairs over $J$ is at least $\eta$.
The waiting time may depend on $|b|$; the lower bound does not.
\end{lem}

\begin{proof}
Choose $0<\epsilon<r_-/2$ with $D\epsilon<\kappa_0/2$
and put $\delta_0=\epsilon/\lambda_+$. Descend $l$ steps,
where $l$ is maximal with $S_{a,l}|b|\le\epsilon$. Set
$S=S_{a,l}$, $B=Sb$. Then
\[
          l\ge1,\qquad \epsilon/\lambda_+<|B|\le\epsilon.
\]
Call $X_{-a-l}$ the intermediate chart and denote its heights
and widths by $r'_i,w'_i$.

The full original height, expanded to $Sr$, is a word of
intermediate rectangles. Write $N_i$ for the multiplicity of
$i$. The column of counts is a positive one-symbol matrix times
a nonzero nonnegative column (possibly a unit column).
Thus $\max_i N_i\le M_*\min_i N_i$. From $Sr=\sum_i N_i r'_i$
we obtain
\[
       N_i/S\ge c:=r_-/(d M_* r_+)\ge c w'_i.
\]
In each occurrence of $i$ retain just the heights
$z\in I_i=(0,r'_i)\cap(-B,r'_i-B)$. These place both points
in that same occurrence and are automatically inside the
expanded overlap. In original units the element of length
is $dz/S$.

Let $U$ denote the factor of any further descent, with affine
map $G$ from the intermediate chart. Put
\[
 d^G(p)=\dist(Gp,G V_B p),\qquad
 \bar d_i(z)=\frac1{w'_i}\int_{\text{base }i} d^G(\xi,z)\,d\xi .
\]
On the retained heights we may compare the actual pair with
$(\xi,z),(\xi,z+B)$ at an arbitrary common bottom coordinate
$\xi$ in $i$. Each point moves horizontally by at most one in
the intermediate chart, hence by at most $1/U$ after applying
$G$. Averaging in $\xi$, the distance integral over $J$
after both descents is therefore at least
\begin{align*}
 \sum_i (N_i/S)\int_{I_i}\bar d_i(z)\,dz -2|J|/U
 &\ \ge\ c\sum_i w'_i\int_{I_i}\bar d_i(z)\,dz -2|J|/U\\
 &\ \ge\ c\left(\int d^G\,dm_{-a-l}-D|B|\right)-2|J|/U .
\end{align*}
Here $m_{-a-l}$ is intermediate area. The omitted height in
each rectangle is $|B|$ and the widths sum to one. By area
preservation and the intertwining of the flows, the last
area integral is the mean displacement in the final chart
at time $UB$. It is at least $\kappa_0$ once $U|B|\ge R$
by Proposition~\ref{nc}. Divide by $|J|\le r_+$ and take $U$
large. We may use $\eta=c\kappa_0/(4r_+)$.
\end{proof}

\subsection{Using the estimate on a measurable subset}

\begin{proof}[Proof of Proposition~\ref{exactbound}]
We claim $f=0$ almost everywhere off $E$. Suppose otherwise
and choose $\tau>0$ so that
\[
                 Q=\{f\ge\tau\}\setminus E
\]
has positive area. Then $\int_Q d_{a_j}\,dm_0\to0$.
Pass to a subsequence with these integrals at most $2^{-3j}$.
At depth $a_j$ the area within $2^{-j}$ of the source rectangle
edges is $O(2^{-j})$ uniformly, by bounded dimensions and
finitely many edges. Since $G_{a_j}$ preserves area, the
Borel--Cantelli lemma and Markov's inequality show that for
almost every $p\in Q$ and all large $j$, the source is outside
that collar and $d_{a_j}(p)<2^{-j}$. A path of length less
than $2^{-j}$ from the source then stays inside its rectangle.
Thus the two labels agree and the absolute height difference is
less than $2^{-j}$. It is not zero, by the definition of $Q$.

We give the localization detail to ensure we are entitled to use
a bound on a \emph{whole} overlap. In $X_0$ choose a rectangle
and a fixed source bottom coordinate $x_0$ such that the vertical
section $Q_{x_0}$ has positive length,
\[
         \int_{Q_{x_0}} d_{a_j}(x_0,z)\,dz\longrightarrow0 ,
\]
and the preceding pointwise conclusion holds almost everywhere
there. This is possible by Fubini and summability of the integrals.
We can also avoid all exceptional trajectories and cuts up to
one-dimensional null sets. Take a Lebesgue density point $z_0$
of the section with these properties and not on any of the
countably many subdivision boundaries.

At fixed $x_0$, let the source label be $i$. The target is
obtained by travelling for $z+t$ from the bottom. On each
fixed target occurrence of label $h$ and prefix count $C$ the
only height conditions are
\[
             0<z<r_{0,i},\qquad 0<z+t-r_0 C<r_{0,h}.
\]
Indeed the itinerary from the bottom is already fixed.
Both bottom coordinates are constant there. Now unstack
the two labels to any depth $a$ and fix one suboccurrence
on each side. Their two new height conditions imply the old
ones, since each suboccurrence is contained in its parent.
They give exactly the full overlap of those two suboccurrences,
in coordinates of slope $S_a$ with respect to $z$.

Apply this observation to the interval $K_j$ containing $z_0$
at depth $a_j$. Its length is at most $r_+/S_{a_j}\to0$.
For all large $j$ it is an overlap of the kind in
Lemma~\ref{escape}, with equal labels and nonzero offset
of modulus less than $\delta_0$. Choose \emph{one fixed}
such $j$ so large that
\[
              |K_j\setminus Q_{x_0}|<\eta |K_j|/(2D).
\]
The density theorem applies also to these possibly uncentered
intervals by enclosing each in a centered interval of twice
its length. For all sufficiently large $k>j$, the mean of
$d_{a_k}(x_0,z)$ on this same $K_j$ is at least $\eta$,
since the change to the overlap coordinate has constant
Jacobian. It follows that
\[
        \int_{Q_{x_0}} d_{a_k}(x_0,z)\,dz
                 \ \ge\ \eta |K_j|/2>0.
\]
This contradicts convergence on the fixed section. Freezing
$j$ before sending $k$ to infinity is what allows an arbitrarily
small nonzero offset.

Thus $\rho(Z)=\int f\,dm_0\le m_0(E)=A$. Finally, (PM) from
The first construction implies weak mixing. Indeed $T$ is ergodic, and any
nonconstant eigenfunction can be normalized to modulus one.
Along a sequence of powers with eigenvalues tending to one,
the indicator of a continuity arc of intermediate probability
in this factor returns to itself in measure. Its correlation
with the complementary indicator tends to zero, contradicting
(PM). Thus $T\times T$ is ergodic for $\Pi_0$ by the weak mixing
criterion. Since $\rho$ is $T\times T$-invariant, uniqueness of
Lebesgue decomposition and ergodicity make its absolutely
continuous part exactly $(1-\rho(Z))\Pi_0$. This proves the bound.
\end{proof}

\section{One integer sequence realizes the bound}\label{sharpfinish}

For this fixed $T$, let $\mathcal L(T)$ be the set of all
subsequential limits of $(\id,T^n)_*\mu$ as $n\to+\infty$.
This is a compact set: use weak convergence on $[0,1]^2$
and intersect the closed tails. All marginals are $\mu$,
so convergence holds on measurable rectangles by continuous
$L^1$ approximation. Define
\[
       R_T=\sup A
\]
over all first extractions of the kind in Section~14 for this
exchange. We need neither attainment by a geometric comparison
nor continuity of $A$ as a function of the chart or time.

\begin{lem}\label{hitclock}
For each comparison of positive alignment mass $A$ there
is a $\rho'\in\mathcal L(T)$ giving the old diagonal mass
at least $A$.
\end{lem}

\begin{proof}
At any fixed depth $a$ let $M=M_{-a,a}$ be the matrix expressing
level-zero counts at level $-a$ in the limiting history. For
large $j$ it is the actual matrix from $n_j$ to $n_j-a$,
since a fixed window stabilizes. At depth $a$ compare the two
points directly by the time $S_a t$ flow. If $C_a$ is the
integer count of the crossed roofs in that chart, the
target height minus the source height is
\[
                S_a t-r_{-a} C_a,\qquad
                r_{-a}M=S_a r_0 .
\]
On $E_a$ this gives $t=r_0 v$ for $v=M^{-1}C_a\in\Z^d$.
A vector occurs because $A>0$ and $E_a$ increases to $E$.
It is unique by Proposition~\ref{rowind}. In particular
\emph{every} alignment, whatever its depth and branch, gives
the very same $v$ in level-zero coordinates.

Replace the original times by the integers $q'_j=h_{n_j}v$.
Since $q'_j/H_{n_j}\to r_0v=t>0$, these tend to $+\infty$.
At each fixed depth $a$, put $m=n_j-a$. The normalized time
$q'_j/H_m$ converges to $S_a t$, so the mass of comparisons
with equal labels and count $Mv$ converges to $m_0(E_a)$.
To see this, these conditions at the limit are exactly
alignment at depth $a$. At fixed depth the flow time is bounded,
the roofs are bounded below, and the finite itineraries are
locally constant off cuts of area zero, as in Section~\ref{setup}.
We pass to the limit using the labels and counts, \emph{not}
continuity of the event of equal real heights.

For each such actual comparison the integer height difference is
\[
              q'_j-h_m Mv=0
\]
exactly. The common fractional coordinate of Section~\ref{transfer}
therefore puts both original points on the same floor interval
at stage $m$. Their distance is at most $\ell_m\to0$. For any
weak sublimit $\rho'$ and every fixed closed neighborhood
$\{|x-y|\le u\}$ with $u>0$, the closed-set inequality gives
mass at least $m_0(E_a)$. Let $u\downarrow0$ and then
$a\to\infty$ to prove the lemma.
\end{proof}

\subsection{Taking the supremum and reading off the coefficients}

Let $\mathcal D=\{(x,x):0\le x\le1\}$. Proposition~\ref{exactbound}
and Lemma~\ref{hitclock} give
\begin{equation}\label{match}
   \rho\ge(1-R_T)\Pi_0\quad(\rho\in\mathcal L(T)),
   \qquad \max_{\rho\in\mathcal L(T)}\rho(\mathcal D)=R_T .
\end{equation}
Indeed the product gives no mass to $\mathcal D$, while
$\rho\mapsto\rho(\mathcal D)$ is upper semicontinuous on the
compact set $\mathcal L(T)$. The lemma gives the reverse
inequality by taking a supremum.

Both endpoints are excluded. By \eqref{rho} every limit has
a common positive product lower bound, so $R_T<1$.
For positivity, take any two equal-letter occurrences at a
bounded stage separation as in Section~\ref{setup}. More explicitly,
inside a level-$(i+K)$ word choose the two indicated occurrences
of a level-$i$ letter $l$ at count distance $b\in\calB_i$.
The times $h_i b$ tend to infinity. The paired floors in
this one column of label $j$ at $i+K$ have mass
$h_{i,l}\ell_{i+K}w_{i+K,j}$, bounded below by positivity
and the uniform ratios. Their displacements are at most
$\ell_i$. A subsequential limit therefore charges the diagonal,
proving $R_T>0$.

Take a maximizing limit in \eqref{match}. After subtracting
$(1-R_T)\Pi_0$, the remaining mass is $R_T$ and all of it is
on $\mathcal D$. The first marginal identifies it uniquely.
Thus for $\alpha=1-R_T\in(0,1)$ we have
\[
 \boxed{\quad
 \rho\ge\alpha\Pi_0\text{ for all }\rho\in\mathcal L(T),
 \qquad (1-\alpha)\Delta_\mu+\alpha\Pi_0\in\mathcal L(T).
 \quad}
\]
The first assertion gives the all-times liminf by taking
subsequences. The second gives the claimed joint limit for
all measurable pairs along \emph{one} sequence. Taking disjoint
positive-measure sets in that limit excludes any larger
partial-mixing coefficient. Conversely, a partial-rigidity
coefficient $\beta$ would yield a graph limit giving the
diagonal at least $\beta$: sum the return inequalities on a
finite dyadic partition and refine it to the diagonal.
The same argument works for ultrafilter limits. Thus
$\beta\le R_T$.

\subsection{Dimension for all numbers of intervals}

Proposition~\ref{rowind} allows the dimension loss in the even
construction to be arbitrarily small. The argument applies to
every member of each constructed compact family, with its
own $\alpha(T)$. The initial path and localization in
Section~\ref{finish} still apply. For odd $N=d+1$, use exactly
the order \eqref{even} and the change of origin
\eqref{oddx}--\eqref{oddp}. It is a measure conjugacy, so it
transports both the inequality and the attaining sequence with
unchanged weights. The extra interval of origins raises the
dimension lower bound by one. Hence in the indicated permutation
for each $N\ge4$, every nonempty open subset of the length
simplex contains such families of dimension at least
$N-1-\eps$ for each $\eps>0$. The ambient upper bound finishes
the proof of Theorem~\ref{thm:free}. With free total length
the corresponding answer is $N$ by dilation.
\hfill$\square$

\clearpage
\part{Prescribing the coefficient}
\section{An absolute clock in every Rauzy class}\label{sec:absolute}

From now on $d$ denotes the number of exchanged intervals (the $k$
of the introduction); a lower-case $k$ in a word length may denote
a grouping parameter. We write $u$ or $\alpha$ for the prescribed
coefficient. Fix a class of genus $g\ge2$. By the standard-permutation
lemma of Rauzy induction \cite{Rauzy,Viana} it has a representative
whose first and last top letters are the last and first bottom letters.
We distinguish $K=\ker\Omega$, the radical of the intersection matrix,
from the integer grouping parameters used later. Let
$K_{\mathbb Z}=K\cap\mathbb Z^d$.
\paragraph{Polygon convention.} For the standard order, make the cellular calculation below first in a noncrossing presentation, for instance with suspension increments $+1$ at the top first letter, $-1$ at the top last letter and zero elsewhere. The two broken lines then have total imaginary increment zero and disjoint interiors. The calculation transports along the convex cone of strict suspension data by the marked zippered rectangles, with returned strips and homology labels transported as well. The two broken lines need not bound an embedded polygon for general suspension data. For other orders one can use the rectangle identifications directly or transport along Rauzy moves; no assertion of an embedded polygon at arbitrary data is needed.

Use the usual zippered-rectangle identifications of \S2 (Yoccoz, \emph{Interval exchange maps and translation surfaces}, \S\S4,7, and Avila--Leguil, \emph{Weak mixing properties of interval exchange transformations and translation flows}, \S3). In the presence of multiple marked points $Z$ the return loops form a basis of the homology of the \emph{punctured} surface, with absolute quotient by the peripheral lattice $K_{\mathbb Z}=\ker\Omega\cap\mathbb Z^d$. One description uses the polygon of paired broken lines: relative edges are a basis of $H_1(X,Z)$ (one two-cell with zero cellular boundary after side pairing), and the loops crossing individual paired edges are dual by intersection. In the first return chart these loops go up a return strip and close along the base. The intersections of the loops are $\Omega$ up to a global sign; equivalently use the base translations $\delta$ and vertical roof $r$,
\[
             \delta^t=\Omega\lambda,\qquad r^t=-\Omega\tau
\]
in the convention of Part~\ref{part:direct}, where $(\lambda,\tau)$ are horizontal and imaginary relative periods. Thus the loop periods $(-\delta v,rv)$ annihilate the peripheral lattice. Absolute homology is unimodular symplectic, so the radical on punctured homology is exactly peripheral. Rauzy products $M$ transport these loops later to earlier, sending a peripheral basis of all small circles modulo their one sum relation to such circles up to permutation. Consequently their restrictions to $K$ and the inverses there are uniformly bounded; $K=K_\mathbb Z\otimes\mathbb R$. For varying orders this uses fixed bases at the finitely many vertices. For a loop the updates are
\[
 M^t\Omega M=\Omega,\qquad (\lambda,\tau)\mapsto(M^{-1}\lambda,M^{-1}\tau)
\]
before diagonal rescaling. Write $E=\{w\text{ row}:wK=0\}$. Row multiplication preserves $E$, and the action there is symplectic (dual to the quotient on counts).

\paragraph{Initial row.} In standard order let $f,l$ be first and last top letters. For every $c\in K$, the first and last rows of $\Omega c=0$ give
$\sum c_j=c_f=c_l$. Let $D_0=I+e_l e_f^t$ be a single top win. Start the actual exchange at the order \emph{after this arrow} and use the remaining $d-2$ arrows of the top tour as prefix to return to the standard order. At the new order every kernel vector is $D_0^{-1}c$, whose coordinate sum is zero. The all-ones old height row therefore annihilates that kernel, and the primitive integral row after the prefix belongs to $E$. It stays absolute. This is a choice of original discrete transformation, not an appeal to invariance of mixing under inducing. A further fixed prefix of loops to a split causes no change to the argument. If there are no regular marks, no increasing adjacent pair can be consecutive in both rows: their common gap identifies a regular polygon vertex of angle $2\pi$. Thus all cuts are genuine.

\paragraph{Available periodic words.} Denote the top-win and bottom-win arrows by $t,b$. A full top tour at the standard order gives $I-e_l e_l^t\Omega$. For each $i\ne l$ take $j$ top wins so that $i$ is bottom last, then a full bottom tour and the remaining $d-1-j$ top wins. Multiplying this loop by the inverse full top tour gives the conjugate of the bottom tour, namely $I+e_i e_i^t\Omega$: the top prefix fixes $e_i$ and transports the intersection form by congruence. These loops generate a Zariski-dense semigroup on the quotient. Indeed their transvection directions span the quotient, and the nonorthogonality graph is connected since $l$ meets all other letters. For completeness, identify the symplectic Lie algebra with symmetric tensors on the quotient; the one-parameter transvections give every $v_i^2$, and brackets give $v_i v_j$ whenever the pairing is nonzero. Bracketing $v_i v_l$ with $v_j^2$ gives a nonzero multiple of $v_i v_j$ plus a known multiple of $v_l v_j$. Thus all symmetric tensors occur. Pass to inverses in Zariski closure as in \S4. 

\paragraph{Compact reverse section.} Keep the entire strict suspension cone, not its height image. Normalize by $\sum r_i=1$. The closure is compact: for each letter $i$, its height is its top prefix sum before $i$ minus its bottom prefix sum before $i$, with the two terms respectively nonnegative and nonpositive. A zero height vector forces every proper prefix sum in both rows to vanish, hence $\tau=0$. The cone has nonempty interior at standard order by taking $\tau_f=1,\tau_l=-1$, all others zero. Reverse arrows are recoverable by the total sign as in \S4.2, without a rank assumption. After a positive loop all heights of any closed-cone point are strictly positive. Follow with a full top tour then a full bottom tour. Each top arrow discards the last proper bottom prefix and inserts a strictly negative bottom prefix immediately after $l$ (at position one); indeed the new prefix is minus the old last proper bottom deficit minus the winning height. Other retained prefixes keep their signs and values. Bottom arrows do the transpose. Thus the resulting loop $U$ maps the projective closed cone strictly inside and ends in $b$. Its matrix is positive.

Append $U$ to each generator above and to the empty word. Ratios still give the dense generators. As in \S4.3 apply \cite[Theorem~2]{PR} on the absolute symplectic quotient and square the resulting word to obtain a positive loop $W$ ending in $b$, with irreducible totally real absolute spectrum $\lambda_1>\cdots>\lambda_g>1$ and reciprocals, also irreducible on every positive power. Additional eigenvalues on $K$ have finite order. The projective forward diameter for $W^m$ on widths and the projective reverse diameter for $W^{-m}$ on suspension columns tend to zero: each is strictly cone preserving, by positivity or the preceding strictness. This uses the ordinary finite-dimensional Hilbert cone contraction. Equivalently, apply the positive-matrix estimate of Part~\ref{part:direct} to generators of the closed polyhedral cone, expressing each extreme-ray image as a positive combination of all extreme rays; intervening cone-preserving maps use nonnegative combinations. The cone projective metric on a fixed compact interior and Euclidean distance are comparable.

The limiting periodic surface has injective absolute periods: a rational kernel of its vertical row on the absolute quotient would be invariant, contradicting irreducibility. It has no nonidentity translation automorphism by Lemma~\ref{pair} applied to the graph: a translation has locally constant displacement modulo periods, hence one class by connectedness. There is an open neighborhood with this property also after forgetting regular marks. Otherwise transport nontrivial isometries on converging surfaces by near-isometric triangulation identifications and take a uniformly converging subsequence, also for inverses. Its limit would be a translation automorphism, hence the identity. But a nonidentity translation permutes nontrivially the finite set of rightward prongs at genuine zeros (fixing a prong forces identity by continuation). Points a small fixed distance out on these prongs have uniform positive separation. This excludes convergence to identity.

Choose $V=W^m$ with $m$ large; use delimiter $AB$ with $A=t^{H(d-1)}V$, $B=V$ as in Part~\ref{part:direct}, $H$ large enough that the initial top run is unique longest and every generating loop fits strictly inside its length. Split between $A$ and $B$. The two compact domains are the normalized images by $B$ of widths and $A^{-1}$ of suspension columns. Both are arbitrarily close to the periodic data just chosen for $m$ large, independently of $H$. In particular the compactness test of the localization argument below applies on their product. Split returns $M=BFA$ form a full branch alphabet, as in \S4, using the entire normalized reverse cone to recover arrows. The finitely many $F$ consisting of the empty loop and the generators fit without an intervening delimiter. Ratios supply Zariski density once more, so a periodic split word $P$ of some length $R_*$ with the same absolute spectral properties as $W$ exists; it need not equal $W$.

We use the invariant probability on this section. In the natural
extension the forward and reverse domains form a product. The
suspension pairing is bounded above and below there, so the invariant
density, proportional in affine coordinates to the inverse $d$th power
of the area pairing, is bounded above and below. Cylinder volumes
in either direction are comparable to $\mathcal L(M)^{-d}$, by
the projective Jacobian as in Section~\ref{branches} (the reverse
domain uses suspension coordinates). The section is a return to a
positive cylinder, with the cut moved a fixed number of arrows.
The finite framing does not change flow probabilities upon projection.
These are the zippered-rectangle suspension and inducing conventions
of \cite{Veech82,AGY,AL,Yoccoz}. In particular the first-return matrix
has a positive moment by the fast decay estimate of \cite[\S3.7]{AL};
the fixed factors moving the cut do not affect finiteness. Write
$\chi$ for the mean roof, the integral of the logarithm of the width
expansion $L$. This convention gives the suspension identity
$\Pr_{\rm flow}(B)=\chi^{-1}\int\int_0^{\log L(x)}
{\bf1}_B(g_t x)\,dt\,d\mathfrak m(x)$.

\subsection{The dynamical estimates on the absolute space}
Use the old order and prefix of this section so all true heights are in $E$. Fix a dictionary of positive blocks of $J=kR_*$ split letters including $P^k$ and the padded generators of \S4.3; weights are $\mathcal L^{-p}$ normalized with sum before normalization at least one, $p$ sufficiently close to $d$. The choices will later be blocks passing a finite pressure test. We describe how Part~\ref{part:direct} gives, at the dimension cost of the estimate in Proposition~\ref{pr:robust} below with arbitrarily small $\xi,\delta$, paths carrying the old partial mixing lower bound
\[
               1-\sup_{X,t>0} A(X,t),                            \tag{A}
\]
where $X$ ranges over limiting histories and $A$ is the alignment probability of \S14. These changes address all uses of full rank or of a single zero in that input.

\paragraph{Frequency tests.} Work on the row lattice $\Lambda_E=E\cap\mathbb Z^d$ with ambient Euclidean norm in its span. It is a full lattice in $E$, invariant under the loops. Its minimum nonzero length is at least one; a bounded rounding radius can be used. For $x\in E$ the conditions of being sufficiently close to $\mathbb Z^d$ and to $\Lambda_E$ agree, since projection of $\mathbb Z^d$ onto $E^\perp$ is discrete by rationality. Thus all small-threshold conclusions imply the tests (I), (W), (U) of Part~\ref{part:direct} in the original $d$ coordinates. All-ones times the finite prefix is primitive in the ambient lattice and hence in $\Lambda_E$.

In \S5 take the affine lines and their orthogonal displacements in $E$. Positivity still makes the norm of a nonnegative direction grow at each symbol; $E$ is invariant. The free semigroup on $E$ is Zariski dense symplectic by the padded ratios, with strictly positive second Lyapunov exponent as in \S5 (primitive exterior square is strongly irreducible and proximal in dimension $2g\ge4$). The compact space of frames, stationary argument and negative moment therefore apply on $E$. Every line correction at a good checkpoint belongs to $\Lambda_E$; pulling back by an integral inverse preserves that lattice and the primitive wedge lower bound uses the ordinary integral wedge in $\mathbb Z^d$. The counts of corrections on exceptional gaps may still use the larger ambient lattice bound. These are precisely the two probabilistic cases of Lemma~\ref{iid}, with any strictly positive probabilities on the finite dictionary. Their constants are allowed to depend on the law. The large forced-run scalar test \S3 uses the irreducible totally real degree $2g$ quotient, not the characteristic polynomial in dimension $d$.

In \S6.2 consider $p_0$ arbitrary symbols followed by $m_0$ forced copies of $P^k$ with $p_0\le\zeta m_0$. Use the singular values of the \emph{row action on $E$}, not those on all of $\mathbb R^d$. With $b_1=\log\lambda_1(P)$, $d_1=\log\lambda_2(P)$, the upper and lower bounds there follow from the simple real eigenbasis on $E$ and the bound on the arbitrary symbols and inverses. The slab estimate applies on the unit sphere of $E$ by its identical polar-coordinate proof, replacing $R_d$ by one plus a covering radius of $\Lambda_E$. The incoming actual row may not lift to a strict column in the reverse domain; this does not affect the estimate. For a word of $q$ split returns all image rows of normalized nonnegative inputs have diameter $O(e^{-a_0 q})$ by positivity (decrease $a_0$ once). If the true incoming row at the test start after the preceding word of length $T_0m_0$ belongs to an exceptional slab, the whole reverse cylinder of \emph{columns} for that preceding word projects into the slightly enlarged slab. The map from normalized columns to unit height rows has bounded density under ambient reverse volume: it is linear surjection from the normalized affine plane onto its image hyperplane in $E$, followed by bounded radial normalization, with uniformly bounded fiber volumes on the compact domain. Thus the sum of reverse volumes of the offending words is at most
\[
             C\exp(-6kd_1m_0/8)
\]
by the endpoint count and slab estimate of Part~\ref{part:direct}. Likewise in the sparse row-independence test of \S13 test only integers $v\notin K$, $\|v\|\le j$ for a $j$-symbol window. Since the orthogonal projection to $E$ of a nonperipheral integer has norm bounded below uniformly, the same strip argument bounds the reverse volume sum by $C j^d\exp(-a_0 k j/2)$ (take $R_*\ge1$).

For the present weights the conditional probability estimate for a deterministic $j$-window with $H$ prescribed sites and reverse volume sum $V_0$ is
\[
                  C e^{C_P k H+C_1(d-p)kR_* j}V_0^{1/2}.         \tag{B}
\]
Indeed restore each forced site at cost $\mathcal L(P)^{dk}$, use submultiplicativity and normalization sum at least one, then Cauchy--Schwarz with the positive moment bound at $2(d-p)$. One comparison of the entire reverse cylinder with the forward volume suffices. The same estimate holds given the outside. Choose $d-p$ small with
\[
       C_1(d-p)R_* T_0 < d_1/16,\qquad C_1(d-p)R_*<a_0/16,
\]
where $T_0$ and the spectral constants depend only on $P$ and the section. By taking the forced fractions $\delta_1$ and $c'$ in those two tests small, (B) makes both probabilities exponentially small in the tested length. Their exact exponents need not equal those printed in Part~\ref{part:direct}.

Now use \S\S6.1, 6.3, 6.4, 13 with the same forcing schedule: sparse overlapping runs are controlled by the independent test or the entering slab test; deep inside a run the positive row converges to the Perron direction with the quotient spectral gap, where the scalar arithmetic bound applies. The conditional failure budget is exponentially small at each start and length. The simultaneous tree-capacity argument then supplies laws on survivors with arbitrarily small positive prefix penalty $\xi$ for arbitrarily small positive maximum prescribed fraction $\delta$, after fixing all finite alphabets. In limit histories an infinite past of $P^k$ followed by a finite suffix has height determining the absolute class by irreducibility on the quotient; in the other case the sparse strip tests of \S13 give that result. The laws satisfy the all-window hypotheses of Part~\ref{part:direct} and include arbitrarily long periodic stretches with bounded gaps for every fixed length. The dimension estimate below applies to these laws.

\paragraph{Geometric and spectral transfer.} The towers, repeated-letter bases in $\mathbb Z^d$, and geometric chart limits of \S\S2,7 are unchanged; keep the full compact suspension column as part of a limiting chart. The actual normalized height row converges to its projected height because both auxiliary and actual rows are positive and the products contract. The spectral tests of \S7 are on the $d$ roof entries; they do not require their rational independence. In particular limiting spectral phase laws of mean-zero tests are atomless. In the noncollapse argument \S8, take the maximum of distances over pairs of outgoing rays \emph{based at the same zero}, then the maximum over genuine zeros. The incoming-ray proof applies separately at each zero; no comparison between different zeros is needed. Affine recoding permutes the zeros and their respective rays. In the estimate on horizontal translates, each discontinuity jumps between rays of a \emph{single} zero and one sums over all incoming prongs. Regular marked points give no jump. Thus the uniform lower displacement bound holds.

For \S9, the periodic vertical and horizontal scalar periods determine the absolute class because their nonzero linear functionals have rational kernels invariant under an irreducible action on the quotient. The translation-correspondence lemma already allows arbitrary zeros. In the countable-offset argument a loop of labels now gives total difference in $K_\mathbb Z$, so its horizontal increment still vanishes. This is exactly what the potential argument requires. The rest of the isolation estimate uses only the uniform displacement and positive towers.

For the phase argument in \S\S10--11 use the compact subtorus $E/\Lambda_E$ embedded in $\mathbb R^d/\mathbb Z^d$. All phase laws, including the finite floor-sum measures, are supported there because the \emph{old integer heights} were chosen in $E$. Choose bounded measurable lifts into $E$ instead of coordinatewise lifts into a cube. Every exponential of a phase paired with a count is independent of that choice. The non-Perron expanding right eigenvectors $v_j$ can be taken in the absolute quotient, paired with $E$; the dual left eigenforms are in $E$ and give forms on absolute homology. Thus on dividing two nearby phase equations there is \emph{no neutral coefficient}. The primitive functions on the absolute abelian cover and their deck-period estimates use these same forms. Use a power of $P$ fixing a zero if necessary, or simply lift the affine map arbitrarily and use the bounded defect to construct the eigenprimitive by uniform geometric summation as in \S10. In \S11 the hyperplane $\{\theta\in E:\theta v_2=0\}$ contains no nonzero lattice point by the conjugate eigenbasis; the row action restricted to $E$ has no neutral eigenvalues. Consequently the stationary difference-law lift there charges only zero on that hyperplane, which atomlessness excludes. The coset statement implies atomlessness of the scalar projection for any bounded measurable lift. Domination and the twisted-correlation argument of \S11 now apply, giving exactly the conditional product conclusion off the geometric diagonal.

Finally \S14 uses the same escape estimate and full overlaps of vertical segments. The initial qualitative partial mixing needed there follows from \S11, hence gives weak mixing. The conclusion is (A). In Lemma~\ref{exact} below every eventual alignment gives $t=rv$ for a class $v$ uniquely determined \emph{modulo $K$}, so all such alignments give the same horizontal translation $\delta v$. The converse is unchanged. Consequently, on a code whose limiting histories avoid all the forbidden windows in the pressure construction below, an alignment of mass $>1-u$ is excluded by the splitting estimate. By (A) each retained code is $u$-partially mixing as an old discrete exchange. This does not require realizing the coefficient on a prescribed target history.

\subsection{Comparison in a limiting surface}
Denote the translation flows by $\VV_t,\HH_s$ and normalized
area by $\m$. Limiting charts have compact pasts and futures for each
fixed finite alphabet. In an earlier chart the coordinate change has
derivative $\diag(S^{-1},S)$ with $S\to\infty$ along the past.

\begin{lem}\label{exact}
If the integral kernel of $r$ is $K_{\mathbb Z}$ and $A(X,t)>0$, then $t=rv$ for a unique class $v\in\mathbb Z^d/K_{\mathbb Z}$, and
\[
 A(X,t)=\m\{p:\VV_t p=\HH_{\delta v}p\}.
\]
For any real $s$, even without independence, the right hand side
with $\HH_s$ in place of $\HH_{\delta v}$ is at most $A(X,t)$.
\end{lem}

\begin{proof}
On an alignment at a given depth, close the vertical trajectory
by the horizontal segment in the common rectangle. Transport this
loop back to $X$. Its integral homology class $v$ in the return basis
has periods $(-\delta v,rv)$ by Section~2. Thus $t=rv$ and
the horizontal displacement from $p$ to $\VV_t p$ is $\delta v$.
Independence makes $v$ common to all alignments, including those
at different depths. Conversely, under earlier recoding an actual
horizontal segment of displacement $s$ contracts to length $|s|/S$.
The starts for which this segment is not contained in one rectangle
are in vertical-side strips of area $O(|s|/S)$. The recoded source
is area distributed. Letting $S\to\infty$ proves the converse
modulo null sets.
\end{proof}

Hence we can test coincidences of the two flows in any convenient
chart. Positive diagonal affine coordinate changes just rescale the
two times separately; all probability statements are unaffected.
If all $t>0$ are allowed, one can also restrict to the normalized
range in Section~15 by shifting the origin of the history:
the vertical scale changes monotonically, with consecutive ratios
bounded for each fixed finite alphabet, crossing $1$ in one step.
This restriction uses a shift-closed set of histories.

\section{Dimension estimates on the split section}\label{pr:section}

Work on a Rauzy class $\mathcal R$ on $d$ letters of genus at least
two. Set $m=d-1$. We use the split of Section~\ref{sec:absolute}.
Our goal is a dimension calculation from a \emph{single-return}
probability. There are two issues. First, the cylinders need not be
round, even on a finite alphabet. Secondly, the comparison which
defines a bad return depends on the past and the future, not just on
its central letter. We address the first issue here, and the second
in Sections~\ref{pr:hole} and~\ref{pr:pressure}.

\subsection{The two projective parameters}

Write $\Delta$ for the width section, normalized by
$\mathbf 1^t x=1$, and $\Delta^-$ for the entry suspension section,
normalized by $r\mathbf 1=1$, where $r=\tau^t\Omega$. Both are open
bounded convex sets in affine $m$-planes. Even when the height rows
live in a proper subspace, we use the \emph{whole} suspension column
$\tau$, not its height image. On the closures the widths and heights
are uniformly positive. For a word $U$ of split returns let $M$ be
its chronological product and $S(U)=\mathcal L(M)=\sum_{i,j}M_{ij}$
for $U$ nonempty; put $S(\varnothing)=1$. If $x$ is the exit width,
the entry width is $f_M(x)=Mx/L$, $L=\mathbf1^tMx$, and the normalized
exit suspension is $M^{-1}\tau/l$, $l=rM\mathbf1$. Thus
\begin{equation}\label{pr:bounds}
 L\asymp l\asymp S(U),\qquad
 \|M^{-1}\|\ll S(U),\qquad
 S(UV)\asymp S(U)S(V).
\end{equation}
Indeed the first assertion uses positivity, and the second follows by
applying $M^{-1}$ to a fixed basis chosen in $\Delta^-$. For the
third, the normalized row-sum column of the second matrix belongs to
a fixed compact subset of the positive simplex, by the fixed left
end of its word. Also $S(UV)\le S(U)S(V)$ by nonnegativity.

Unimodularity gives the two projective Jacobians $L^{-d}$ and
$l^{-d}$. Consequently the normalized forward volume $V(U)$ and
reverse volume $V^-(U)$ both satisfy
\begin{equation}\label{pr:vol}
 V(U)\asymp V^-(U)\asymp S(U)^{-d}.
\end{equation}
In each direction cylinders of the same length have disjoint interiors
by uniqueness of the itinerary. Both diameters are at most
$C e^{-a_0 |U|}$, $a_0>0$, where length counts split returns: this
follows by projective contraction at the fixed ends, using the
suspension cone for the reverse estimate. The images of the closed
sections by each individual branch lie in the respective interiors.

On $\Delta\times\Delta^-$ the invariant probability $\mathfrak m$ has
density proportional to $(r\lambda)^{-d}$ in coordinates
$(\lambda,\tau)$, where $\lambda$ is the entry width. This is the
period-coordinate density: imposing area one by scaling the entire
suspension column gives the stated power. It is also invariant by the
two Jacobians, since the new pairing is $Lr\lambda/l$. Recurrence
gives a full-measure domain for the forward branches, and disjointness
and invariance then leave no missing reverse volume. Conditional on
$U$, the coordinates $(\tau,x)$ have density bounded above and below
by fixed positive constants relative to normalized product volume by
\eqref{pr:vol}. Write
\[
 \chi=\int \log L\,d\mathfrak m,
\]
where here $L$ is taken for one return. The roof is $\log L$ with
the flow convention $\operatorname{diag}(e^t,e^{-t})$. Suspending
$\mathfrak m$ under this roof and normalizing by $\chi$ gives
Masur--Veech probability after forgetting the finite framing: the
local density is the period-coordinate density and the section
sweeps out full measure by ergodicity \cite{Masur82,Veech82}.

We use bounded distortion, fast decay and the fixed dimension gap for
finite visits to a fixed positive cylinder, as in
\cite[Lemmas 3.4--3.5 and Proposition 3.9]{AL}. The tail input
comes from Avila--Gou\"ezel--Yoccoz \cite[Theorem 4.7]{AGY},
the exceptional-set bound from Avila--Delecroix as quoted in
\cite[Proposition 3.9]{AL}. These apply
before the split, on the positive delimiter cylinder; moving to the
split conjugates by a fixed projective transformation with bounded
distortion. In particular, for some $\sigma>0$,
$\sum_{|U|=1} V(U)S(U)^\sigma<\infty$: the total mass of branches
of mass at most $b$ is $O(b^\beta)$ for some $\beta>0$, so use
dyadic intervals and \eqref{pr:vol}. This gives $0<\chi<\infty$.
By distortion, submultiplication at exponent $\sigma$ and interpolation
from the sum at zero,
\begin{equation}\label{pr:moment}
 \sum_{|U|=n} V(U) S(U)^s\le e^{C_1 s n}\qquad(0\le s\le\sigma).
\end{equation}
All constants in these estimates concern a fixed section, not a
section depending on the mixing coefficient.

\subsection{A dimension bound stable under prescriptions}

In an infinite schedule, draw the free symbols independently from a
finite dictionary of distinct words of a common split length $J$
with probabilities $S(g)^{-p}/Z$, where $Z=\sum_g S(g)^{-p}\ge1$,
$p<d$. At each prescribed position take a fixed word from a finite
list $F$; its positive split length need not be $J$. Let
$\mathbb P$ be the resulting law. For a segment of $n$ scheduled
positions with $H$ prescribed sites, its split length $q$ is fixed
and at most $Jn+Q_F H$, where $Q_F$ bounds the prescribed lengths.
A possible word $U$ has probability at most
$e^{C_F H}S(U)^{-p}$, by submultiplication, and there is no ambiguity
in dividing the word into the scheduled positions. If the reverse
cylinders of a family of such words have volume sum at most $V_0$,
Cauchy--Schwarz with \eqref{pr:vol}--\eqref{pr:moment} gives, when
$2(d-p)\le\sigma$,
\begin{equation}\label{pr:tilt}
 \mathbb P(\text{family})
 \le C\exp\{C'_F H+C_1(d-p)Jn\}\,V_0^{1/2}.
\end{equation}
Here $C'_F$ absorbs the prescribed lengths. The same bound holds
conditionally on letters outside the segment and also with forward
volumes.

\begin{proposition}\label{pr:robust}
There is $\epsilon_*>0$ depending only on the section such that the
following holds for $d-\epsilon_*<p<d$. Suppose that every prefix of
$n$ scheduled positions has at most $\delta n$ prescribed symbols and
a law $\mathbb Q$ on these codes satisfies
$\mathbb Q[U]\le e^{\xi n}\mathbb P[U]$ on all such prefixes.
Every set carrying the width image of $\mathbb Q$ has dimension
at least
\begin{equation}\label{pr:dim}
 m-\frac{d-p}{2}-C_J(\xi+C_F\delta).
\end{equation}
The constants are finite for each fixed dictionary and prescribed
list. Conversely a split cylinder for $U$ has a cover at scale
$O(S(U)^{-2})$ of $(m-v)$-cost $O(S(U)^{-d+2v})$ for $0\le v\le1$.
\end{proposition}

The factor $1/2$ is geometric. A reverse suspension column gives a
direction shortened by the inverse \emph{square} of the forward
scale. What requires proof is that other directions do not cause an
additional dimension loss. We average projections over the available
reverse columns.

\begin{lemma}\label{pr:radial}
Let $\nu,\theta$ be probabilities supported on two bounded,
positively separated compact subsets of an affine $\mathbb R^m$,
$m\ge2$, with respective ball bounds $A_\nu b^{m-\eta}$ and
$A_\theta b^{m-\eta}$ for balls of radius $b$, $0<\eta<1/2$.
For $\pi_c(y)=(y-c)/|y-c|$,
\[
 \int \|(\pi_c)_*\nu\|_{L^2(\mathbb S^{m-1})}^2\,d\theta(c)
 \le C A_\nu A_\theta.
\]
The norm is infinite if there is no square-integrable density.
\end{lemma}
\begin{proof}
For $\gamma>\eta$ and a Schwartz function $u$ the trace bound
\[
 \int|u|^2\,d\theta\le C A_\theta\int
 (1+|\zeta|)^\gamma|\widehat u(\zeta)|^2\,d\zeta
\]
follows by smooth dyadic decomposition. Indeed a frequency piece of
radius $R\ge1$ equals its convolution with $R^m\phi(R\,\cdot)$ for
a fixed Schwartz kernel whose transform is one on the unit ball.
Cauchy--Schwarz against the absolute kernel, Fubini and the ball
bound give an upper bound $C A_\theta R^\eta$ times the squared
Lebesgue norm for the squared trace norm. Sum by the triangle
inequality and Cauchy--Schwarz with the spare exponent
$\gamma-\eta$, and use Plancherel.

For a smooth mollification $f$ of $\nu$ with sufficiently small
support enlargement, the radial density at direction $e$ is
\[
 U_e(c)=\int f(c+te)\psi(t)\,dt,
\]
where $\psi$ is smooth compactly supported on the positive axis and
equals $t^{m-1}$ on all relevant distances. Its transform in $c$ is
$\widehat f(\zeta)\widehat\psi(-e\cdot\zeta)$. The spherical average
of the squared multiplier is $O((1+|\zeta|)^{-1})$, by slicing near
the equator and rapid decay away from it. Use the trace bound with
$\eta<\gamma<1-\eta$ and integrate in $e$. The resulting bound is
\[
 C A_\theta\int(1+|\zeta|)^{\gamma-1}|\widehat f(\zeta)|^2\,d\zeta
 \ll A_\theta A_\nu,
\]
since $\int_{|\zeta|\le R}|\widehat\nu|^2\ll A_\nu R^\eta$ by
Gaussian majorization, Fourier inversion and the ball bound. Pass to
the limit by lower semicontinuity of the squared density norm
(duality against continuous tests) and Fatou's lemma.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{pr:robust}]
\emph{Projective form of the projection bound.}
For a normalized reverse column $k$, put $h=k^t\Omega$, so $hk=0$.
Let $P_h$ here denote orthogonal projection to $\ker h\cap k^\perp$
(the dependence on $k$ is understood), and set
$\rho_k(x)=P_h(x/(hx))$. If $\nu,\theta$ are respectively width and
reverse column probabilities satisfying the ball estimates of
Lemma~\ref{pr:radial}, then
\begin{equation}\label{pr:project}
 \int\|(\rho_k)_*\nu\|_2^2\,d\theta(k)\ll A_\nu A_\theta.
\end{equation}
Cover the reverse section by finitely many patches on each of which a
linear functional $\ell$ near the coordinate sum is positive on all
widths and $|\ell k|$ is bounded below. One can perturb the sum since
$k\ne0$. In the common affine chart $\ell=1$, put $y=x/(\ell x)$,
$c=k/(\ell k)$. Both changes are bi-Lipschitz on these patches:
$k$ lies in the plane $k^t\Omega\mathbf1=1$. Also $hc=0$ and $hy$
is uniformly positive, giving separation. With $e=(y-c)/|y-c|$
one has $\rho_k(x)=P_h(e/(he))$. On the directions at issue $he$
is bounded below. This map has bounded derivative and bounded inverse
derivative: given $w=P_h(e/(he))$, put $z=w+h^t/\|h\|^2$, subtract
$c\ell(z)$ from $z$ and normalize the result to unit length to recover
$e$. Apply Lemma~\ref{pr:radial} on each patch, normalizing the
restricted center measure and then multiplying by its mass.

\emph{The squeezed direction.}
Fix $M$ for which $R\le S(U)\le C'R$. Start at any older normalized
column $k_0$, set $h_0=k_0^t\Omega$ and define
\[
 l=h_0M\mathbf1,\quad h=h_0M/l,\quad k=M^{-1}k_0/l,\quad B=M/l .
\]
Then $h=k^t\Omega$, $h_0B=h$, and $Bk=k_0/l^2$. In particular
$B:\ker h\to\ker h_0$ has absolute determinant comparable to $R^{-d}$,
by taking the quotient normal factor $\|h\|/\|h_0\|$ out of the full
determinant. It shortens the unit $k$-direction by $O(R^{-2})$.
The entire projective cylinder, in the output normalization $h_0=1$
on points, lies in the $B$-image of a bounded ball in the affine
plane $hx=1$. Its containing ellipsoid has $m$-volume $O(R^{-d})$
and least semiaxis at least $c R^{-2}$ by \eqref{pr:bounds}. Covering
by its principal axes uses $O(R^{2m-d})$ balls of radius $O(R^{-2})$.
Changing back to coordinate-sum normalization is uniformly Lipschitz
on the points in question. This proves the covering assertion.

For $b=c_0R^{-2}$ with any fixed $c_0>0$, if $f_M(x),f_M(y)$
are within $2b$, then
\[
 \left|B\left(\frac{x}{hx}-\frac{y}{hy}\right)\right|\ll b .
\]
Hence $\rho_k(x)-\rho_k(y)$ belongs to an ellipsoid of
$(m-1)$-volume $O(b^m R^d)$: the inverse image in $\ker h$ of
the indicated ball has $m$-volume of this order, while its central
chord parallel to $k$ has length bounded below by a positive
constant. Over half the projected ellipsoid in linear scale, fibers
have at least half this length by convexity. Integrating the
autocorrelation of the projected density gives the close-pair bound
\begin{equation}\label{pr:pair}
 (\nu\times\nu)\{ |f_M(x)-f_M(y)|\le2b\}
 \ll b^m R^d \|(\rho_k)_*\nu\|_2^2 .
\end{equation}
This holds for \emph{every} $k_0$, allowing us to average over an
independent extension to the past.

\emph{Ball estimates in both directions.}
Put $\eta=1/4$, fix $\beta\in(0,1)$ with $m\beta<\eta/2$, and
take $\epsilon_*>0$ so small that $\epsilon_*/\beta<\sigma$,
$C_1\epsilon_*<a_0\eta/2$ and $\epsilon_*<1$. In any independent
schedule with at most $H$ prescriptions in total, the width law
has a ball bound $C e^{C_F H} t^{m-\eta}$ at radius $t$.
In fact choose the shortest scheduled prefix whose fixed split length
$q$ gives $Ce^{-a_0q}\le t$. Then
$q\le a_0^{-1}\log(C/t)+\max(J,Q_F)$ for small $t$. The cylinders
meeting the ball have total volume $O(t^m)$ by disjointness and
diameter. Their probabilities are bounded by
$C e^{C_FH} V(U) S(U)^{d-p}$. By H\"older and \eqref{pr:moment}
the sum is at most
$C e^{C_FH} t^{m(1-\beta)}e^{C_1(d-p)q}$, as required. Here the
fixed prefactor may depend on the alphabets. Repeating the argument
backwards with the probabilities of the same chronological words
gives the identical estimate on reverse columns by \eqref{pr:vol}.

\emph{Stopping and averaging.}
Stop at the first scheduled prefix of size at least $R$.
Its size is at most $C'R$ by finiteness of the alphabets and its
scheduled length $j$ is $O(\log R)$ by positivity. For $c_0$ small
enough, points within $2b$ have the same stopping prefix. Indeed,
a first difference must be at a free site. The compact set of possible
subsequent tails lies strictly inside $\Delta$, by finiteness and
strict inclusion of every branch image. Its images under different
free words are disjoint compact subsets in disjoint open cylinders
of the same split length. Their distances thus have a positive
lower bound. For a common prefix $A$ before stopping the inverse
projective map is $O(S(A)^2)$-Lipschitz on the image, by
\eqref{pr:bounds} and the inverse normalizing denominator at least
$1/S(A)$, also on segments between outputs. This proves the claim,
including for schedules made free after a cutoff.

Take $N=\lceil C_2\log R\rceil$ larger than every stopping length and
with $C e^{-a_0N}\le b/10$. Make all sites after $N$ free and denote
the law by $\mathbb P_N$. There are at most $\delta N$ prescriptions
left. For a pair drawn independently from $\mathbb Q$, the probability
of distance at most $b$ is bounded by $e^{2\xi N}$ times the
$\mathbb P_N$ pair probability at distance $2b$, by the prefix bounds
and diameters at $N$.

For a fixed stopping length $j$ let $\nu_j$ be the law of independent
future widths after site $j$ under $\mathbb P_N$. The probability
$w(U)$ of a stopping word of length $j$ satisfies
\[
 w(U)^2\le e^{C_F\delta N} R^{-p} w(U).
\]
Apply \eqref{pr:pair} to the two futures. Randomize $k_0$ by free
independent letters extending the word backwards. Summing with
weights $w(U)$ over the stopping words uses a submeasure of the full
reverse law of the first $j$ scheduled sites with this same backward
extension. Both that law and $\nu_j$ have the preceding ball bounds
with $H\le\delta N$. Thus \eqref{pr:project} and summation over $j$
give
\[
 (\mathbb Q\times\mathbb Q)\{|x-y|\le b\}
 \ll N e^{(2\xi+3C_F\delta)N}\, b^m R^{d-p}
 \ll N e^{(2\xi+3C_F\delta)N}\, b^{m-(d-p)/2},
\]
where $x,y$ denote coded widths. Summation over dyadic radii gives
finite Riesz energy at every positive exponent strictly below
\eqref{pr:dim} for a suitable $C_J$. Restricting to a positive-mass
subset on which the potential is bounded gives the corresponding
ball estimate. This proves the dimension assertion.
\end{proof}

\section{A local comparison with no loss in the coefficient}\label{pr:hole}

For a unit-area suspension write $V_t,H_s$ for vertical and horizontal
motions and use the bi-invariant distance on invertible
area-preserving maps
\[
 D(F,G)=\operatorname{area}\{p:Fp\ne Gp\}.
\]
This measures failure of \emph{equality}; small displacements alone
do not give small distance. We disregard singular trajectories of
area zero. Choose $a>0$ sufficiently small on the closed split
section. Uniformly there,
\begin{equation}\label{pr:short}
 \begin{aligned}
 D(V_t,H_s)&\ge c|t| &&(|t|\le2a,\ s\in\mathbb R),\\
 D(V_t,H_s)&\ge c|s| &&(|s|\le2a,\ t\in\mathbb R).
 \end{aligned}
\end{equation}
Indeed $D(V_tH_a,H_aV_t)\le2D(V_t,H_s)$, and developing a small
rectangle with the vertex of a genuine cone point in its interior
shows a discrepancy on area at least $a|t|$: one circuit changes
sheets. Interchange the axes for the second estimate.

At the entry to a return, an absolute integral class $v$ with
holonomy $(-S,T)$ gives a comparison. Let $d_v$ be the failure area
for the test that $V_T p=H_S p$ and the loop up by $T$ and back
by $-S$ represents $v$. With the return scale $L$ define
\begin{equation}\label{pr:event}
 E_u=\{\exists v\ne0:\ T>a,\quad T/L\le a,\quad |S|\le a,\quad
 d_v\le u\},\qquad h(u)=\mathfrak m(E_u).
\end{equation}
These tests are measurable by the countable family of classes and
the regular path charts. For any hit at sufficiently small $u$,
\begin{equation}\label{pr:cutoffs}
 T>2a,\qquad |S|+T/L\ll d_v,\qquad L\gg 1/u ,
\end{equation}
by \eqref{pr:short} at both ends. Call a height row independent on
absolute homology if its integral kernel is precisely
$\ker\Omega\cap\mathbb Z^d$. This holds almost everywhere in the
full suspension section: every other relation cuts out a proper
linear hyperplane before normalization. On these rows all successful
sources for a fixed $t,s$ close in the same absolute class.

\subsection{Near commutation on the compact section}

We use that the surfaces in the closed section have no nonidentity
translation automorphism, even after forgetting the regular marks;
see Section~\ref{sec:absolute}.

\begin{lemma}\label{pr:central}
There are $C,\alpha_0>0$ depending only on this family such that the following holds. Suppose $W$ preserves area, is invertible modulo null sets, and
\[
     D(W H_a,H_a W),\ D(W V_a,V_a W)\le\epsilon
                        \quad\text{for all real }a,\qquad 0<\epsilon<\alpha_0.
\]
Then there is a vector $w=(x,y)$ with $|x|+|y|\le C\epsilon$ such that $W$ acts by the single translation $w$ in the rectangular cells, except on a set of mass at most $C\epsilon$. In particular
\[
 D(W,H_x V_y)\le C\epsilon,\qquad D(W,V_y H_x)\le C\epsilon.
\]
This conclusion is an equality of maps away from small sets, not merely small distances between their values.

\end{lemma}
\begin{proof} We give the argument by contradiction on sequences. If no constants work choose $\epsilon_j\to0$ and counterexamples with required factors tending to infinity. Pass to convergent charts $X_j\to X$. We may use the usual near-isometric triangle identifications on the compact family, or work on finitely many persisting regular coordinate patches away from small-area neighborhoods of cuts. For any fixed word $F$ of length $l$ in horizontal and vertical translations, the same word $F_j$ in $X_j$ commutes with $W_j$ off area at most $l\epsilon_j$. All fixed finite words and their inverses converge in regular coordinates away from their trajectories through the marked points, of area zero. Weak convergence of area and convergence of these words also follow by subdividing each fixed regular path into finitely many regular boxes.

\paragraph{A rigid piece on one disk.}

There is a fixed small radius $r>0$ so a set of area bounded below consists of points $p$ for which both $p$ and $W_jp$ are centers of embedded translation disks of radius $10r$. Indeed we can require both to lie in compact regular patches whose individual unions cover area greater than $3/4$. For parameters $(a,b)\in(-r,r)^2$, $F_j=V_b H_a$ commutes with $W_j$ except on mass $2\epsilon_j$. Fubini yields one such $p_j$ for which the two maps commute there for all but $O(\epsilon_j)$ area of parameters. On the square centered at $p_j$, $W_j$ thus agrees outside area $O(\epsilon_j)$ with a single local translation to the corresponding square centered at $W_jp_j$. Extract limits of both centers. Shrink to a fixed regular disk $D$ of the limit inside the first square. On its persisting copies $D_j$ the map is given up to $O(\epsilon_j)$ by translations converging to a local translation $f_0:D\to X$.

\paragraph{The limiting local map must be the identity.}

For each fixed word $F$ with rational times the commutation estimate and the result on $D_j$ show that $W_j$ converges in measure on $F D$ to $F f_0 F^{-1}$. More explicitly, exhaust $D$ up to area zero by compact sets where both $F$ and $F f_0$ follow regular paths. On these sets and their persisting copies the indicated local expressions converge (subdivide into boxes), and their images under $F_j$ approximate the images under $F$ in measure, by the same argument for inverses, choosing exhaustion by regular pieces with null boundaries. Thus the countably many limiting maps agree almost everywhere on overlaps, by uniqueness of the limit in measure. Those images cover the regular surface: join a point of $D$ to any regular point by a finite regular axis-parallel path, then perturb the times to rationals, adjusting the starting point inside $D$ using the inverse path. Consequently $W_j$ converges globally in measure to a measure-preserving map $f$. It commutes almost everywhere with each fixed horizontal or vertical time, by passing to the limit in the original hypothesis. In this passage the time maps are continuous off marginally null cuts; compositions on the right by varying time maps also pass to the limit by measure preservation and continuous approximation of $f$ in measure. This argument requires no pointwise regularity of $f$.

We give the regularity argument. Equip $X$ with the intrinsic length metric from the $\ell^1$ norm in translation charts. The same charts extend this path metric across the marked points. In every regular axis-parallel box, for almost every pair $p,q$ one has
\[
                \operatorname{dist}_1(f(p),f(q))\le \|p-q\|_1 .
\]
Indeed for each fixed $(a,b)$ the map commutes almost everywhere with $V_b H_a$. Integrate in $(a,b)$ with $p$ and use $q=p+(a,b)$ within the box. In the image, the two regular segments have total length $|a|+|b|$. This almost-every-pair estimate gives a Lipschitz representative on each box: choose a countable dense set of typical points satisfying the inequalities pairwise and with almost every other point, then extend continuously. Representatives agree on overlaps, and the estimate extends to the path metric by concatenating regular boxes and approximating paths through the marked points by arbitrarily short detours. The map extends over the marked points, is onto by full support of area, and is an isometry. Indeed a surjective 1-Lipschitz self-map of a compact metric space is an isometry: a subsequence of its powers is uniformly Cauchy by equicontinuity, and by surjectivity the corresponding powers with exponent differences approach the identity uniformly. Nonexpansion now implies equality of distances.

The genuine cone points are detected by the areas of small balls. The map acts by translations in regular boxes, by continuity and commutation with short horizontal and vertical motions. It is therefore the identity by the choice of section. Moreover, because the map agrees with $f_0$ almost everywhere on the disk, the latter local translation must itself be the identity.

\paragraph{Quantitative propagation.}

The translations on a possibly smaller disk $D_j$ now have a displacement vector $w_j=(x_j,y_j)\to0$. On any fixed compact regular region of the limit surface, $W_j$ acts as this \emph{same} displacement in local boxes outside area $O(\epsilon_j)$. For each desired point take a word carrying the center of $D$ there along a regular path. A smaller disk and its translates by $w_j$ follow the same regular boxes for large $j$, so the word is a local translation there. Apply the commutation estimate and cover by finitely many such open images. Only finitely many fixed words are needed; constants can depend on those words and the limiting surface. No global rate was needed in the preceding compactness step.

To obtain the bound on $w_j$, take a fixed very small $a>0$ in a common embedded cone neighborhood of a genuine zero. Put
\[
   E_j=\{p:V_a H_a p\ne H_a V_a p\}.
\]
Commutation with each word gives $\operatorname{area}(E_j\triangle W_j^{-1} E_j)\le4\epsilon_j$. In local cone coordinates, the two orders differ precisely when the developed square based at $p$ of side $a$ encloses the vertex, provided it remains in the cone neighborhood and ignoring null boundary trajectories. Indeed the lifts of its sides have different endpoints exactly when one circuit changes sheets. Use regular small boxes around $(-a,-a/2)$ and $(-a/2,-a)$ in a choice of sheet. On these boxes $E_j$ is a half-box cut by the line of coordinate $-a$ in the first and second variable respectively. By quantitative propagation on slightly larger boxes, the symmetric difference has area at least $c_a|x_j|-O(\epsilon_j)$ and at least $c_a|y_j|-O(\epsilon_j)$ there. This proves $|w_j|=O(\epsilon_j)$.

Finally, take a fixed core box in the interior of each rectangular cell. On these boxes the same $O(\epsilon_j)$-exception approximation holds. Use any local horizontal-then-vertical path from one of the core points $p$ to a point $q$ of the same cell outside its boundary strip of width $2|w_j|$. The entire path and its $w_j$-translate then stay in the cell. For each fixed path displacement $(a,b)$ the commutation defect has area at most $2\epsilon_j$. Integrate in $p$ and $(a,b)$ over the indicated choices: the parameter ranges are bounded, and the change from $(p,a,b)$ to $(p,q)$ has Jacobian one. This bounds the product measure of bad pairs by $O(\epsilon_j)$. Every failure at $q$ is bad for every $p$ outside the exceptional part of the core. Thus the exceptional area in the whole cell, including its boundary strip, is $O(\epsilon_j)$. Summing over the cells proves the lemma by contradiction.
\end{proof}

\begin{lemma}\label{pr:localize}
On a complete two-sided split history with heights independent on
absolute homology, a comparison of vertical time $t>0$ and horizontal
time $s$ with error $D_*=D(V_t,H_s)$ sufficiently small gives a hit
of $E_{D_*}$ at some return.
\end{lemma}
\begin{proof}
A step changes the times to $(t/L,Ls)$ without changing the
disagreement area. Zero error is impossible by moving sufficiently
far forward and using \eqref{pr:short}. Work at the last split with
$t>a$, so $t/L\le a$. Apply Lemma~\ref{pr:central} to $V_t$ with
$\epsilon=2D_*$ and put
\[
 A=V_{t-y},\quad B=H_x,\quad C=H_{s-x},\quad F=V_y.
\]
Then $D_1=D(A,B)$ and $D_2=D(C,F)$ are $O(D_*)$ and
$|x|\ll D_1$, $|y|\ll D_2$ by \eqref{pr:short}.

Let $J_1=\{A\ne B\}$, $J_2=\{C\ne F\}$. In each rectangle $J_1$
lies in columns of total width $O(D_1)$. Indeed discard the side
strip of width $|x|$; success at one height then means return to
the same label at that height and a prescribed abscissa. The first
and last partial heights cancel in the time sum, so the same
itinerary works at every interior starting height. The heights are
bounded below. Dually $J_2$ lies in rows of total height $O(D_2)$:
discard floor and roof strips of width $|y|$ and use cancellation
of partial widths on horizontal return. The horizontal seams are
translations of the local height on a bounded number of intervals.
Since $B$ crosses at most one vertical side, $B^{-1}J_2$ is again
covered by rows of total height $O(D_2)$. Now $FA$ and $CB$
disagree on the symmetric difference of $J_1$ and $B^{-1}J_2$.
Consequently
\[
 D_*\ge D_1+D_2-O(D_1D_2)\ge D_1
\]
for small $D_*$. This last inequality, not just a first-order
approximation, is important for the exact level.
The new times $T=t-y$, $S=x$ have $T>a/2$, $T/L\le2a$ and
$|S|\ll D_*$. Applying \eqref{pr:short} at both ends gives $T>2a$
and $T/L\ll D_*$, and independence supplies a single absolute class.
\end{proof}

\subsection{Variation within a symbolic cylinder}

\begin{lemma}\label{pr:cont}
Fix the central split return $M$. If its entry suspension $\tau$
and exit width $x$ vary by at most a sufficiently small $\rho$ in
their normalized domains, a hit in \eqref{pr:event} continues in
the same marked class, with the same time cutoffs and
\[
                         d'_v\le (1+C\rho)d_v .
\]
All constants are independent of $M$.
\end{lemma}
\begin{proof}
Work in area-one coordinates; normalized entry and exit parameters
vary on compact sets. First change $\tau$ at fixed entry widths.
Use affine identifications on corresponding triangles of a saddle
triangulation, allowing the marked points as vertices. A finite
cover by period charts suffices since each fixed nondegenerate
triangulation persists on a neighborhood. All relative horizontal
periods stay unchanged; on each triangle the derivative is of the
form
$\left(\begin{smallmatrix}1&0\\ c&b\end{smallmatrix}\right)$,
$|c|+|b-1|\ll\rho$. Thus the vertical path stays vertical,
and the short horizontal path becomes a graph in a strip of height
$O(\rho|S|)$. Except on area $O(\rho S^2)$ the rectangle containing
the graph develops regularly: reverse the segments from each vertex
on its finitely many sheets. Straighten the graph to a horizontal
segment followed by a vertical correction. At a successful endpoint
this correction cancels against the vertical path; the resulting
time is exactly the new vertical period by the unchanged class.
These operations are homotopies preserving the marked class.
The area error therefore costs at most
$(1+C\rho)d_v+C\rho S^2$, and the vertical time changes relatively
by $O(\rho)$ since $T>2a$ and $|S|\le a$.

For the width change, go to the exit chart and keep its \emph{whole}
suspension column fixed. The new exit width is first taken as
$\gamma x'$ where $\gamma$ makes area one, so $\gamma=1+O(\rho)$.
Now all relative vertical periods are fixed. The transposed argument
has additional cost $O(\rho(T/L)^2)$, apart from the same relative
distortion. Restore the width normalization by a diagonal change
and transport to entry using $L'=\mathbf1^t Mx'=L(1+O(\rho))$.
The resulting $T'$ is $T(1+O(\rho))$; the horizontal segment
at exit has length at most $(1+C\rho)L|S|+C\rho T/L$ before
renormalizing. Thus $|S'|\ll |S|+\rho T/L^2$.
The cutoffs persist by \eqref{pr:cutoffs}, which also absorbs
both area errors in $O(\rho d_v)$. The only triangulations used
are at the compact ends of the return.
\end{proof}

Two consequences are useful. First, a letter admitting a hit at
level $u$ has the same comparison at every pair of endpoints with
defect at most $C_0u$: subdivide a segment in the convex endpoint
domains into a bounded number of short pieces. Secondly, if the
central letter and $j$ neighbors on each side are fixed, then the
endpoint change is $O(e^{-a_0j})$, so the relative factor is
$1+O(e^{-a_0j})$ for large $j$. Also the stationary mass of all
central letters admitting a hit at $u$ is $O(h(2u))$. In fact
a fixed-radius neighborhood of a witness retains defect at most
$2u$ and has conditional mass bounded below by the endpoint density
estimate. Even at boundary points, a homothetic copy of a fixed
interior ball gives the required uniform volume bound.

\begin{lemma}\label{pr:band}
For sufficiently small $u>0$ and $0<t<1/2$,
\[
 \mathfrak m\{\exists v\text{ satisfying the time cutoffs in }
 \eqref{pr:event}:\ |d_v/u-1|\le t\}\ll t^\beta
\]
for some $\beta>0$ independent of $u$.
\end{lemma}
\begin{proof}
Write $R=\mathcal L(M)$, $\lambda=Mx/L$, $B_0=\Omega M$.
For almost all endpoint parameters every comparison counted here
has a representation
\begin{equation}\label{pr:pencil}
 d_v=\frac{\tau^t A x}{\tau^t B_0 x},
 \qquad A\in\mathbb Z^{d\times d},\qquad \|A\|_\infty\ll R^4 .
\end{equation}
To justify this, use the area-normalized roof
$r_*=\tau^t\Omega/(\tau^t\Omega\lambda)$. Some successful source
avoids horizontal side crossings, since $|S|\ll u$. Its vertical
count $z$ represents $v$, has nonnegative entries $O(R)$ since
$T\le aL$, and gives $T=r_* z$ and $S=\lambda^t\Omega^t z$.
Consider in turn each possible number $j=O(R)$ of vertical exits.
There are $O(j+1)$ possible itinerary intervals through these exits,
by cutting at the inverse images of the finitely many base endpoints.
Their endpoints and base translations are integral linear forms of
coefficient size $O(R)$ in $\lambda$.

Intersect these intervals with the ranges for the short horizontal
motion (no side or one side). The side identifications use a bounded
number of height intervals with offsets and endpoints integral
linear forms of bounded coefficients in
$\tau/(\tau^t\Omega\lambda)$, from the edge periods and roof
heights of the zips. They need not be linear in the roof heights
alone. On each resulting product rectangle compare the terminal
label, horizontal coordinate and height. If the label and horizontal
coordinate match and the vertical time minus the sum of the $j$
exited roofs equals the horizontal seam's height offset, then the
prescribed horizontal endpoint lies in the target rectangle and the
number of exits is indeed $j$. If a test fails, no point in the
rectangle works for this $j$. Endpoints are ignored. At generic
data the height determines the absolute class, so no further division
is needed. Thus the success area is a sum of $O(R^2)$ products of
width and height differences. Subtract it from one and substitute
$\lambda=Mx/L$; this gives \eqref{pr:pencil} with the stated bound.

For each such $A$, multiplying $A-uB_0$ by $M^{-1}$ gives an integral
matrix minus $u\Omega$. A nonzero entry of $\Omega$ is $\pm1$,
so $\|A-uB_0\|_\infty\gg u/R$ by \eqref{pr:bounds}. We need
$|\tau^t(A-uB_0)x|\ll utR$. On either bounded affine parameter
section the volume proportion where a linear form $b$ is at most
$\epsilon\|b\|$ in absolute value is $O(\epsilon)$: if the
tangential gradient is small relative to the norm, the constant part
is bounded away from zero after normalization; otherwise slice along
the gradient. This uses that neither normalizing plane contains the
origin. Apply this first to a largest row on $x$, and then to the
resulting column on $\tau$, splitting at relative size $R\sqrt t$.
The conditional probability is $O(R\sqrt t)$ for that matrix.
Taking a union over matrices for $R\le H$, and using the moment tail
for $R>H$, gives the bound
\[
                  C H^{4d^2+1}\sqrt t+C H^{-\sigma}.
\]
Take $H=t^{-1/(4(4d^2+1))}$.
\end{proof}

\subsection{Why an actual integer clock must avoid a bad window}

Realizations of a word allow arbitrary entry suspension and terminal
width in the open sections. At the left edge of a symmetric window
$U$ consider nonzero nonnegative counts $z$ of at most
\[
 J_U=\lceil 2+a S(U)/r_-\rceil
\]
exits, where $r_->0$ bounds the area-normalized roofs below.
For each such $z$ take the sources whose base itinerary has this
count and ends in the same label. At time $r_*z$ all these sources
end at their original local height. For each absolute class take
the area of the union over its counts, and maximize over classes
(use zero for the empty maximum). Denote the infimum of that maximum
over realizations by $I(U)$.

\begin{lemma}\label{pr:necessary}
If $I(U)>1-u$, every $u$-partially mixing exchange has at most
finitely many occurrences of $U$ along its split itinerary. This
holds without any absolute-subspace assumption on the old clock.
\end{lemma}
\begin{proof}
Suppose otherwise, and use any strict auxiliary suspension along
the actual path. At the successive left edges write $n_i$ for
the integer height row counting iterates of the original exchange
$T_0$ and $\ell_i$ for the inducing length. The rows $\ell_i n_i$
and the area-normalized auxiliary heights approach each other
by projective contraction of positive row products with common
width normalization. The minimum integer height tends to infinity
and $\ell_i\to0$.

For each occurrence take a maximizing class and choose one
realized count $z_i$ in it. Set $q_i=n_i z_i\to\infty$. All other
counts $z$ in the class give
\[
                     |n_i z-q_i|\le C_U .
\]
Indeed the differences belong to a finite subset of the peripheral
lattice, and the cumulative matrices on that lattice have uniformly
bounded norm by Section~\ref{sec:absolute}. This is why a bound
on counts is imposed on a \emph{fixed} window. A single time need
not represent all these counts.

In the integer suspension, measure local height in units of
$\ell_i$ and give each old floor a uniform fractional height in
$[0,1)$. The base itinerary is unchanged, and each counted
same-label return preserves local height for every interior
starting height when run for $n_i z$ old iterates. Only the
weights of the roofs change, by $1+o(1)$. The paired points lie in
one old floor of length at most $\ell_i$. Consequently
\[
 \mu\{x: |T_0^{q_i+j}x-x|\le\ell_i
                  \text{ for some }|j|\le C_U\}\ge I(U)-o(1).
\]
In any weak graph limit at times $q_i$, the union of the graphs
of $T_0^{-j}$, $|j|\le C_U$, has mass at least $I(U)$. Use closed
neighborhoods and ignore the finitely many discontinuity lines,
null by the marginals. This union is product-null, whereas partial
mixing implies domination of $u\mu\otimes\mu$ by every graph limit.
For the latter statement first use rectangles with null boundary,
then finite disjoint unions and measure approximation. The resulting
contradiction proves the lemma.
\end{proof}

If a comparison at the center of a window of radius $j$ has defect
$b$ with the time cutoffs, pull it to the left edge. Its horizontal
time becomes $O(bd^{-j})$, since each scale is at least $d$.
Discarding crossings of vertical sides there costs $O(bd^{-j})$ in
area. The remaining sources have the same label and local height at
the two ends, with counts in one absolute class. The vertical time
is at most $a$ times the scale product through the center, hence at
most $aS(U)$; all counts fit the bound $J_U$. Thus, if the central
comparison exists at defect at most $b$ in \emph{every} realization,
\begin{equation}\label{pr:pullback}
                 I(U)\ge 1-b-Cbd^{-j}.
\end{equation}

\section{Pressure and the first-order dimension loss}\label{pr:pressure}

\begin{theorem}\label{thm:transfer}
Let $\mathcal R$ have genus at least two, and let
$P_{\mathcal R}(u)$ denote the maximum over its orders of the
Hausdorff dimension at partial mixing coefficient at least $u$.
For every sufficiently small $u>0$,
\begin{equation}\label{pr:identity}
             P_{\mathcal R}(u)=d-1-\frac{d-p(u)}2 ,
\end{equation}
where $p(u)\to d$ is the zero of the pressure defined below.
Without a regularity hypothesis, $d-1-P_{\mathcal R}(u)\gg h(cu)$
for some $c>0$. If $h$ in \eqref{pr:event} is positive near zero
and regularly varying at zero with positive index, then
\begin{equation}\label{pr:equiv}
               d-1-P_{\mathcal R}(u)\sim\frac{h(u)}{2\chi}.
\end{equation}
The upper bound on dimension applies in every order; the lower bound
uses the starting order of Section~\ref{sec:absolute}.
\end{theorem}

\subsection{Two word tests, one pressure}

Call a word \emph{safe} at $u$ if no realization has a hit of
defect strictly below $u$ at any of its positions. Write
$\mathcal B_n$ for the safe words of length $n$. Write
$\mathcal A_n$ for those with no symmetric subwindow $U$ of any
radius $j\ge0$ satisfying both conditions:
\begin{enumerate}
\item every realization of $U$ has a hit of defect strictly below
$u$ at its center;
\item $I(U)>1-u$.
\end{enumerate}
The empty word is in both sets. Safety is preserved by concatenation
because restricting a realization gives a realization of each block.
Membership in $\mathcal A_n$ passes to subwords. Also
$\mathcal B_n\subseteq\mathcal A_n$. For a fixed finite collection
of safe blocks, all limiting histories tiled by those blocks admit
no strictly better hit: neighboring letters put the endpoint data
inside the sections. Thus by Lemma~\ref{pr:localize} their comparisons
have agreement at most $1-u$ whenever heights are independent on
absolute homology. Conversely every fixed word outside
$\mathcal A_n$ is eventually avoided by Lemma~\ref{pr:necessary}.

For $p$ in a fixed small left neighborhood of $d$ put
$w_p(U)=S(U)^{-p}$. Write $A_n,B_n$ for the corresponding weight
sums on $\mathcal A_n,\mathcal B_n$, respectively. By
\eqref{pr:bounds},
\[
 w_p(U)w_p(V)\le w_p(UV)\le D_0 w_p(U)w_p(V)
\]
with a fixed $D_0$. We show, uniformly in $n$ and small $u$, that
\begin{equation}\label{pr:squeeze}
                         B_n\le A_n\le2 B_n.
\end{equation}

For a word counted in $A_n-B_n$ choose a position admitting a hit
of defect less than $u$. Let $j$ be its distance to the nearer end
and consider the largest symmetric window there. Take
$\max(e^{-a_0},d^{-1})<\vartheta<1$. For all large $j$ no realization
of the window can have a center hit of defect below
$u(1-C\vartheta^j)$, for a sufficiently large fixed $C$: otherwise
Lemma~\ref{pr:cont} propagates it to every realization with enough
slack in \eqref{pr:pullback} to violate the two tests. Propagating
the existing hit, we get a marked defect in
$u[1-C\vartheta^j,1+C\vartheta^j]$ throughout the cylinder.
Lemma~\ref{pr:band} therefore bounds the total probability of these
windows, at a specified center, by $O(e^{-c_1 j})$. Independently,
for all $j$ their probability is $O(u^\sigma)$ by
\eqref{pr:cutoffs} and \eqref{pr:moment}. Taking a geometric mean
and applying H\"older to the tilt $S(U)^{d-p}$ using
\eqref{pr:vol}--\eqref{pr:moment}, their total $w_p$-weight is
bounded by
\[
                      f_j=C u^\zeta e^{-c_2 j}
\]
with $\zeta,c_2>0$ once $d-p$ is sufficiently small.

Since the window touches a boundary, at most one complementary
word remains. Heredity gives
\[
 A_n-B_n\le 2D_0\sum_{2j+1\le n} f_j A_{n-2j-1}.
\]
For each $\lambda>0$, $B_l\ge c_\lambda e^{-\lambda l}$ uniformly
for small $u$. Indeed the probability of letters admitting a hit is
$O(u^\sigma)$, so avoiding them on a fixed block of length $l_0$
has probability at least $1/2$ for small $u$. Its weight sum is
bounded below independently of $l_0$ by \eqref{pr:vol}. Take $l_0$
large, concatenate, and handle the remainder in the same way.
Choose $2\lambda<c_2$. Inductively
$A_{n-l}\le 2B_{n-l}\le 2B_n/B_l$ for $1\le l\le n$; inserting
this in the preceding sum proves \eqref{pr:squeeze}.

By supermultiplication of $B_n$ and submultiplication of $D_0 A_n$,
the pressure is
\begin{equation}\label{pr:pressuredef}
 \mathcal P_u(p)
  =\lim_{n\to\infty}\frac{\log B_n}{n}
  =\sup_{n\ge1}\frac{\log B_n}{n}
  =\inf_{n\ge1}\frac{\log(D_0 A_n)}n .
\end{equation}
It is convex, finite, strictly decreasing with absolute slope at
least $\log d$ because $S(U)\ge d^{|U|}$, and continuous near $d$
from the left. For the latter assertion use the uniform upper bound
from \eqref{pr:moment} at a fixed smaller exponent, together with the
lower bound just proved at $d$, to bound the secant slopes on the
last half of the interval by convexity and monotonicity.
At $d$ the pressure is nonpositive by \eqref{pr:vol}, and tends to
zero as $u\downarrow0$ by the estimate with arbitrary $\lambda$.
This defines a unique nearby zero $p(u)$ tending to $d$.

\begin{proof}[Proof of \eqref{pr:identity}]
If $p>p(u)$ in the indicated range, choose $n$ with $D_0A_n<1$.
The entire $n$-word sum is finite by \eqref{pr:moment}, so remove
a \emph{finite} list outside $\mathcal A_n$ leaving weight below
$1/D_0$. Late itineraries of $u$-partially mixing exchanges avoid
this list. Apply the upper cover in Proposition~\ref{pr:robust} at
dimension $m-(d-p)/2$ to concatenations of remaining words; the cost
decreases geometrically by the joining inequality. Countably many
finite prefixes preserve this upper dimension bound. The parameters
with finitely many visits have a fixed dimension gap as above; in
any original order prepend a fixed path from the positive cylinder
to that order, a projective embedding adding only a finite prefix.
Late windows are on the actual path, so Lemma~\ref{pr:necessary}
uses the original integer clock. Rationally dependent lengths lie
in countably many hyperplanes. Let $p$ decrease to $p(u)$; when
$p(u)=d$ the ambient upper bound suffices.

For $p<p(u)$ close enough, take arbitrarily large $n=K R_*$
divisible by the period length with $B_n>1$. Choose a finite safe
subdictionary of weight sum greater than one. Add the padded
generators and the period word $P^K$ of Section~\ref{sec:absolute}
before normalizing the weights. These additional words use a fixed
finite set of split letters, each too small to admit a hit for small
$u$ by \eqref{pr:cutoffs}. Use the construction of
Section~\ref{sec:absolute} with only periodic prescriptions, in
particular estimate (B) and the capacity argument following it.
For clarity, what is used here is the construction of laws at
arbitrarily small prefix penalty $\xi$ and prescribed density
$\delta$, having independent absolute heights on all limiting
histories and mixing coefficient bounded below by one minus their
supremal alignment. The probability estimate needed there is
\eqref{pr:tilt}, which is independent of the pressure formula.
Expand the grouped symbols into individual split returns. Independence
of the height row on absolute homology persists at every intermediate
split: its row is transported from a grouped boundary by a finite
invertible integral product on the absolute quotient. The alphabet
is finite, so the same holds on every shifted limit. Computing the
limiting alignment only at grouped boundaries gives the same answer,
since equal labels and equal local heights persist under further
unstacking and those boundaries are cofinal.
All limits are tiled by safe blocks; the alignment criterion and
Lemma~\ref{pr:localize} therefore give the required coefficient.
Proposition~\ref{pr:robust} applies. The initial finite projective
map is bi-Lipschitz on the compact section. Let $\xi,\delta$ tend
to zero with the dictionary fixed and then let $p$ increase to
$p(u)$. This proves \eqref{pr:identity}.
\end{proof}

\subsection{Computing the first pressure loss}

\begin{proof}[Proof of the remaining assertions of
Theorem~\ref{thm:transfer}]
Without any regularity assumption discard every letter admitting an
$E_{cu}$ hit, where $0<c<1$ is fixed. Such letters cannot appear in a
safe word: indeed Lemma~\ref{pr:cont} propagated along boundedly
many segments gives a hit strictly below $u$ at \emph{all} their
endpoints for sufficiently small $c$. Their total stationary
probability is at least $h(cu)$, and bounded distortion makes the
conditional probability after any prefix at least a fixed multiple
of that value. Thus $\mathcal P_u(d)\le -c' h(cu)$ by
\eqref{pr:vol}. The uniform secant bound and \eqref{pr:identity}
prove the asserted lower bound on the dimension loss.

Suppose now that $q=h(u)$ is regularly varying of positive index.
Put $j=\lceil\log(1/u)\rceil$. Mark a window of radius $j$ if
\emph{some} realization has a center hit of defect strictly below
$u$. The stationary probability of a marked window is $(1+o(1))q$.
Indeed for any fixed small $\epsilon>0$, its event contains
$E_{(1-\epsilon)u}$ and is contained in $E_{(1+\epsilon)u}$ for
small $u$ by Lemma~\ref{pr:cont}. Apply regular variation and then
let $\epsilon\downarrow0$. The same asymptotic holds for windows
in which \emph{every} realization has such a hit, by the same
squeeze. The one-letter projection of marked windows has probability
$O(h(2u))=O(q)$.

We record the needed uniform independence estimate. The width
marginal has smooth density $f$ bounded above and below on the
closure by integration of $(r\lambda)^{-d}$. After a prefix with
matrix $M$ the density of the next width relative to this marginal
is proportional to
\[
             f(f_M x)(\mathbf1^t Mx)^{-d}/f(x).
\]
Its logarithm is uniformly Lipschitz by compact positivity and
projective contraction. Choose a fixed block length for which all
inverse branches have Lipschitz constant below $1/4$, possible
by Hilbert metric contraction and equivalence with Euclidean distance
on the compact section. The transfer operator for this block
relative to the invariant marginal sums the branch weights displayed
above, without the conditional normalization, times composition with
the inverse branches. It preserves $1$. For $A$ sufficiently large
it sends positive probability densities with logarithmic Lipschitz
bound $A$ to those with bound $A/2$: each summand satisfies the
ratio inequality, hence so does the sum. Such outputs have a fixed
positive lower bound. Subtract a constant below half that bound and
renormalize the remainder to integral one. The new bound is at most
$A$, since the logarithmic slope at most doubles. Iteration gives
uniform convergence of the conditional densities to $1$ in supremum
norm, also through remaining steps by the Markov property.
Hence two cylinder events separated by a growing gap have joint
probability equal to the product times $1+o(1)$ uniformly, also for
unions by summation and stationary translates by invariance. In
particular the symbol process is ergodic.

Take $nq\to B$ for a fixed $B>0$. For either window test above,
the probability of no occurrences entirely inside the $n$-word
tends to $e^{-B}$. Indeed for fixed $l$, any $l$ distinct centers,
however close, have joint probability $O_l(q^l)$ by forgetting the
guards and using bounded distortion on the one-letter projections.
The ordered tuples having two centers within $4j$ contribute
$O_l(n^{l-1}j q^l)=o(1)$ to the $l$th factorial moment. The other
tuples have growing gaps and give limit $B^l$ by uniform relative
mixing. The two finite inclusion-exclusion bounds followed by
passage to arbitrarily high order give the no-hit limit. The
probability of any possible hit in the $j$ letters nearest either
end is $O(jq)=o(1)$ using the one-letter bound. A safe word has
no window forced at every realization; conversely absence of all
possible windows and of these edge hits makes it safe. We conclude
\[
                   \mathfrak m(\mathcal B_n)\longrightarrow e^{-B}.
\]

Take $p=d-2cq$ for fixed $c>0$. The ergodic theorem for the roof
and the bounded ratio of $S(U)$ to the scale product imply
$n^{-1}\log S(U)\to\chi$ in probability. The tilt $S(U)^{2cq}$
is uniformly integrable for fixed $B$ by \eqref{pr:moment}, used
also at exponent $4cq$. Therefore
\[
 \int_{\mathcal B_n} S(U)^{2cq}\,d\mathfrak m
              \longrightarrow \exp\{B(2c\chi-1)\}.
\]
Here a word function is evaluated on the initial $n$-word.
By \eqref{pr:vol}, $B_n$ is bounded above and below by fixed
multiples of this integral, with constants independent of $B$.
If $2c\chi>1$, first take $B$ large and then $u$ small to obtain
$B_n>1$. If $2c\chi<1$ the same choices give
$D_0 A_n\le 2D_0 B_n<1$. Apply \eqref{pr:pressuredef} in the two
directions and let $c$ approach $1/(2\chi)$.
Equation~\eqref{pr:identity} gives \eqref{pr:equiv}.
\end{proof}

\subsection{Reducible orders and genus one}

A reducible order has a proper invariant interval, contradicting
positive partial mixing. Genus one also contributes no such
exchanges, even with several regular marks. Forget the marks in
the suspension. On the flat torus the vertical flow is a
constant-roof suspension over a rotation on a primitive transverse
lattice circle. A rational rotation gives periodic returns. Otherwise
the original horizontal base splits, after cutting at seams, into
finitely many transverse graphs over circle intervals. Counting
hits of these graphs during one roof gives a bounded step function
of the circle point with positive mean. For rotation denominators
$q_n$, sums over $q_n$ roofs differ from $q_n$ times the mean by
a bounded amount: the orbit segment differs from an equally spaced
grid by at most $1/q_n$ after a permutation, so only boundedly
many terms near each endpoint can change. Almost every base point
is interior to one graph, and the point on that graph after $q_n$
rotations approaches the original point. Its old iterate number
differs from the rounded common sum by a bounded integer, allowing
also the two partial roofs. As in Lemma~\ref{pr:necessary}, every
graph limit along the rounded sums is supported on a fixed finite
union of power graphs, which excludes positive partial mixing.

\section{Stationary families for the two sides of an excursion}\label{sec:stat}
We need a supply of two-sided histories with large sets of both past
and future parameters. From here through Section~\ref{sec:insertion} we write $K_0$ for the
radical denoted by $K$ in Section~\ref{sec:absolute}, reserving $K$
for grouping. In this section the distribution of a free
letter is proportional to its forward volume, on a finite alphabet
of $K R_*$-return words of total volume at least $c_0>0$. We require
the phase estimates of Section~\ref{sec:absolute}, in particular the
dense action, the period $P^K$, and independence on absolute homology.
The alphabet in Lemma~\ref{cone} below has these algebraic properties;
the independence of limiting heights is a conclusion of the selection.
Write $\PP=P^K$ for the prescribed periodic symbol.
Write $M_u$ for the product of a word $u$ in reading order and
$|u|$ for its length. Use the width section and reverse suspension
section of Part~I, now writing
$\V(u)$ for the normalized volume of the width cylinder and
$\V^-(u)$ for that of the suspension cylinder. Equations \eqref{diam}--\eqref{word}
of Part~I, extended as in Section~\ref{sec:absolute}, give
\begin{align}
 \max(\diam\Delta_u,\diam\cH_u)&\le C e^{-a_0K |u|},\notag\\
 D^{-1}\V(u)\V(v)&\le \V(uv)\le D\V(u)\V(v),\label{distort}\\
 \mathbb P[u]&\le e^{C_0 |u|+C_1K r}\V(u)
                   \le C e^{C_0 |u|+C_1K r}\V^-(u),\notag
\end{align}
where $r$ symbols are forced by the placement scheme and
the others have the independent free law. The constants
$a_0,C_0,C_1,D$ are independent of the large parameter $K$ for fixed $c_0$.
At a given length the width cylinders are disjoint up to
boundaries, as are the reverse suspension cylinders. Marks saying
\emph{forced} or \emph{free} are not part of these two geometric
codings; they record only how a symbol was selected.

The clock starts from the fixed primitive positive integral
height row $h_0$. For a prefix $u$ the old height row is
$h_0M_u$. With $H_i$ the reciprocal of the total base length at
stage $i$, write $r_i=h_i/H_i$. Two-sided symbolic limits determine
their limiting normalized height and width rows by uniform
contraction in the two directions, and hence determine all their
marked charts and scale ratios. In particular the limiting geometry
does not depend on the initial row once the limiting words are given.
\subsection{Local tests that survive changes of origin}

Use the marked alphabet. Retain the placement of Part~I, \S6.1,
with parameter $\delta>0$ arbitrarily small. The following
two properties are restrictions on finite blocks, hence persist
in the shift closure of all the surviving paths:
\begin{enumerate}
\item Each length-$n$ window has at most $\delta n$ forced
sites after deleting one consecutive forced run, possibly empty.
\item For each $l$ every window of a sufficiently large fixed
length $L(l)$ contains $l$ consecutive forced sites.
\end{enumerate}
We will need the initial prefix sparsity only eventually. For
now keep the original placement in order to construct a large
set of paths, imposing the following prohibitions \emph{at
every starting position}. All lengths are subject to a large
common lower cutoff on the total length of the tested block.

Call a block of length $n$ sparse if it has at most $cn$ forced
positions, with $c$ sufficiently small as in Part~I, \S6.3.
For a nonzero row $u$ write $\widehat u=u/\|u\|$.
Let $B_*$ bound the norms of the symbols and their inverses.
Use the fixed annulus $a\le |t|\le b$ of Part~I, \S6.2.

\paragraph{1. The initial integer row.}
On every sparse word $v$ of length $n$, require case 2 of
Lemma~\ref{iid}\ for $h_0$: for every
$e^{-cn}\le t\le1-e^{-cn}$, more than $cn$ of the prefix
phases $t h_0 M_{v|j}$, $0\le j<n$, are at distance greater
than $\eta$ from the lattice. Failure probability is
$O(e^{-\gamma n})$. Here $v|j$ is the prefix of length $j$.

\paragraph{2. Sparse windows starting later.}
Choose an integer $J$ with $a_0 K J>\log B_*+1$. For each
$s_0\le l\le Jn$ consider a word $uv$ with $|u|=l$ and $v$
sparse of length $n$. Require case 1 of the same lemma on
$v$, with incoming row $\widehat{h_0M_u}$ and $t$ in the fixed
annulus. Thus again we require more than $cn$ failures of
lattice approximation at threshold $\eta$ for every such $t$.
The uniform initial separation hypothesis for this row is
verified at the end of Part~I, Section~5. Conditional on $u$,
failure costs at most $C e^{-\gamma n}$. There are only
linearly many choices of $l$ at each total length and
$n\ge |uv|/(J+1)$.

This handles \emph{all} longer pasts too. If a path has more
than $Jn$ preceding symbols, take $u$ to be the last $Jn$.
The true incoming unit row differs from $\widehat{h_0M_u}$
by $O(e^{-a_0K(Jn-1)})$ by reverse contraction, omitting the
first symbol to enter the compact section. Each phase on
$v$ therefore changes by at most
$C b B_*^n e^{-a_0K(Jn-1)}=o(1)$. Halving the threshold suffices.

\paragraph{3. Approaching a long prescribed run.}
Take the block in Part~I, \S6.2: a past word $u$ of length
$T_0 m$ with at most $\delta_1 m$ forced sites, followed by
$p\le\zeta m$ arbitrary symbols and $m$ consecutive forced
symbols. Require test \eqref{dense} for \emph{every} normalized
nonnegative incoming row in the absolute row space $E$ before $u$,
renormalizing after multiplication by $M_u$. Its conditional failure probability
is still at most $C e^{-K d_1 m/2}$. In fact fix the future
$p+m$ symbols. A failing row need not lift to the suspension domain.
By the positive-cone contraction of Section~\ref{sec:absolute}, its
normalized image after $u$ differs from the normalized height projection
of every point in the reverse cylinder of $u$ by $O(e^{-a_0KT_0m})$.
Multiplying this error by the norm of the subsequent product costs
$o(1)$ by the choice of $T_0$. Thus the projected cylinder lies in
the union of the endpoint slabs in \eqref{slab}, whose radius
$1+\sqrt d/2$ includes this allowance. Here we round in $\mathbb Z^d$
and may project the rounded endpoint orthogonally to $E$ when estimating
a slab. The projected reverse volume has bounded density by
Section~\ref{sec:absolute}. The list of possible endpoint integers
is the common list from the rounding argument, independent of
the witnessing row. Hence the disjoint-cylinder estimate there
applies without any extra union bound over rows. The number of
splits at fixed total length is polynomial.

\paragraph{4. Independence in the limiting charts.}
On each word $v$ of length $n$ with at most $c'n$ forced
symbols require, for every unit row $x$ in the normalized height
projection of its reverse cylinder,
\[
          |x z|>e^{-a_0Kn/2}
           \qquad(z\in\Z^d\setminus K_{\mathbb Z},\ \|z\|\le n).
\]
As in Proposition~\ref{rowind}, take $C_0<a_0K/8$,
$C_1c'<a_0/8$ and $2\delta<c'$. One bad point puts the
entire projected cylinder in a strip of twice the indicated thickness.
The probability cost by \eqref{distort} is at most
$C n^d e^{-a_0Kn/4}$. The same argument works with closed
cylinders, since boundaries have zero volume.

\paragraph{Simultaneous survival.}
All tests now concern finite marked words. For each total
length $l$ and at each start, conditional on the earlier
symbols, their aggregate failure probability is at most
$C e^{-\gamma' l}$ for some $\gamma'>0$, and zero below
the cutoff. With the cutoff large, the tree-capacity estimate
of Part~I, \S6.4, therefore yields a probability $\nu$ on
survivors with
\begin{equation}\label{nu}
   \nu[u]\le \exp(L|u|)\V(u),\qquad L=1+C_0+C_1 K\delta .
\end{equation}
Here we used the original deterministic placement's prefix
bound and \eqref{distort}. Let $Y$ be the closed one-sided
shift space generated by these survivors, keeping the marks.
No forbidden test word can occur in $Y$.

\paragraph{Which paths in $Y$ work?}
Suppose along a path the prefix forced fraction has limsup
at most $\delta$. Choose $2\delta$ within all the smallness
bounds for $\delta$ in Part~I, \S6.3 and \S13. We check that
the earlier theorem applies. Test 1 gives (I) on large
prefixes. Test 2 covers sparse windows for (W).
In a nonsparse length-$n$ window starting at $s\ge s_0$, a
forced run has overlap $m\ge cn/2$. Let $p$ count the
preceding symbols within the window. If $p>\zeta m$,
those $p$ symbols are sparse since the other forced sites
number at most $\delta n<cp$. Apply test 2 there. If the run
already extends at least $\zeta_0 m$ places before the window,
use the Perron approximation and the arithmetic estimate of
Part~I, \S6.3. Otherwise $p\le\zeta m$ and for large $m$
the prefix sparsity at $s+p+m$ gives $s\ge T_0m+1$.
In the extended block of size at most $(T_0+2)m$, the deleted
run must be this one because $\delta(T_0+2)<1$.
Thus the preceding $T_0m$ positions have at most
$(\zeta_0+\delta(T_0+2))m\le\delta_1m$ forced sites.
Test 3 applies. This proves the uniform superlogarithmic
bound on the unit-row annulus, hence (W). As in Part~I,
the bound passes to limits with a smaller threshold and
implies (U) by a bounded shift to unit scale on any compact
frequency annulus.

Test 4 gives independence in every two-sided limit. At a
fixed endpoint either there are arbitrarily long suffixes
with forced fraction at most $c'$, or the left tail is
entirely forced. Indeed in the second case, for all large
$n$ a single run has more than $(c'-\delta)n$ symbols in
the suffix of length $n$, and all other runs together have
at most $\delta n$. Since $(c'-\delta)n>\delta(n+1)$,
that run cannot change when $n$ increases by one. In the
first case use one sufficiently long tested suffix for each
integer vector. In the second use the independence on absolute homology
of the Perron row of $\PP$ and the finite unimodular suffix.
The bounded-gap condition for $\PP^l$ holds throughout $Y$.
This verifies every input to the alignment formula for these paths.

\subsection{Entropy of the stationary family}

Let $S$ be the shift on $Y$. For $y\in Y$ put
$\phi_n(y)=\log\V(y|n)$, forgetting the marks in the volume.
Equation~\eqref{distort} gives
\[
       |\phi_{n+m}-\phi_n-\phi_m\circ S^n|\le \log D .
\]
For a probability $\lambda$ on $Y$ write $H_n(\lambda)$ for
the entropy of the first $n$ \emph{marked} symbols.
Taking logarithms in \eqref{nu} and integrating gives
\begin{equation}\label{ent}
                 H_n(\nu)+\int\phi_n\,d\nu\ge -nL.
\end{equation}

For an invariant law $\lambda$ let $h(\lambda)$ be its entropy
rate and $\Phi(\lambda)=\lim_n n^{-1}\int\phi_n\,d\lambda$.
The latter exists by almost additivity; in fact
\[
 \left|\Phi(\lambda)-\frac1n\int\phi_n\,d\lambda\right|
                                    \le\frac{\log D}{n}
\]
by iterating at multiples of $n$. In particular $\Phi$ is
continuous affine.

\begin{lem}
There is an ergodic invariant probability $\theta$ on $Y$ with
\begin{equation}\label{pressure}
                h(\theta)+\Phi(\theta)\ge-L .
\end{equation}
\end{lem}
\begin{proof}
Take a weak limit $\lambda$ of the Ces\`aro averages
$\lambda_n=n^{-1}\sum_{i=0}^{n-1}S^i_*\nu$. It is invariant.
Fix $l$ and split the length-$n$ word into full $l$-blocks,
beginning at each of the $l$ possible residues. In any one
split, the end pieces have total length at most $2l$.
Entropy is subadditive over the pieces, while the upper
error for $\phi_n$ is at most $(n/l+2)\log D$. Average the
bounds over the residues. Each full block starting at an
index $0\le i\le n-l$ occurs once, with weight $1/l$.
Since the alphabet is finite and $l$ fixed, adding the
missing final starts costs $O_l(1)$. By concavity of $H_l$,
\[
 \frac{H_n(\nu)+\int\phi_n\,d\nu}{n}
 \le \frac{H_l(\lambda_n)+\int\phi_l\,d\lambda_n}{l}
                  +\frac{\log D}{l}+O_l(1/n).
\]
Use \eqref{ent}, pass to the limit in $n$, then let $l\to\infty$.
This gives $h(\lambda)+\Phi(\lambda)\ge-L$.

The entropy rate on this finite-alphabet shift is upper
semicontinuous as the infimum of $H_l/l$ on invariant laws.
It is affine: the entropy of a mixture of two block laws
differs from the mixture of their entropies by a number between
zero and $\log 2$, which disappears upon division by $l$.
Thus the maximizers of $h+\Phi$ form a nonempty compact face
of the invariant probabilities. An extreme point of this face
is ergodic and satisfies \eqref{pressure}.
\end{proof}

Choose $K$ large and $\delta$ small enough that
$L<(d-1)a_0K$. The all-forced process has entropy zero and
$\Phi\le-(d-1)a_0K$ by the cylinder diameter bound. It cannot
be $\theta$. Hence the free symbol frequency is positive almost
surely by ergodicity. The longest forced run in the first $n$
positions is then $o(n)$: the count of free sites up to any
$i\le n$ is $b i+o(n)$ uniformly for $b>0$, by the ordinary
ergodic theorem at prefixes, and taking differences proves the claim.
By deleting one run the prefix forced count is at most
$\delta n+o(n)$. Thus almost every path has the required
prefix sparsity, and the alignment formula holds.

Almost surely, the list of finite words occurring infinitely
often consists exactly of those with positive $\theta$-probability.
For each positive cylinder this follows from Birkhoff, and every
null cylinder is avoided at every shift almost surely. Take the
countable intersection. The two-sided limiting histories are
therefore precisely the two-sided sequences all of whose finite
blocks have positive probability: to realize one, choose successive
occurrences of its centered blocks arbitrarily far out. Forgetting
marks takes this common set to the common geometric histories;
conversely any limit without marks has a subsequential marked
lift by compactness. Consequently the alignment formula assigns
\emph{one and the same} $\alpha\in(0,1)$ to almost every
path, without any continuity assumption on the alignment mass.

\subsection{Ball estimates for the marginals}

By the finite-alphabet Shannon--McMillan--Breiman theorem and
the ergodic theorem for almost additive sums,
\[
  -n^{-1}\log\theta[y|n]\longrightarrow h(\theta),\qquad
                  n^{-1}\phi_n(y)\longrightarrow\Phi(\theta)
                  \quad\text{almost surely}.
\]
For the second assertion, use the same $l$-block splitting
as above, now for both inequalities on each path.
The discrepancy between $\phi_n/n$ and
$(nl)^{-1}\sum_{i=0}^{n-1}\phi_l(S^i y)$ is at most
$(\log D)/l+O_l(1/n)$; apply Birkhoff for each $l$ and
then let $l$ grow. Hence \eqref{pressure} gives
\[
          \theta[y|n]\le e^{(L+1)n}\V(y|n)
                       \quad\text{eventually almost surely}.
\]
Restrict to a positive-measure compact set of the typical paths
above for which the starting index is uniformly bounded,
and renormalize. This is possible by countable exhaustion
and inner regularity. The projection to unmarked width
cylinders costs at most $2^n$ because there are two possible
marks at each site. Thus its pushforward $\tau$ to widths
has cylinder masses at most
$C e^{(L+1+\log 2)n}\V(u)$, $|u|=n$.

For a ball of radius $r$ take
$n=\lceil\log(C/r)/(a_0K)\rceil$ so that all length-$n$
cylinders meeting it have diameter at most $r$. They are
disjoint up to boundaries and contained in the doubled ball.
Therefore
\[
 \tau(B(x,r))\le C' r^{d-1}\exp((L+1+\log 2)n).
\]

\section{Large families of possible pasts and futures}\label{wingfam}

Write $m_0=d-1$. In singular values, the symplectic group and the
exterior-square argument of this section, matrices act on
$\mathbb R^d/K_0$; the standard operator norm there is comparable to
the full norm for nonnegative loop matrices. Indeed a fixed positive
row annihilating $K_0$ bounds the quotient norm of a positive vector
from below by a constant times its original norm. Apply this to a
largest column. Full cylinder volumes and diameters, however, are always
taken in $m_0$ dimensions. We now construct finite alphabets for the two sides of the
excursion. We need small dimension loss relative to the rate
of growth of the \emph{second} singular value. Merely knowing
that this rate is positive for each separate alphabet would
not justify the argument.

Write $P$ for the totally real period of Section~\ref{sec:absolute}, consisting of
$R_*$ split returns. Its two largest eigenvalues are
$\lambda>\beta>1$. Let $\mathcal V(u)$ denote normalized volume of
a width cylinder in the split section; write $\mathcal V^-(u)$
for normalized volume of the corresponding reverse suspension
cylinder. We use Part~I, equations \eqref{diam}--\eqref{word}: these volumes are
comparable to each other and to $(\sum_{ij}(M_u)_{ij})^{-d}$,
multiplicative up to fixed factors, with diameters bounded by
$C e^{-a_0 n}$ for $n$ split returns. Both types of cylinders
of a fixed length have disjoint interiors.

\begin{lem}\label{cone}
For arbitrarily large integers $J$ there is a finite alphabet
of words of $J R_*$ split returns, containing $P^J$ and
generating on absolute homology a Zariski-dense semigroup in $\mathrm{Sp}(\Omega)$,
of total width volume at least $c_0>0$. There are constants
$C_0,\gamma_0>0$, independent of $J$, such that for every
product $M$ of $n$ alphabet symbols,
\[
       \|M^{\pm1}\|\le e^{C_0Jn},\qquad
                 \sigma_2(M)\ge e^{\gamma_0Jn}.
\]
\end{lem}
\begin{proof}
First take all words of $l R_*$ split returns, with $l$ large.
A fixed positive fraction of their volume satisfies
\begin{equation}\label{typ}
       \sigma_2(M)\ge e^{c l},\qquad \|M\|\le e^{C l}
\end{equation}
for fixed $c,C>0$. Here are the ingredients for this assertion.

For the lower bound we use Avila--Viana's
\href{https://math.uchicago.edu/~masur/avila_viana.pdf#page=3}{simplicity theorem for the Zorich cocycle} \cite{AV}.
On the absolute quotient the $2g$-dimensional space is symplectic,
so the second exponent is strictly positive for $g\ge2$.
This applies to our count matrices: the cocycle on height
columns is the transpose of the forward count product, with the
same singular values. Equivalently the dual conventions give
the same exponents by symplecticity.
Every split return starts with the same positive word
$B_0$ (the word $B$ of Section~\ref{sec:absolute}), containing a change of
winner row. Shifting both endpoints to a fixed switch in this
word costs only bounded matrix factors. The new endpoints
are Zorich boundaries separated by at least $l R_*$ blocks.
The almost-everywhere theorem applies at the shifted starting
points by nonsingularity and equivalence of the Zorich measure
to Lebesgue measure. Thus the lower bound holds on a proportion
tending to one.

For the upper bound, let $A_0$ be the other word of the
delimiter $A_0 B_0$. Prepending $A_0$ identifies split
returns with first returns to the positive cylinder $A_0 B_0$,
conjugating their matrices by the fixed matrix $A_0$.
The first-return log norm is integrable by
\href{https://www.numdam.org/item/10.24033/bsmf.2761.pdf#page=14}{Avila--Leguil, \S3.7, Lemma 3.5}:
branch volume is comparable to the inverse $d$th power of
matrix norm, and fast decay gives exponential tails for its
logarithm. The invariant measure and volume on the fixed
positive cylinder are comparable by bounded distortion.
Distortion bounds
the expectation of each successive log norm by a uniform
constant. Markov's inequality for the sum gives the upper
bound on a proportion at least $3/4$ for $C$ large. This
proves \eqref{typ}.

We explain the concatenation step. Write $L(M)$ for the
action on the primitive exterior square $E_2$ of the absolute quotient
as in Section~\ref{sec:absolute}, and $e,\ell$ for the dominant eigenvector and dual
eigenfunctional of $L(P)$, with $\ell e=1$. Then
$(\lambda\beta)^{-a}L(P^a)\to e\ell$. We use
\[
              \|L(M)\|\asymp\|M\|\sigma_2(M).
\]
Indeed the invariant symplectic bivector splits off a trivial
line by contraction with the symplectic form. On its invariant
complement the norm is at least one (determinant of modulus
one), so its norm is comparable to that of the full exterior
square. All constants are in fixed Euclidean norms.

Words whose split lengths are multiples of $R_*$ form a
Zariski-dense semigroup by the equal-length generating list
of Section~\ref{sec:absolute}, padded as in \S4.3. Its action on $E_2$ is irreducible, as checked
in Part~I, Section~5. Hence finitely many $L(V)e$ span $E_2$ and
finitely many $\ell L(U)$ span its dual, with $U,V$ such words.
For each $M$ in \eqref{typ} we can choose one pair with
\[
               |\ell L(UMV)e|\ge c_1\|L(M)\|.
\]
Fix a pair working for a subfamily of volume bounded below,
by finite pigeonholing. Use words $P^a U M V P^a$ with a
sufficiently large \emph{fixed} $a$. On a fixed narrow double
cone about $\R e$ they act in $E_2$ into the same cone and
expand by at least $c_2\|L(M)\|$, where $c_2>0$ is independent
of $l$. Indeed after dividing by
$(\lambda\beta)^{2a}\|L(M)\|$, their actions are uniformly
close to scalar multiples of $e\ell$ whose absolute scalars
are bounded below. The new standard norm is at most
$C_2\|M\|$. Their total volume is bounded below by a fixed
positive constant by distortion, and their common split length
is $J R_*$ with $J=l+O(1)$. There are only finitely many possible
choices of the two connecting words.

Add $P^J$. To ensure Zariski density take the equal-length
list $Z_i$ of $R_*$ split returns from Section~\ref{sec:absolute}, whose
ratios to one member generate a Zariski-dense group. Choose a
single word $U_0$ of $b R_*$ returns with
$\ell L(U_0 Z_i)e\ne0$ for every $i$. Each condition is
nonempty Zariski open by irreducibility, and the group is
irreducible as an algebraic variety. Add
\[
                  P^{a'} U_0 Z_i P^{b'},\qquad
             a'+b'=J-b-1,\qquad |a'-b'|\le1.
\]
Their ratios give a common conjugate of the desired ratios.
The same cone argument applies: after division by
$(\lambda\beta)^{a'+b'}$ their actions converge to nonzero
multiples of $e\ell$, while their standard norms are
$O(\lambda^{a'+b'})$. Discard duplicates. For all large $J$
each letter thus expands on the cone by at least its standard
norm times $C_3 e^{c_3 J}$ for fixed positive constants,
using \eqref{typ}. The cone is preserved, and standard norms
are submultiplicative. The exterior-square comparison, with
a slightly smaller $\gamma_0$, gives the second inequality
of the lemma for every product. The upper norm bound follows
from \eqref{typ}, the fixed buffers and unimodularity for
full inverses.
\end{proof}

\begin{lem}\label{wings}
Given arbitrarily small $\eta>0$, one may choose $J$ of
Lemma~\ref{cone} and a compact two-sided shift space of such
letters with (U), limiting rows independent on absolute homology, and
bounded gaps for each length of run of $P^J$. Its past
suspension parameters and future width parameters separately
support probabilities with ball bounds $C r^{m_0-\eta}$.
\end{lem}

\begin{proof}
Apply the stationary construction of Section~\ref{sec:stat},
to the alphabet of Lemma~\ref{cone}. We spell out the changes
and the two-sided conclusion. Give the free letters probabilities
proportional to their width volumes. The only use of a total
free volume at least $1/2$ in Part~I\ was to bound the
normalizing factor in the word estimate. Here replace $2$
there by $1/c_0$. Thus for $n$ letters with $r$ prescribed
periods the word probability is at most
$e^{C_4 n+C_5 Jr}\mathcal V(u)$, with $C_4,C_5$ independent of
$J$. The free frequency estimate still applies by Zariski
density and the inclusion of $P^J$. All other tests in Section~\ref{sec:stat}\
use diameter, volume, the free estimate and the same period.

The construction gives an ergodic marked process $\theta$ with
\[
      h(\theta)+\lim_{n\to\infty}
          n^{-1}\int\log\mathcal V(y|n)\,d\theta(y)
                    \ge -(1+C_4+C_5 J\delta)
\]
for arbitrarily small placement density $\delta>0$.
Use its two-sided extension. Almost every future satisfies the
original tests and has the entire support as its set of marked
two-sided limits, by recurrence of each positive cylinder.
Consequently the support after forgetting the marks has the
asserted uniform properties, by the passage to limits in Section~\ref{sec:stat}.

The forward ball estimate in Section~\ref{sec:stat} applies. For
the past, use that the reversed process has the same entropy
rate and $\mathcal V^-$ is uniformly comparable to $\mathcal V$ on
each chronological word. The almost-additive expectation
limit is therefore the same on past blocks. The reversed
Shannon--McMillan--Breiman theorem and the same block
averaging for log volumes now give the identical estimate
for past cylinders. Specifically, restrict separately in
each direction to a compact positive-mass set where for all
large $n$ the marked cylinder mass is at most
$e^{(2+C_4+C_5J\delta)n}$ times the corresponding volume.
Forget marks at cost $\le 2^n$. The disjoint cylinders
meeting a ball of radius $r$ at
$n=\lceil\log(C/r)/(a_0J)\rceil$ have total volume
$O(r^{m_0})$, since their diameters are at most $r$.
The exponent loss is at most
$(2+C_4+\log 2)/(a_0J)+C_5\delta/a_0$.
Choose $J$ large, then $\delta$ small.
\end{proof}

\section{Prescribing a local comparison in any standard order}\label{sec:excursion}
Use a left past and a right future as in Lemma~\ref{wings}.
Between them place $LQ^NR$, where $L,R$ are the fixed buffers
described below. Completing the delimiter at both ends and splitting
at every intermediate occurrence makes this a word of split returns.
Here $u$ is a terminal width, not the prescribed mixing coefficient.
To avoid confusing the grouping parameter with the radical, denote
the latter by $K_0$ for the rest of this construction.

Let the top be $0,\ldots,w$ with $w=d-1$ and the bottom $w,M,0$, for an arbitrary permutation $M$ of the middle letters. Use $\Omega_{ij}=1$ for $i<j$ reversed in the bottom order and zero otherwise above the diagonal, extended skew-symmetrically. Put $K_0=\ker\Omega$, $V=\mathbb R^d/K_0$, $E=V^*$, $r=\dim V=2g$. A height row is called independent on $V$ if its integral kernel is exactly $K_0\cap\mathbb Z^d$. This is the independence required throughout, not independence of $d$ entries.

Use the full top tour $Q=I-e_w e_w^t\Omega$. Before $Q^N$ let widths be $(x_0,\dots,x_{w-1},W)$, $W=N+u$, and after it $X=(x_0,\dots,x_{w-1},u)^t$, with $\sum x_i=1$. In pre-tour suspension coordinates take
\[
 \tau_i>0\ (i<w),\quad \sum_{i<w}\tau_i=1,\quad T=\sum_{i\le w}\tau_i\in(0,\tau_0).\tag{O}\label{open}
\]
The raw heights $h^t=-\Omega\tau$ have $h_w=1$. Write $P_i,L_i$ for the sums of $\tau,x$ over small letters strictly before $i$ in top order, and $B_i^{\rm bot},R_i$ for the corresponding small-letter bottom prefixes (omitting $w$). Then
\[
 h_i=P_i+H_i,\quad H_i=1-T-B_i^{\rm bot}\quad(i<w),\quad
 h_0=\tau_0-T,\quad A=W+\sum_{i<w}x_i h_i .
\]
Here $A=W+B$ is raw area, $B=\sum_{i<w}x_i h_i$. In particular $0<H_i<1$ and $H_i>\tau_i$ for middle letters.

These open conditions can be forced by fixed buffers. Write $A_0B_0$ for the positive delimiter in Section~\ref{sec:absolute}. Begin the left buffer with $B_0$. For each middle $i$ take enough top wins to make $i$ bottom last, a full bottom tour, and the remaining top wins in a full tour. By Section~\ref{sec:absolute} this loop equals $(I+e_i e_i^t\Omega)Q$. On suspensions the inverse first adds the current $h_i$ to $\tau_i$, making it the top prefix through $i$ minus the bottom prefix strictly before $i$, positive by strictness, and then changes only $\tau_w$. Other small positive entries stay positive. At the end the last arrow is a top win, so the total is negative (the new total is the old total minus the bottom-last entry). A full bottom tour now adds $h_0=\tau_0-T$ to $\tau_0$; the new total is the old $\tau_0>0$, smaller than the new $\tau_0$. Normalize. Take the right buffer $R=B_0A_0$. The outside charts stay compact by positivity and strictness of the buffer maps as in Section~\ref{sec:absolute}. The area-one scaling factors are comparable to $(1/W,1)$ on the left and $(1,1/W)$ on the right.

\subsection{Coincident labels}

For $i<w$ write $\epsilon_i=1_{i>0}$. Group small letters by equality of the rows
$\Omega_i-\epsilon_i\Omega_w$. Equivalently use equal rows of the inversion matrix $\Omega_M$ of the middle permutation, adjoining a zero row for $0$. For independent $h$ on $V$,
\[
 h_i-h_j\in\mathbb Z\ \Longleftrightarrow\ i\sim j,\qquad
 h_i-h_j=(L_i-R_i)-(L_j-R_j)=\epsilon_i-\epsilon_j\quad(i\sim j).
\]
Indeed column $0$ of the row equality fixes the integer, and applying it to the width column gives the width identity. Equivalent middle letters have the same mutual order on both lines.

\subsection{Exact comparison}

Write $[i]$ for the class of $i$. For each class $C$ put $X_C=\sum_{i\in C}x_i$, $T_C=\sum_{i\in C}\tau_i$ and set
\[
 F=1-\sum_C X_C T_C.
\]
With $\mathrm V,\mathrm H$ the vertical and horizontal translations and $\mathfrak m$ normalized area, we claim for integers $1\le m\le W$
\[
 \mathfrak m\{\mathrm V_m p=\mathrm H_{-m}p\}=1-mF/A.             \tag{L}\label{eq:localcount}
\]

\paragraph{Seams.} The positive and negative zips now use different orders. Walking left, below the zip at $P_j$ go to the top predecessor with unchanged height. Above it go to the bottom predecessor preserving depth below the roof. At $j=1$ and $h_0<y<P_1$ the first rule instead continues across roof $0$ to the right edge of $w$ at height $y-h_0$. These rules follow by matching the top vertices and the bottom vertices: the upper part has depth $H_j$, and if the preceding small bottom letter is $k$ then $H_k=H_j+\tau_k$. Thus an ascent continues all the way to $w$; the leftmost small bottom letter has $H_j=1-T$, leaving exactly the exceptional height range on the right edge of $w$. On the descent $h_k>P_{k+1}$ for middle $k$; only $0$ has the exceptional truncation.

From the left side of $w$ the path turns at $j$ for $P_j<y<P_{j+1}$, except that at zero use $0<y<h_0$. These are the ordinary turns; they exclude $h_0<y<P_1$. It returns to $w$ after distance $1-L_j+R_j$, with height change $1-h_j$. The exceptional interval $(h_0,P_1)$ costs $1-x_0$ and changes height by $-h_0$. On ordinary turns $0<h_j-y<1$; on the exceptional one $0<y-h_0<1$. Disregard all seam boundaries.

\paragraph{Sources in $w$.} The strip $m<X_0<W$ contributes $W-m$. Write the other abscissae as $X_0=l+L_i+v$, $0\le l<m$, $0<v<x_i$ and $b=m-l-1$. The vertical trajectory enters $i$ at $v$ with time $y+b$ left to account for from its floor. If this is below $h_i$ it ends there. Otherwise it returns to $w$ at final coordinates
\[
 (W-1+R_i+v-q,\ y+b-h_i-q),\qquad q=\lfloor y+b-h_i\rfloor.
\]
No second passage through the small region is possible. The matching possibilities are:

\begin{itemize}
\item Direct descent to $i$: $b=0$, $y<P_{i+1}$ (use $y<h_0$ at zero).
\item Ascent into $i$ after an ordinary turn at $j$: $i$ precedes $j$ in bottom order, $j\sim i$, $b=\epsilon_i-\epsilon_j$.
\item Ordinary return to $w$ via $j$: $j\sim i$ and $q=b-1+\epsilon_j-\epsilon_i\ge0$.
\item Exceptional return to $w$: $0\sim i$ and $q=b-\epsilon_i\ge0$.
\end{itemize}

Indeed comparing heights forces the displayed equalities, and the depth inequalities give those floors. To check abscissae, add $X_0$ to the turn distance; for an ascending endpoint in $i$ subtract $R_i+v$. The width identity above gives the required distance or endpoint in each case. Thus the matching heights have length $T_{[i]}$ if $b\ge1$ and
$P_i+\sum_{j\ge i,\ j\sim i}\tau_j$ if $b=0$. In particular for $b=1$, $i>0$ equivalent to zero, the ascent via zero and exceptional return together account for all of $\tau_0$.

\paragraph{Small sources.} From $(v,y)$ in $i$, the initial ascent for $y>P_i$ works throughout, contributing height $H_i$. Below $P_i$ the descent turns at $j<i$. Now the ordinary distance to $w$ is $v+L_i-L_j+R_j$ and the vertical endpoint in $w$ uses $q=\lfloor y+m-h_i\rfloor$. Comparing as above forces $j\sim i$ and $q=m-1+\epsilon_j-\epsilon_i\ge0$, which suffice. The only remaining ordinary match is $m=1$, $j=0\sim i$, $y<h_0$, where both endpoints stay in or return to $i$: the ascent changes height by $h_i-h_0=1$ and the distance to $(v,y+1)$ is $L_i-L_0+R_0-R_i=1$. On the exceptional path the distance to the right edge of $w$ is $v+L_i-x_0$. This turn works precisely for $0\sim i$, $q=m-1$. Thus add height $\sum_{j<i,\ j\sim i}\tau_j$. Combining all sources gives raw success
\[
 W-m+\sum_i x_i(h_i+mT_{[i]})=A-mF,
\]
as claimed.

The mixed rank of $F$ in the two normalized parameter spaces is
the number of groups minus one. Both group-sum maps surject onto
their sum-one hyperplanes and the dot product is nondegenerate on
the associated sum-zero spaces. Replacing each middle basis vector
$e_i$ by $e_i-e_0-e_w$ splits off the symplectic pair $0,w$, leaving
$\Omega_M$. Thus there are at least $2g-2$ distinct nonzero rows,
in addition to the zero group. In particular $F>0$ and the mixed
rank is at least two, even when $\Omega$ is singular.
\section{Why unrelated comparison times cannot compete}

\begin{lem}[Commutator test]\label{comm}
Suppose compact area-one translation surfaces in a fixed
stratum of genus at least two converge in marked regular charts to a surface with
no vertical saddle connection. For $t_j\to t\ne0$ and arbitrary
real $s_j$ it is impossible that
\[
          \m_j\{\VV_{t_j}p=\HH_{s_j}p\}\longrightarrow1.
\]
There is the analogous statement with horizontal and vertical
interchanged.
\end{lem}

\begin{proof}
If the displayed convergence held, for every fixed $b$ we
would have
\[
    \m_j\{\VV_{t_j}\HH_b p\ne\HH_b\VV_{t_j}p\}
     \le 2\m_j\{\VV_{t_j}p\ne\HH_{s_j}p\}\longrightarrow0.
\]
This uses only area preservation and the horizontal flow law
off null sets. We show positive commutator defect on the limit,
persisting on the approximants. Reverse time if necessary so
$t>0$. Choose an incoming vertical prong at a genuine zero,
and $0<u<t$ small enough for a cone neighborhood at distance $u$
along the two outgoing continuations. The incoming segment
of length $t-u$ is regular except at its endpoint by absence
of vertical saddle connections. The two one-sided perturbations
at its starting point, a horizontal distance $h$ to either side,
arrive after time $t$ near the two distinct outgoing points at
distance $u$. Their separation remains bounded below as
$h\downarrow0$, whereas a horizontal motion of time $2h$
has length $2h$. For a fixed sufficiently small $h$, the
two starting points are related by $\HH_{2h}$ and give
different outcomes for the two orders of motion. All trajectories
in this last comparison are regular, so the same strict
separation holds on a small open patch of positive area and
persists under the given convergence, contradicting the
inequality with $b=2h$.
\end{proof}

\paragraph{Uniformity assumptions on the wings.}
Consider a collection of two-sided chart histories for each $N$.
A history is either entirely in a fixed compact family of
strict marked charts with one-step scale ratios in $[c,C]$,
$1<c\le C<\infty$, or contains a single excursion as in
Section~\ref{sec:excursion}, with all preceding and following stages in such a
fixed compact family. We give the precise scale assumptions
for the latter. In the raw coordinates of Section~\ref{sec:excursion}, the
nearest compact chart on the past side has coordinate factors
$(\asymp W^{-1},\asymp 1)$ and that on the future side has
factors $(\asymp 1,\asymp W^{-1})$. The factors are diagonal,
positive, and the implied constants are uniform. On the
remaining wings a step toward the past expands the vertical by
a factor in a fixed $[c,C]$, $c>1$, and contracts the
horizontal by that same factor. Assume $u$ bounded, the
inequalities \eqref{open}, and heights independent on $V$
in the limiting charts. A finite number of recodings between
the two compact wings is harmless; their union with the
long run is treated as a single excursion.

For instance, these assumptions hold for compact positive
finite-alphabet wings as above, with a fixed positive
pre-buffer giving \eqref{open}, and a post-buffer taking
even the closed normalized suspension domain strictly into the
suspension cone. Indeed before the pre-buffer the width
column is the image of $(x,W)$ and has sum comparable to $W$;
after the post-buffer it comes from a base of width comparable
to one in the raw coordinates. At either stage normalize
this sum to one and the raw area $W+B$ to one. Positivity and
strictness in the compact wings give compact normalized data.
In taking limits at stages admitting arbitrarily many subsequent
compact stages there is no vertical saddle connection: its image
would be arbitrarily short in a compact family. The same statement
holds horizontally given arbitrarily many preceding compact stages.
This argument requires only the one indicated wing at a time.

\begin{thm}\label{top}
Under these assumptions, for all sufficiently large $N$,
on each history containing the excursion the largest possible
alignment over all nonzero vertical times equals
\begin{equation}\label{max}
                    1-\frac{F}{N+u+B}.
\end{equation}
Among positive times it is attained only at time one in the raw
coordinates. The threshold is uniform over the histories.
Histories with no excursion are bounded away from alignment
one by a fixed positive gap.
\end{thm}

\begin{proof}
We first consider histories with no excursion. Otherwise
there would be a sequence of coincidences of the two flows
with probability tending to one by Lemma~\ref{exact}.
Normalize the vertical times into $[1,C]$ in absolute value.
Take a subsequential limit of the marked compact charts with
their two-sided histories. It has no vertical saddle connection
by the compact future. Lemma~\ref{comm} gives a contradiction.

For the remaining assertion suppose there are counterexamples
at $N\to\infty$. By Lemma~\ref{exact} and
equation~\eqref{eq:localcount}, \eqref{max} is attained at time one,
since the base translation of $w$ is $-1$.
Thus there are positive times $t\ne1$ in raw coordinates and
horizontal times $s$ with
\[
              \m\{\VV_t p=\HH_s p\}\ge1-\frac{F}{W+B}
                                             \longrightarrow1.
\]
We claim $t/W\to0$ and $|s|/W\to0$.
Otherwise suppose, on a subsequence, that $t/W$ is bounded below.
In the first compact future chart the vertical time is comparable
to $t/W$. If necessary go further into the compact future until
the time first falls below one, losing at most a bounded
factor at the last step. The resulting time lies in a fixed
compact subset of $(0,\infty)$. Take a limit retaining its
whole compact future. Absence of vertical saddle connections
and Lemma~\ref{comm} give a contradiction. If $|s|/W$ is
bounded below, instead use a past chart, the compact past,
and the horizontal version of Lemma~\ref{comm}. This proves
the claim.

Away from the edges of the main rectangle, namely for
$t+|s|+2<X<W-t-|s|-2$, the vertical and horizontal paths
stay in the main rectangle apart from its successive roof
crossings. This region has asymptotically full normalized area.
The vertical motion from height $y$ ends at
$(X-\lfloor y+t\rfloor,\{y+t\})$, the horizontal motion at
$(X+s,y)$. Agreement even at a single regular point there
forces $t$ to be a positive integer $m$ and $s=-m$.
Since $m=o(W)$, equation~\eqref{eq:localcount} applies and the
defect is $mF/(W+B)$, strictly larger than $F/(W+B)$
unless $m=1$. This is the desired contradiction.
\end{proof}

\section{A measure on every prescribed level in an interval}\label{incidence}

In this section write $m=m_0=w$. Put $p=(\tau_0,\ldots,
\tau_{w-2},T)$ and $y=(x_0,\ldots,x_{w-2},u)$,
using $\sum_{i<w}\tau_i=\sum_{i<w}x_i=1$.
The map from the left parameter to $p$ and the map from the
right parameter to $y$ are nonsingular projective changes
followed by affine coordinate changes. On our compact sets
they preserve the ball exponents of Lemma~\ref{wings}.
Let $\mu_1,\nu_1$ be the two resulting probabilities. Here
we work with a product of parameter probabilities, not with a
joining of the interval maps.

\begin{prop}\label{slice}
Suppose $0<\eta<1/8$. There are $0<a<b$ and $N_0$ such that
for every $N\ge N_0$ and every $a\le z\le b$, the product
support carries a probability on
\begin{equation}\label{target}
                 F-z(1+(u+B)/N)=0
\end{equation}
with ball bound $C r^{2m-1-12m\eta}$. The constants may depend
on the two parameter sets.
\end{prop}
\begin{proof}
To simplify the Fourier notation put $\epsilon=\eta$ and
rename the two probabilities $\mu,\nu$. Set $\mathcal C=u+B$ within
this proof, and write $\mathcal B=F=1-\sum_C T_C X_C$.
The two functions $\mathcal B,\mathcal C$ are affine separately in
$p,y$. By the rank calculation in Section~\ref{sec:excursion}, we may use
an invertible two-by-two mixed minor. Relabel its active coordinates
on each side as $1,2$.
Take $\sigma=1/N$, also allowing $\sigma=0$ for the limit. Freeze the other coordinates $p',y'$. Write $Q=\mathcal B-z(1+\sigma\mathcal C)$ as
\[
 Q=p_1 A(y)+p_2 D(y)+E(p',y)
   =(p_1,p_2,1)\,\mathcal M\,(y_1,y_2,1)^{\mathsf T},
 \qquad \mathcal M=\mathcal M(p',y',z,\sigma).
\]
At $\sigma=0$ the polynomial $\det\mathcal M(p',y',\mathcal B(p,y),0)$ is not
identically zero: $\det\mathcal M$ is affine in $z$ with slope minus
the nonzero active mixed determinant, and $\mathcal B$ depends nontrivially on
the active coordinates. Also $A=\partial_{p_1}\mathcal B$ does not vanish
identically. Therefore choose a point of the joint support where both
quantities are nonzero, where we also exclude the zero set of a
further nonzero linear form in $X$ if needed in Section~\ref{junction},
and where $\mathcal B>0$. Indeed the product has exponent $2m-2\epsilon>2m-1$, so cannot charge a nontrivial polynomial zero set, which has dimension at most $2m-1$ by the implicit function theorem and induction on degree on the singular locus. Positivity follows from \eqref{open}.

Shrink to compact product neighborhoods of that support point and an
open positive interval $I$ around its $\mathcal B$-value so that $\mathcal B$ on those
neighborhoods is compactly contained in $I$ and so that $|A|$ and
$|\det\mathcal M|$ are bounded below for $z\in\overline I$,
$0\le \sigma\le\sigma_0$ after decreasing $\sigma_0$. Restrict the
probabilities and renormalize. These bounds hold also on a slightly
larger product box, where we put fixed smooth compactly supported
cutoffs equal to one on the restricted supports. We now use
\[
   \mathcal F=Q/A=p_1+p_2 U+V,\qquad U=D/A,\quad V=E/A.
\]
For each fixed $p',y'$ the map $(y_1,y_2)\mapsto(U,V)$ is projective,
injective and has absolute Jacobian $|\det\mathcal M|/|A|^3$ bounded
above and below. All derivatives on these boxes are uniformly bounded.
In particular no assumption of global nondegeneracy of the full
mixed Hessian is needed, even in the smallest case $m=3$.

\paragraph{A uniform Fourier estimate.}

Take nonnegative Schwartz $K$ on the real line with $\int K=1$ and
compactly supported smooth Fourier transform (use the normalized square
modulus of the inverse transform of a smooth bump). Let $K_R(t)=R K(Rt)$.
For any restrictions $\mu_1\le\mu,\nu_1\le\nu$ the integrals
\[
                   \int K_R(\mathcal F(p,y))\,d\mu_1(p)d\nu_1(y)
\]
converge as $R=2^j\to\infty$, uniformly with error $O(R^{-1/2+\epsilon})$
in the parameters and the restrictions. We give the details because
uniformity on small restrictions is useful below.

First consider a multiplier $\beta(\tau)$ supported on
$L\le|\tau|\le 2L$, $L\ge1$, with $|\beta|\le1$. Let $e(t)=e^{2\pi i t}$
and $K_\beta(t)=\int e(\tau t)\beta(\tau)\,d\tau$.
For ordinary Lebesgue densities $f,g$ supported in our enlarged boxes,
\[
 \left|\iint K_\beta(\mathcal F(p,y)) f(p)g(y)\,dp\,dy\right|
                \le C L^{-1/2}\|f\|_2\|g\|_2.                         \tag{F}
\]
Indeed freeze $p',y'$ and change variables by the projective map above,
absorbing its Jacobian into $g_*(U,V)$ with $L^2$ norm controlled by
that of the $y_1,y_2$-slice of $g$. Fourier transform the $p_1$ and $V$
coordinates. At a given $\tau$ the remaining phase is $e(\tau p_2 U)$,
whose integral operator from $L^2_U$ to $L^2_{p_2}$ has norm
$|\tau|^{-1/2}$ by Plancherel and dilation. Cauchy--Schwarz in $\tau$
and Plancherel in $p_1,V$ give the asserted slice bound. Integrate in
$p',y'$ using their bounded support and Cauchy--Schwarz. Smooth compact
densities suffice initially, followed by approximation.

For the restricted measures insert the two fixed smooth cutoffs
$\chi(p),\psi(y)$. The joint Fourier transform of
$\chi\psi K_\beta(\mathcal F)$ at $(\xi,\eta)$ is bounded for any $l$ by
$C_l L(|\xi|+|\eta|)^{-l}$ when $|\xi|+|\eta|\ge C_* L$, with
$C_*$ sufficiently large. Indeed the phase
$\tau \mathcal F-\xi p-\eta y$ has a partial derivative of modulus at least
$c(|\xi|+|\eta|)$ on the support, while higher derivatives are
$O_l(L)$; repeated integration by parts in a maximal coordinate gives
this estimate. Hence up to $O_M(L^{-M})$ for any $M$ we may replace
each measure by its convolution with $L^m\varphi(L\cdot)$ for a fixed
Schwartz function $\varphi$ whose smooth Fourier transform equals one
on $|\xi|\le C_*$ and vanishes for $|\xi|\ge 2C_*$. This follows directly
by integrating the tail estimate against the bounded Fourier transforms
of the measures. The convolutions have $L^1$ norm $O(1)$ and $L^\infty$
norm $O(L^\epsilon)$, the latter by the Frostman bound and dyadic
annuli for the rapidly decreasing kernel. After multiplication by the
fixed cutoffs the two $L^2$ norms are therefore $O(L^{\epsilon/2})$.
By (F) the shell integral is $O(L^{-1/2+\epsilon})$.

To pass from $K_R$ to $K_{2R}$, the difference multiplier
$\widehat K(\tau/(2R))-\widehat K(\tau/R)$ is $O(L/R)$ on shells
$L\lesssim R$, zero above them, and $O(1/R)$ below frequency one.
The shell bound summed with these weights is $O(R^{-1/2+\epsilon})$.
Dyadic telescoping proves the uniform convergence assertion. In
particular the limits for fixed measures are continuous functions
of $(z,\sigma)$ by uniform convergence and ordinary continuity at
each finite scale.

\paragraph{Positivity and the measure on the level.}

With the full restricted probabilities let $\mathcal D(z,\sigma)$
denote the limit. At $\sigma=0$, $A$ is independent of $z$ and
$\mathcal F=(\mathcal B-z)/A$. Therefore
\[
        \int_I \mathcal D(z,0)\,dz
                    =\int |A|\,d\mu\,d\nu>0 .
\]
To justify this directly, integrate $K_R((\mathcal B-z)/A)$ in $z$ first;
$\mathcal B$ stays away from the interval endpoints, and the integrals are
bounded by $|A|$. It follows by continuity that a nontrivial closed
subinterval $[a,b]\subset I$ has a uniform positive lower bound
$\mathcal D(z,\sigma)\ge c>0$ for $0\le\sigma\le\sigma_0$, decreasing
$\sigma_0$ as necessary.

For each such $(z,\sigma)$ take a weak limit of the positive measures
$K_R(\mathcal F)\,\mu\otimes\nu$ on the compact product as $R=2^j\to\infty$.
It has mass at least $c$ and is supported on $Q=0$ by rapid decay.
To bound the mass of any open ball of radius $r<1/2$, enclose it in
a product of two open $r$-balls and restrict the initial measures
to those balls. By the open-set inequality and uniform convergence,
the limit mass in the ball is at most the integral for the restrictions
at dyadic $R\asymp r^{-6m}$ plus $O(R^{-1/2+\epsilon})$.

For this finite-scale integral, the same nonstationary-phase estimate
applies to the multiplier $\widehat K(\tau/R)$ on $|\tau|\le C R$,
so use the two convolutions at scale $1/R$ and the fixed cutoffs,
with negligible error. Their sup norms are at most $C R^\epsilon$
and outside their respective doubled $r$-balls they are negligible:
the Schwartz decay gives $C_l R^m(1+Rr)^{-l}$, smaller than any
power of $r$ by choosing $l$ large. On the doubled balls,
$\partial_{p_1} \mathcal F=1$, so integrating in $p_1$ costs at most
$\int |K_R|=1$ and the remaining $2m-1$ coordinates range over a
volume $O(r^{2m-1})$. Consequently the ball mass is at most
\[
 C\bigl(r^{2m-1}R^{2\epsilon}+R^{-1/2+\epsilon}\bigr)
                      \le C' r^{2m-1-12m\epsilon}.
\]
Normalize the positive limit by its mass to conclude. No Frostman
bound is required on each fixed-$y$ slice; the estimate is joint
on the entire level hypersurface.

Take $\sigma=1/N$ for all large $N$ to obtain \eqref{target}.
\end{proof}

\section{The frequency test across the junction}\label{junction}

This section prevents a possible failure of the construction.
Changing the entire past may alter the incoming row enough
to destroy the long frequency tests in the right half-history.
We show that the bad pairs are negligible even \emph{on each
prescribed level} given by Proposition~\ref{slice}.
Put $m=d-1$, $\alpha=z/N$ and retain the pre-tour height $h$ and
post-tour column $X$ from Section~\ref{sec:excursion}. Use bars for
induced maps on $V$ and $\pi$ for projection to $V$. Fix $N,z$;
multiplicative constants but not the rates in units of $J$ may depend
on them. For fixed $X$ set $Y_i=X_{[i]}$ for small $i$, $Y_w=0$, so $F=1-\tau^tY$. Put $D=Q^N R$. Use ordinary surface volume on the smooth level \eqref{target} for now, \emph{not} a conditional density assertion for the singular level measure.

\begin{itemize}
\item If $k^tY$ is not identically zero for some $k\in K_0$, require $|k^tY|$ bounded away from zero on the incidence patch. The direction $k$ is tangent to $\sum_{i<w}\tau_i=1$ by row $w$ of $\Omega$, and leaves $h$ fixed. Solve \eqref{target} for that single coordinate: its derivative is $-k^tY$. Thus at each $X$ one integrates over all $h\in E$, $h_w=1$, with bounded remaining relative variables, on a bounded patch with bounded density.
\item Otherwise $Y$ annihilates $K_0$ for all $X$. Write $\Omega^{-1}Y$ for the unique \emph{class} solving $\Omega v=Y$. The level is $h g(X)=0$ on $h_w=1$, where in $V$
\[
 g(X)=e_w-\Omega^{-1}Y-\alpha Q^N X,\qquad
 (Q^NX)^t\Omega g(X)=1-\sum_C X_C^2>0.                         \tag{T}\label{eq:pairing}
\]
This follows from $h=\tau^t\Omega$ and skew symmetry. All relative variables are free. The nonzero active derivative gives bounded density relative to $dX$ times affine fiber volume times relative volume on this patch. In this case the normalized height fiber has dimension $r-2$; in the first it has dimension $r-1$.

\end{itemize}
Let $M$ denote a length-$l$ future wing product. In the second case the hyperplane of rows $y=t hD$ annihilates $\bar D^{-1}g(X)$. This normal stays uniformly away in angle from the leading left two-plane of $\bar M$ for large $l$, for $X$ belonging to the future cylinder and also within a shrinking enlargement. Indeed $\pi(R^{-1}X)$, with $\pi$ projection to $V$, approaches the first left singular line projectively: by contraction all normalized positive columns of $M$ approach the same direction as $R^{-1}X$. Project this rank-one approximation and restrict to a fixed complement of $K_0$, using the norm comparison in Section~\ref{wingfam}. The leading quotient two-plane is asymptotically isotropic, with pairing bounded by $\|\bar\Omega\|/(\sigma_1\sigma_2)$ by symplecticity. Its containing the normal in a limit would contradict \eqref{eq:pairing}, since $D R^{-1}X=Q^NX$. In the first case there is no hyperplane constraint.

In either case let $j$ be the dimension of the space swept out by $y$ ($r-1$ or $r$). For a fixed integral endpoint $v_0$ and $H\ge1$, the condition
$\|t h D M-v_0\|\le C$, $H^{-1}\le |t|\le H$, for some $t$, costs at most
\[
                 O_{N,z}(H^{2j-3}/\sigma_2(\bar M))
\]
in normalized height fiber volume. Indeed project $v_0$ to $E$ and slice $y$ along the two expanding coordinates: the cost in the radius-$O_N(H)$ ball is $O_{N,z}(H^{j-2}/(\sigma_1\sigma_2))$. Each witness persists with one extra unit of error over a $t$-interval of length $\gg_N1/\sigma_1$ away from zero; the Jacobian is $\asymp_N |t|^{j-1}$. This proves the bound.

\subsection{Exceptional words at a fixed level}

Index the special letter just before the start of the right
ordinary future; put the latter at position $0$. For a fixed
annulus $a'\le |v|\le b'$ test all windows of length $n$
starting at $s\in\Z$. Choose a small constant $\theta>0$.
If $s\le-\theta n$, the part of the window before the
special letter has length at least $\min(n,\theta n-1)$.
Its incoming normalized height is exactly that supplied by
the left history. Thus (U) holds on this initial part.
If $s\ge\theta n$, compare to a full history realizing the
right future. Its unit row at $s$ differs by
$O(e^{-a_0 J(s-1)})$ by reverse contraction. On an initial
fraction of the window of length $\lfloor c_\theta n\rfloor$
the discrepancy, amplified by at most
$e^{C_0 J c_\theta n}$, is $o(1)$ if $c_\theta$ is small
enough. Use (U) on this fraction and halve the threshold.
All these estimates are uniform in the two chosen histories.

It remains to handle $|s|<\theta n$. Let $M_j$ denote the
first $j$ symbols of the right ordinary future, in matrix
notation, and put $l=n+s$. Thus $(1-\theta)n\le l\le(1+\theta)n$.
If a test on this window has at most $\theta n$ indices
exceeding a threshold $\eta_*$, then
\begin{equation}\label{roundseq}
          t hD M_j,\quad 0\le j<l,
\end{equation}
have at most $2\theta n$ such indices for some
\[
 H^{-1}\le |t|\le H,\qquad H=C_{N,z,a',b'} e^{C_0J\theta n}.
\]
Indeed, for $s<0$ drop the initial part through the special
letter; the row at position zero is a scalar multiple of $hD$.
For $s\ge0$ extend back to zero, allowing $s$ extra exceptional
indices. In both cases the scalar has the stated bounds by
Lemma~\ref{cone} applied also to inverses, enlarging the
constant for the one fixed central matrix.

Round \eqref{roundseq} to nearest integer rows, including the
untested endpoint $j=l$. There are $O_N((1+H)^d)$ initial
choices. The correction to the matrix update at each step
takes at most $e^{C_6J}$ possible integral values, and is
zero if both errors are $\le\eta_*$, provided
$(1+e^{C_0J})\eta_*<1$. At most $4\theta n+1$ corrections
are nonzero. For a fixed right word, the number of possible
endpoint vectors is at most
\begin{equation}\label{numvec}
 C_{N,z,a',b'}\exp\{C_7 J\theta n+
                      C_7\theta\log(1/\theta)n\}
\end{equation}
for small $\theta$ and all sufficiently large $n$, by the
binomial bound. At the endpoint the Euclidean error is
$\le\sqrt d/2$. No left-word count is needed here.

By the fiber estimate above and \eqref{numvec}, choosing $\theta$ small
enough in terms of $C_0,C_7,m,\gamma_0$ gives the following:
at each eligible $X$ the total exceptional fiber volume for
this word is $\le C_{N,z,a',b'}e^{-\gamma_0 Jn/2}$.
This remains true with one additional unit of endpoint error.
To apply a ball estimate for a possibly singular level measure,
we need the estimate on a neighborhood of the exceptional set.

Put $r_n=e^{-C_8 J n}$ with $C_8$ sufficiently large,
independent of $J,N,z$. Moving a pair on the level by
$O(r_n)$ costs at most one additional unit in its endpoint
test, since $H\|D M_l\|\le C_{N,z,a',b'} e^{3C_0 Jn}$.
At a fixed length $l$ the right cylinders in $X$ are disjoint
open simplices: they are obtained by fixed projective maps
from those of the ordinary width section. Their number is at
most $e^{C_9 J l}$ by the lower volume bound from
Lemma~\ref{cone} and \eqref{vol}.
All are in a bounded region and each boundary consists of
boundedly many flat pieces. Enlarging each by $O(r_n)$ adds
$O(r_n)$ to its volume, so the total enlarged volume is
bounded if $C_8>3 C_9$. The transversality estimate above
holds on the enlargements. Integrating in $X$ and summing
over $s$ shows that the $O(r_n)$-neighborhood on the level
has volume at most $C_{N,z,a',b'} n e^{-\gamma_0Jn/2}$.

A maximal $r_n$-separated set on the exceptional part has
cardinality at most this volume bound times $O(r_n^{-(2m-1)})$,
using the smooth graph in the slightly larger patch.
By Proposition~\ref{slice} the exceptional probability is
therefore at most
\[
         C_{N,z,a',b'} n e^{-\gamma_0 Jn/2}\,
                                      r_n^{-12m\eta}.
\]
Choose the dimension loss $\eta$ in Lemma~\ref{wings} so small
that $12m\eta C_8<\gamma_0/4$. This is legitimate:
$\gamma_0,C_0,C_9,C_8$ can all be fixed independently of $J$
by Lemma~\ref{cone} and the volume estimates. The constants
depending on $N,z$ do not affect summability, since we choose
the two histories afresh at each exact level.

Borel--Cantelli and a countable exhaustion by compact annuli
give (U) for almost every pair on the chosen level. The
threshold for the whole test is the minimum of the three
thresholds for the three start ranges. Independence on $V$
holds everywhere needed: the height on the left belongs to
an ordinary history with that property, and every fixed
subsequent step, including the whole junction, acts by a
unimodular matrix up to scaling. Limits at positions tending
to either infinity belong to the ordinary support. Thus the
entire shift orbit closure has heights independent on $V$. It has
(U) as well by passage to finite windows with a halved
threshold. Bounded gaps for each length of run of $P^J$
hold on each side and therefore also across the single
junction. This finishes the construction of a two-sided
target at every level \eqref{target}.

\section{Inserting a prescribed two-sided history}\label{sec:insertion}

Here we explain how to put a special comparison into the limit set of
a large family without generating any new contexts for the special
symbol. The constants for the frequency tests are allowed to depend
on the special symbol. The ordinary alphabet and the pressure exponent must not.

Use the split section of Section~\ref{sec:absolute} with its absolute
initial clock, and its split-return alphabet. Write $P$
for the positive period there, of $R_*$ split returns. A symbol in
what follows is a nonempty finite string of split returns, with its
actual ordering of the tower words. Fix a finite alphabet of
\emph{ordinary} symbols and a positive constant $\chi_{\rm L}$. We now shift the indices by one and let
$X=(D_i)_{i\in\mathbb Z}$ be a two-sided target in which $D_i$ is
ordinary for $i\ne0$ and $D_0$ is a single distinguished symbol,
possibly very large. We assume:
\begin{enumerate}
\item For some fixed $s\ge1$, the symbol $P^s$ occurs in arbitrarily
long runs, with a finite gap bound for each prescribed run length.
The frequency condition (U) holds uniformly on $X$, and
each height row of every history in its shift orbit closure has
integral kernel $K_0\cap\mathbb Z^d$.
\item There are arbitrarily large integers $q$ such that
\begin{equation}\label{eq:glue-growth}
 \sigma_2(D_{-q}\cdots D_{-q+j-1})\ge c_X e^{\chi_{\rm L} j}
                     \qquad(1\le j\le q/2)
\end{equation}
with $c_X>0$ common to these choices of $q$. Here $\sigma_2$ denotes
the second singular value on $V$. In particular no growth across $D_0$
is required.
\end{enumerate}

\begin{prop}\label{prop:glue-target}
Take $p<d$ sufficiently close to $d$ and $K$ sufficiently large.
Suppose a finite dictionary of $K R_*$-return words contains $P^K$
and the padded generators, and has $\sum\mathcal L(M)^{-p}>1$.
Given the target above, there are families of dimension arbitrarily close
from below to $d-1-(d-p)/2$ satisfying the alignment formula. Their
two-sided limits include the grouped target. Every such limit is a
shift of the grouped target or consists of free dictionary words
and $K$-fold groupings of the ordinary target symbols.
The required closeness of $p$ depends only on the section,
the ordinary target alphabet and its left growth exponent.
\end{prop}

In this statement grouping $K$ successive symbols starts at indices
$iK$ in the target, so the special letter is the group beginning at zero.
Grouping leaves the supremum of alignment unchanged: after equal
labels and heights have been reached, further unstacking preserves
them, and a change of reference stage merely rescales vertical time.

\begin{proof}
Give the dictionary its independent law proportional to
$\mathcal L(M)^{-p}$, normalized after adjoining the required words.
Ordinary forced sites use $P^K$; target sites use $K$ successive
target symbols. At any fixed window the schedule thus determines the
split length. We will use \eqref{pr:tilt} in the form
\begin{equation}\label{eq:glue-vol}
 \Pr(\text{family})\le C\exp(C_X H+C_1(d-p)KR_* n)V_0^{1/2}
\end{equation}
for $n$ groups, $H$ prescribed, with total reverse volume $V_0$.
Here $C_X$ may depend on the individual construction; $C_1$ does not.
Write $\beta>1$ for the second largest eigenvalue of $P$. Choose
$b>1$ so the norms of $P$ and the original ordinary letters are at most
$e^b$. Set
\[
 \gamma=\min(1,\chi_{\rm L},\log\beta)/32,\qquad
 a_0 T_0>b+2
\]
with $T_0$ a positive integer. First choose $d-p$ small enough that
\[
 C_1(d-p)R_* T_0<\gamma/4,\qquad C_1(d-p)R_*<a_0/16 .
\]
In the schedule below the letter $p$ in overlap counts is a local
integer, unrelated to the pressure exponent. Fix $K$ and take $B$
bounding all grouped
symbol norms and inverse norms, including the exceptional one.
Choose $\delta_1,\zeta_0,\zeta>0$ so that
\[
 C_X\delta_1<\gamma K/4,\quad
 \zeta_0<\delta_1/2,\quad
 \max(\zeta,\zeta_0)<1/16,\quad
 \max(\zeta,\zeta_0)\log B<\gamma K .
\]

\textit{Placement.}
Pass to a subsequence $q_i$ in \eqref{eq:glue-growth} for which
$L_i=2\lfloor q_i/K\rfloor$ satisfies $L_{i+1}\ge2L_i$ and
$L_1$ is sufficiently large. Use the layout of Section~6.1,
with these lengths in grouped symbols. All estimates there are
unchanged because the sum of lengths at most $R$ is at most $2R$.
Thus each prefix of length $n$ has at most $\delta n$ prescribed
sites; after deleting the intersection with one run the same holds
in every window. For each $i$ every sufficiently long window
contains $L_i$ consecutive prescribed sites in a single run.
Here $\delta>0$ will be taken sufficiently small.

In that layout choose successive periods $D_i^{\rm per}$ so
large that the first candidate run of length $L_i$, starting at
$D_i^{\rm per}/2$, ends more than $C_*L_i$ sites before the
first candidate of any larger size. It is then always retained.
Replace this one run of each size by the grouped target segment
with grouped indices $-L_i/2,\ldots,L_i/2-1$; leave all other runs
constant $P^K$. Grouping preserves the bounded-gap assertion in
the target, with periodic letter $P^{sK}$. Consequently every
sufficiently long window contains a block of any given length of
one of $P^K,P^{sK}$. A two-sided limit with a distinguished group
must be a shift of the grouped target, since its distances to
both ends of the prescribed run tend to infinity. Centering on
the distinguished groups realizes that target itself.

\textit{Windows entering a prescribed run.}
Use the annulus $a\le |u|\le b'$ of Section~6.2, for
the present alphabet, and write $\widehat h_j$ for the unit
height row. Suppose a window starting at $j$ meets one prescribed
run in $m$ symbols. Suppose the number $p$ of symbols before that
run in the window is at most $\zeta m$ and the number $h$ of
symbols of the same run before the window is at most $\zeta_0 m$.
At least one of $h,p$ is zero. Put $l=\lfloor m/5\rfloor$,
$n'=p+l-h$, and let $Q$ be the matrix of the first $n'$ letters
of this window. Then for sufficiently large $m$,
\begin{equation}\label{eq:glue-sv}
          \sigma_1(Q)\le e^{(b+1)Km},\qquad
          \sigma_2(Q)\ge e^{3\gamma Km}.
\end{equation}
Indeed the first $l$ letters of the prescribed run have second
singular value at least
$c'_X\exp(Kl\min(\chi_{\rm L},\log\beta))$. For the constant run this
follows by diagonalization. For target run $i$ these letters
start $q_i-K L_i/2<K$ raw target letters into the product of
\eqref{eq:glue-growth}, and end before its halfway point, since
$m\le L_i$. Removing the initial remainder costs only a bounded
factor, by $\sigma_2(AB)\le\|A\|\sigma_2(B)$.
Only ordinary letters have been used here. Prepending $p$
letters or deleting $h$ letters costs a factor at most
$B^{p+h}\le e^{\gamma Km}$, proving \eqref{eq:glue-sv}.
The use of a short initial segment, rather than the whole run,
is essential: no lower bound for a singular value through the
central exceptional symbol is used.

Assume $j\ge T_0m+1$ and that the $T_0m$ preceding positions
contain at most $\delta_1m$ prescribed letters. Require that
for every $a\le|u|\le b'$ at least $\rho m$ of the first
$n'$ phases $u\widehat h_j M_{j,t}$, $0\le t<n'$, have distance
greater than $\eta$ from the integer lattice. Here $M_{j,t}$
is the product of the next $t$ symbols from position $j$;
$\rho,\eta>0$ may be small and depend on $X$.

Given any past before these $T_0m$ positions, the probability
of failure is $O_X(e^{-3\gamma Km/4})$. To verify this, condition
further on the $n'$ letters of $Q$. Follow nearest integers to
each phase through the endpoint. With $(1+B)\eta<1$, consecutive
integers satisfy the exact matrix recursion except at most
$2\rho m+1$ times; on all exceptions the correction belongs to a
fixed finite set by bounded rounding errors. The initial integer
has bounded norm. A binomial count therefore gives at most
$C_X' e^{\gamma Km/2}$ possible final integers on failure, taking
$\rho$ sufficiently small. For each such integer $z$, the unit
rows $x$ satisfying
\[
        \|u x Q-z\|\le 1+\sqrt d/2
           \quad\text{for some } a\le|u|\le b'
\]
have spherical volume $O_X(1/\sigma_2(Q))$, by the two-axis
slab estimate \eqref{slab} on $E$. If the test fails for the image of even one nonnegative incoming
row on $E$ under the preceding $T_0m$ symbols, then, by positive
contraction, the normalized height projection of their entire reverse
suspension cylinder lies in the union of these slabs. Indeed, round
in $\mathbb Z^d$ and project the endpoint to $E$ if necessary; the
final change is at most
$C b'e^{-a_0KT_0m}\sigma_1(Q)=o(1)$. Thus bounded density of the projected ambient reverse volume
(Section~\ref{sec:absolute}), disjointness of the reverse cylinders, \eqref{eq:glue-vol} and \eqref{eq:glue-sv}
bound the cost: the exceptional volume is $O_X(e^{-5\gamma Km/2})$,
so after taking its square root and paying the two penalties
the probability is $O_X(e^{-3\gamma Km/4})$. We use this
smaller exponential rate throughout.
\textit{Remaining windows.}
For all sufficiently sparse windows use Lemma~\ref{iid}.
Its proof uses only the free law and a finite bound on norms and
inverse norms of arbitrary prescribed symbols. Thus it gives
exponentially small failure probabilities for (I) at the root
and the fixed-annulus unit-row test at every sufficiently late
start, provided the prescribed count is at most $cn$, with
$c>0$ chosen for the present alphabet. Also apply the sparse
reverse-height test in Proposition~\ref{rowind} on windows with
at most $c'n$ prescribed symbols and integral tests outside $K_0$.
Take $C_Xc'<a_0 K/16$. The reverse volume is
$O(n^d e^{-a_0Kn/2})$, by bounded density of the projected reverse
law. Thus \eqref{eq:glue-vol} gives exponential decay here as well.
Choose $\delta>0$ arbitrarily small with
\[
 2\delta<\min(c,c',c^2\zeta),\qquad
 \delta(T_0+2)<\min(1/2,\delta_1-\zeta_0).
\]

For completeness, if a window of length $n$ is not sparse, one
run supplies overlap $m\ge cn/2$. If $p>\zeta m$, the first
$p$ sites are sparse since $\delta n<cp$. If $h\ge\zeta_0m$,
the actual incoming unit row is within
$O_X(e^{-a_0K(h-1)})$ of that on the grouped target or the
constant periodic history, respectively, by contraction through
the $h$ common letters. During the first $\lfloor\omega m\rfloor$
steps the phase discrepancy is $o(1)$ for sufficiently small
fixed $\omega>0$, since $\omega\log B<a_0K\zeta_0/2$ can be
imposed. The periodic case has superlogarithmic counts by
Lemma~\ref{lac}. The target case inherits them from (U):
normalizing a height row merely enlarges the compact annulus,
and an ungrouped violation forces a violation at the preceding
group start with a smaller fixed threshold, since the prefix
matrices inside each group are integral and bounded for fixed
$X,K$. At most $K$ violations are charged to one group.
Finally if $p\le\zeta m$ and $h<\zeta_0m$, prefix sparsity at
$j+p+m$ implies $j\ge T_0m+1$ for large $m$. In the enlarged
window of $T_0m+p+m$ sites the deleted run must be this one,
so the prescribed count in the preceding context is at most
$h+\delta(T_0+2)m<\delta_1m$. The entering-window test applies.
This proves the unit-row annulus assertion in all cases and hence
(W), and gives (U) on all limiting histories by the bounded shift
to unit scale of Section~6.3.

Keep the labels distinguishing free sites, ordinary prescribed runs
and target runs in taking two-sided limits. For each endpoint,
arbitrarily long suffixes with at most $c'n$ prescribed letters
give independence on $V$ by the reverse-height test on each
fixed integral vector. Otherwise a single prescribed run extends
indefinitely to the left: for all large $n$ the dominant run
contains more than $(c'-\delta)n>\delta(n+1)$ sites, so cannot
change on extending the suffix by one. Its left tail is periodic
or comes from a limit of shifts of the grouped target. The height
row at a site in the tail is determined by the past, hence
independent on $V$ by irreducibility or by the target
hypothesis. The same holds after a finite unimodular suffix.

\textit{Dimension and application.}
All failure tests use finite prefixes. Charge each entering-window
test at $j-T_0m$, with length $T_0m+n'$; this includes all random
letters used by the test. Possible triples $(m,h,p)$ at fixed
charged length number only polynomially many; the prescribed
schedule is deterministic. All conditional costs at each start
and length $l$ therefore sum to $O_X(e^{-c_X' l})$ for some
$c_X'>0$. As in Section~6.4, impose only tests with total
length above a sufficiently large common cutoff. The same tree
capacity construction yields a probability on a compact set of
survivors with cylinder mass at most $e^{\xi n}\mathbb P[M]$ at
depth $n$, for any sufficiently small $\xi>0$. By
Proposition~\ref{pr:robust}, letting first $\xi$ and then $\delta$
tend to zero gives the asserted dimension lower bounds. These are
suprema over constructions, not a demand for a single limiting law.
In the stationary marker argument of Section~11, there is no
need for a common marker choice over different limit histories:
on the particular limiting past being examined take arbitrarily
long runs of one of the two powers, passing to a subsequence.
Both $P^K$ and $P^{sK}$ have the same required irreducibility
and real simple hyperbolic eigenvalue properties. Their purely
periodic histories, whenever selected this way, belong to the
two-sided limit family by centering on these runs. Thus all
the inputs for the alignment formula are present.
\end{proof}

\subsection{No extra loss for the complementary level}
\begin{proof}[Proof of Theorem~\ref{thm:exact}]
First fix the auxiliary alphabet in Lemma~\ref{wings} as in
Section~\ref{junction}. For each sufficiently large $N$ the
admissible levels include $[a/N,b/N]$ with $0<a<b$ independent of
$N$. These intervals overlap eventually. Fix a sufficiently small
$\alpha>0$ and take $N$ with $z=N\alpha\in[a,b]$. The selected
history has maximal alignment $1-\alpha$ by
Theorem~\ref{top} and \eqref{target}. Its left products satisfy
\eqref{eq:glue-growth} by Lemma~\ref{cone}, with a rate independent
of $\alpha$. No uniform bound on the special symbol is needed.

Now take $p<p(\alpha)$ close to the zero in
Theorem~\ref{thm:transfer}. Since $p(\alpha)\to d$, we meet the
uniform closeness requirement of Proposition~\ref{prop:glue-target}.
As in the proof of \eqref{pr:identity}, take a finite family of
safe $KR_*$-words of weight sum greater than one, adjoining the
period and padded generators before normalization. Each individual
split letter used in the padding, period and ordinary target alphabet
is safe for small $\alpha$: this is a fixed finite list whereas a
hit requires size $\gg1/\alpha$. The free words are safe as blocks.
Consequently every entirely ordinary limiting history is tiled by safe
words, with no comparison having alignment greater than $1-\alpha$
by Lemma~\ref{pr:localize}. Every other limit is a shift of the
special history. Thus the lower mixing bound is $\alpha$.

To see why the same construction gives one common rigidity sequence
even with several zeros, we refine Lemma~\ref{hitclock}.
Along occurrences converging to the target, let $v$ be an integral representative of its maximizing comparison, at a fixed split. Expand grouped symbols into individual split returns as in the proof of \eqref{pr:identity}. If $n_j$ are the corresponding individual split indices and $h^{\rm old}_{n_j}$ the integer rows, take
\[
 q_j=h^{\rm old}_{n_j}v.
\]
These tend to positive infinity by convergence of normalized rows and positivity of the limiting vertical time.

Measure the earlier depth $l$ in individual split returns. We may take $l$ along the cofinal sequence of grouped boundaries in the target past: for each such fixed depth, convergence of the marked grouped histories gives eventual agreement of all the expanded symbols up to that depth. Let $M_l$ be the product forward from that depth to the reference split. All aligned counts $c$ there satisfy $c-M_l v\in K_0\cap\mathbb Z^d$, by independence on $V$. Hence \emph{exactly}
\[
                  h^{\rm old}_{n_j-l} c=q_j
\]
once that finite word stabilizes. There are finitely many relevant counts at this depth by the positive roof lower bound. The same-label itineraries have converging areas by the finite tower convergence of Section~\ref{sharpfinish} (one transfers the floor counts, not an approximate equality of real times). Thus along this one sequence every graph limit has diagonal mass at least the alignment at depth $l$, since the paired points sit in a common shrinking tower level. Let $l\to\infty$ to obtain mass at least $1-\alpha$. The mixing bound already gives domination of $\alpha\mu\otimes\mu$; this is nonatomic on the diagonal. The remaining marginal is $(1-\alpha)\mu$, so the graph limit is $(1-\alpha)\Delta_\mu+\alpha\mu\otimes\mu$. This gives the required simultaneous partial rigidity, with no adjustment of the sequence depending on the measurable set.

Write $D_{\mathcal R}$ for the analogous dimension with both
requirements in the class. Taking the supremum of the dimension
bounds and then $p\uparrow p(\alpha)$ proves
$D_{\mathcal R}(\alpha)\ge P_{\mathcal R}(\alpha)$. The other inequality
is inclusion. There are finitely many classes at fixed $d$; reducible
and genus-one orders cannot contribute. This proves the theorem.
\end{proof}

\clearpage
\part{The leading constant}\label{part:geometry}
Here $k$ again denotes the number of intervals. We first prove
a geometric restriction in the candidate components listed in the
introduction. We then show why no other component can minimize the
loss, and compute the resulting flux.

\section{Localization without a bound on the product of the two times}
\label{up:local}

In this section $X$ is one of the components singled out in
Proposition~\ref{cp:components}. Its complex dimension is $k$. Thus the surface has
one zero, two zeros of positive odd orders, or two zeros of equal positive
even order exchanged by the hyperelliptic involution in the hyperelliptic
component. There are no regular marks on the original surface. The
hypotheses on the component will matter at two points: exclusion of
parallel cylinders and the topology of a horizontal passage through a
small part of the surface.

Write $V_t,H_s$ for the vertical and horizontal motions. Distances
between maps in this section are areas of disagreement, denoted by $d$.
The difficulty is that $s$ need not be bounded, even after a change
of scale fixing $t$ in a compact interval. In particular a count of short
periods alone would not suffice.

\begin{proposition}[Restriction to the slit region]\label{up:restriction}
Fix $\xi>0$ and $p_*>0$. At a split return of mean roof $\chi$, consider
a comparison of defect at most $u$ for which the transported vertical
time decreases through $[\,\sqrt u,2\sqrt u\,]$ during this return.
Except on a set of return probability
$O_X(\xi u^{k-1}\log(1/u))$, there is an instant in this interval
with the following description in area-one coordinates.
A torus of area $1-E$ is attached by a slit $(x,y)$, $y>0$, to a
residual surface of area $E$ along a marked saddle connection.
A primitive torus period $(a_0,b_0)$ satisfies
\begin{equation}\label{up:diamond}
 E+|x|b_0+y|a_0|\le(1+\xi)u,\qquad
 c_*u\le |a_0|b_0\le p_*,\qquad b_0\asymp\sqrt u .
\end{equation}
Here $c_*>0$ and the comparison constants may depend on the auxiliary
choices, including $\xi,p_*$, but not on $u$. The exceptions are
estimated for all sufficiently small $u$ with these choices fixed.
\end{proposition}

First consider one test instant, dividing both lengths by $\sqrt u$.
Write $N=1/u$ for the new area, and $m$ for unnormalized area.
The only information needed at this instant is that
\begin{equation}\label{up:test}
  1\le t\le2,\qquad d(V_t,H_s)\le1
                  \quad\text{for some }s\in\mathbb R .
\end{equation}
We integrate in period Lebesgue measure with area fixed by a delta
constraint at $N$; call this \emph{scaled volume}. The conversion to
area-one probability is multiplication by $2N^{-(k-1)}/V_X$, by
homogeneity. We shall discard scaled volume at most $\xi\log N$,
subdividing this allowance among finitely many estimates. Our goal
in the scaled variables, using the same letters for the resulting
periods and residual area, is
\begin{equation}\label{up:scaled}
 E+|x|b_0+y|a_0|\le1+\xi,\qquad
 c_*\le|a_0|b_0\le p_*N,\qquad b_0\asymp1 .
\end{equation}

We work on the conull set where the two scalar projections are
injective on the integral relative period lattice and independent
integral relative classes have nonparallel periods. These are countably
many nonvanishing linear or determinant conditions in period coordinates.
In particular a loop with zero holonomy has zero absolute homology
class. There are no horizontal or vertical saddle connections; we
use the usual minimality criterion for directional flow, including
infinite separatrices (see e.g.\ \cite{upDU}). We ignore trajectories
through singularities. The genericity here is for a volume calculation
only, not an assumption on the exchanges in the dimension theorem.

\subsection{Cutting the surface at the observation scale}

A consequence of \eqref{up:test}, by telescoping and the horizontal
group law, is
\begin{equation}\label{up:comm}
 d(V_{\ell t}H_b,H_bV_{\ell t})\le 2\ell
       \quad(\ell\in\mathbb N,\ b\in\mathbb R).
\end{equation}
Construct a graph of saddle connections with disjoint interiors,
including the zeros as vertices. Start at length bound $K=1$; if possible
add a saddle of length at most $RK$ disjoint in its interior from
the preceding ones, and replace $K$ by $RK$. The factor $R$ can be
chosen anew, sufficiently large in terms of $K$ and the stratum, at
each stage. The saddle triangulation bound is $3(k-1)$ edges, so there
are only finitely many possible scales. At the terminal stage the edges
have length $\le K$ and there is no further disjoint saddle of length
$\le RK$. All subsequent constants involving $K$ can be fixed before
choosing the gap factor at this stage.

We give the collar argument in some detail. In a component cut along
the graph, an angle of a nondisk at the boundary cannot be less than
$\pi$. Indeed tighten the two adjacent edges relative to their endpoints
and their homotopy class in the completed cut surface. The two-edge path
shortens strictly. A boundary lift of a nondisk is a line topologically,
so the shortened path cannot stay on that line. Breaking it at vertices
would produce a new interior saddle of length at most $2K$. Here and
below a shortest path cannot leave a straight boundary transversely at
an unmarked interior point of an edge. A disk, once isolated vertices
are excluded, must be a triangle. Otherwise, among its at least three
strictly convex corners choose endpoints with a strictly convex corner
in the interior of both boundary routes. For four or more convex corners
take alternating ones among four; for just three take a nonconvex corner
and the middle convex corner counted from it. A shortest path again
gives a new saddle, since its length is bounded by the perimeter and
neither boundary route is shortest.

An isolated zero has an embedded cone neighborhood of radius $RK/10$.
In the universal cover any shorter approach to another lifted zero,
including another lift of itself, within $RK/2$ would produce an
insertible saddle: stop at the first graph contact if necessary,
continue along its edge to a vertex and tighten in the cut component.
The initial vertex is isolated and distinct from the lifted terminal
vertex, so there must be an interior segment. This separation and
uniqueness of geodesics give the asserted embedded cone.
For each nondisk boundary make the outward normal collar of half-strips
along the edges and wedges at corners, each wedge of angle the excess of
the sector over $\pi$. These collars likewise embed and are disjoint to
distance $RK/10$. Indeed the intrinsic universal cover of the cut
component is CAT(0) by the link criterion and Cartan--Hadamard
\cite{upBH}: the boundary links are intervals and interior cone
angles are at least $2\pi$. Boundary lifts are geodesic lines.
Normal segments have their specified closest foot by the angle
criterion for projection, and two rays from the same line cannot meet.
Different boundary lifts have separation at least $RK-2K$: otherwise
extend a shorter path to boundary vertices along edges and tighten
between the lifted vertices to find an interior saddle. The same
argument excludes premature termination at an isolated mark. Quotient
by the stabilizer of each boundary lift.

The sum of the wedge angles on a boundary is $2\pi j$ for an integer
$j\ge0$ by translation holonomy. For an isolated cone take $2\pi j$
to be the full cone angle. We claim that $j>0$ forces $j=1$ and zero
boundary holonomy. Choose $T=\ell t$ with $\ell$ fixed so large that
$T$ dominates the entire boundary length, $T^2/100>2\ell$, and take
$RK$ much larger still. In a development about a boundary vertex put a
square of starts of side $T/10$ centered at $(-T/2,-T/2)$. Horizontal
and vertical steps of length $T$ in opposite orders travel around
the boundary on opposite sides. In the lifted collar a point is
$p+a(\cos\theta,\sin\theta)$, where $p$ is the foot, $a$ its distance
and $\theta$ the unwrapped normal angle. Over three circuits $p$ varies
by $O_k(K)$. The center of the starting square lifts by varying the
normal through its direction, strips filling the jumps of the foot.
Continuation across the square and along both routes stays at
$T/4<a<2T$ and within $O_k(K/T)$ of the corresponding continuous polar
angles; in particular the three circuits suffice. The square projects
injectively since normal angles of deck translates differ by multiples
of $2\pi j$. The two final angles differ by $2\pi+O_k(K/T)$, so equality
in the quotient requires $j=1$ and exactly one circuit. The developed
endpoints coincide, forcing the translation of that circuit to vanish.
Otherwise the entire square contradicts \eqref{up:comm}. This also
excludes all isolated vertices, since each genuine zero has $j\ge2$.

A zero-excess circuit bounds a wide cylinder. Its bank is one saddle:
the parallel classes are proportional and their sum is a primitive
waist (a simple closed curve with nonzero period); proportional open
classes could not sum to a nonzero absolute class. The opposite bank
of the maximal cylinder has the same property and length. No short
edge can enter the cylinder and return through the same bank or cross
its wide interior. Thus the opposite bank is already in the graph by
the gap, and the component is the annulus. Distinct cylinders cannot
be parallel by Proposition~\ref{cp:components}.

A positive-excess circuit develops into a convex polygon, possibly
degenerate: the turns are monotone of total $2\pi$, and any turn at
least $\pi$ places the edge directions in a closed semicircle, forcing
collinearity by closure. Consecutive sides pointing the same way are
impossible. Two open parallel sides would have the same ordered
endpoints, and an open side cannot be parallel to a closed one.
Two distinct consecutive parallel loops with that orientation are
primitive and homologous. Cutting just these loops gives two regions:
the relation on the two edges is their difference, generated by the
boundaries of the cut components with only their total dependence,
by relative homology. Each region therefore sees opposite orientations
on the two loops, not the same orientation at a consecutive flat
corner. Thus a degenerate polygon is a slit. Its two banks are
distinct: reversing along the identical ray at a slit corner would
require the entire cone at the mark, of angle greater than $2\pi$.

Fill the polygons or identify the two banks of each slit. The closed
component is flat without singularities, hence a torus.
Each such torus has just one cap. To see this, a simple loop missing
the zeros with zero vertical period and total turn $+2\pi$ separates
by genericity, and its left side of genus $g'$ satisfies
\begin{equation}\label{up:turn}
                \sum_{\text{zeros on the left}} \operatorname{ord}=2g'
\end{equation}
by Gauss--Bonnet. Take disjoint counterclockwise push-offs of the
caps into the torus. Their left regions are disjoint: the connected
truncated torus reaches each other curve on the right. Each left
region contains the labels of its own cap vertices. Two caps would
thus require one zero each, impossible for odd orders by
\eqref{up:turn}.

In the remaining two-zero case the hyperelliptic involution exchanges
the marks and acts by minus the identity on absolute homology. It
cannot exchange disjoint positive-genus regions: a pair of curves
intersecting once would have intersection zero on replacing one by its
image. It permutes the open nondisks, since a saddle of length $\le K$
cannot penetrate a nondisk through its wide collar (a straight segment
in the exterior of a convex polygon cannot reenter the same polygon).
Apply this also to the inverse, noting that each nondisk contains a
loop of nonzero period so cannot map into a disk. Each torus is therefore
preserved individually, and the half-turn extends across the filling.
Two caps would have to be exchanged, as would their positive-genus
left regions, a contradiction. The single cap is centrally symmetric
in this case. In all cases the filled torus has systole at least a
fixed fraction of $RK$ by the embedded neighborhood of its sole cap.

\subsection{Removing a slit and the period Jacobian}\label{up:surgery}

A slit torus gives the claimed surgery, including when both endpoints
are the same zero. Orient both banks by the same vector. Their relative
classes coincide and are nonzero, so cutting these two edges leaves
exactly two regions by the boundary-relation count above. One is the
slit torus. Rejoin the two remaining banks by matching their affine
parameters. The connected residual surface has a distinguished saddle.
For open banks each endpoint loses one sector of $2\pi$, reducing its
order by one. For closed banks at a single zero the two torus sectors
lie between the outgoing rays and between the incoming rays. The other
two sectors are positive, each between an incoming and an outgoing ray;
rejoining merges them at one mark, reducing its order by two. This
requires initial order at least two. In both cases keep all resulting
ordinary marks. The residual genus drops by one and its marked period
rank is $k-2$.

The absolute Jacobian in integral period coordinates is one. Map the
glued surface onto the residual surface by identifying the exterior
banks and mapping the cut torus into the saddle. Extend the parameter
on its two banks continuously into the cut torus by interpolation in
a collar to a constant, then compose with the saddle parametrization.
For closed banks the two endpoint values represent the same marked
point after composition. A residual relative cycle lifts without
changing its period: at each transverse crossing of the saddle detour
along one bank to parameter zero and back on the other. The detour
projects to a retracing. This gives integral surjectivity on relative
homology. The rank-two kernel contains two torus generators off the
slit intersecting once. They span a primitive direct summand by
intersection against this pair in the punctured surface, hence the
whole kernel. Their periods together with the lifted residual periods
give the asserted coordinates. Gluing opposite banks by translation
recovers the marked presentation. This computation is separate from
the orientation and multiplicity factors in counting presentations.

\subsection{A common approximation time for all tori}

Enlarge constants depending on the terminal graph bound so that all
caps lie in boxes $(-K_1,K_1)^2$ in the filled tori. Let $h$ be the
vertical span of one such cap; it is positive by genericity.

\begin{lemma}\label{up:sync}
Take $T=\ell t>h$ where $\ell$ is fixed. There is a nonzero lattice
vector $p$ of the torus such that
\[
     |p_x|\le C/h,\qquad
       \min\{|p_y|,|p_y-T|\}\le h .
\]
Here $C$ depends only on $K_1$ and $\ell$. In particular one can use
the \emph{same} $T$ on all tori.
\end{lemma}
\begin{proof}
First, there is no regular horizontal passage from the left cap face
to the right face at the same developed height, with no intervening
visit to the open torus. Include an immediate identification of faces
as a possible passage. Extend the two ends of a putative passage to
$(-3K_1,y)$ and $(3K_1,y)$ in the torus collar and close across the
top of the box of radius $3K_1$ in maximum norm. A regular passage
persists in a neighborhood of its ordinate by transversality, so
avoid vertex heights. This is a simple curve, by absence of horizontal
periodicity and by the first-passage requirement. Its vertical period
vanishes and the four corners give total turn $2\pi$. In the collar
the cap vertices above the line are on its left, and those below on
its right. Indeed the intervening collar cut at the two end segments
joins those two sets to the top and bottom, respectively. Both sets
are nonempty. A shared label is impossible by separation, and one
odd-order zero on each side is impossible by \eqref{up:turn}.
In the hyperelliptic case center the cap at the origin and take $y>0$
by perturbation or inversion and reversal. The image under inversion
gives a disjoint lower closure: the regular first passages at the two
levels cannot meet, since contact would force identity up to reversal
between the same two boundary hits. The left regions are disjoint
too: a vertical segment joining the two horizontal ends to the left of
the cap approaches both curves from the right. They would be exchanged
positive-genus regions by \eqref{up:turn}, which was excluded above.

Suppose the lattice conclusion fails and put $b=J/h$, with $J$ large
after $K_1,\ell$ and $C$ much larger than $J$. Start at abscissae
between $-2b/3$ and $-b/3$ relative to the left edge, with ordinates
in the cap span. The failure of the first lattice alternative gives
injectivity of this strip and separately of all its translates, not
necessarily of the whole rectangle of height $T+h$. Discard the
initial vertical and backward terminal vertical tracks hitting a cap;
sweeping the cap sides in the filled torus costs $O(K_1T)$ by those
injective parametrizations. For the route going up first, the shifted
horizontal leg misses the cap by the second lattice exclusion and
$T>h$. A commuting start exists by \eqref{up:comm} since $J/3$ exceeds
these losses plus $2\ell$. The other route must therefore connect the
two displayed cap faces at the original ordinate: the first exclusion
ensures they are the first contacts from each end and precludes an
intervening complete torus visit. A straight segment cannot return to
the same convex lift from outside. This contradicts the passage
obstruction.
\end{proof}

Choose $\ell>2K_1$ for all the tori. Write each resulting $p$ as
$\pm n q$, $n\ge1$, with $q=(X_1,Y_1)$ primitive, $Y_1>0$. Then
$Y_1$ and $|X_1|h$ are bounded. The oscillation on the cap of
$Y_1x-X_1y$ is bounded as well. Take the gap factor $R$ so large that
the torus area exceeds twice this last bound plus two; this is possible
by the systole bound. The lines in direction $q$ avoiding the cap
then give a cylinder of area the lattice covolume minus this oscillation.
It has one mark on either bank, since a supporting edge parallel to
$q$ would violate genericity (graph and torus periods are independent,
as is also seen from the coordinates below). The complementary strip
in the filled torus containing the cap will be called the cap strip.

\subsection{Two estimates for a uniform twist}\label{up:rotation}

We interrupt the geometric argument to estimate exceptional twists.
For any exchange $R_0$ of the unit circle with boundedly many pieces
let $F_\theta=R_0 r_\theta$, with $r_\theta$ a uniform rotation. For a
fixed union $I$ of boundedly many intervals of total length $f>0$ let
$\tau$ be first positive return to $I$. The constants below depend on
the two complexity bounds, but not on the lengths or the exchange.

\begin{lemma}\label{up:twist}
For every $\epsilon>0$ and $L\ge1$ one has
\begin{align}
 \Pr_\theta\{\text{some regular return to }I\text{ by }L\}
                 &\ll_\epsilon (Lf)^{1-\epsilon}
                   &&(Lf\le1),\label{up:first}\\
 \Pr_\theta\left\{\int_I\min(\tau,1/f)\,dx\le\delta\right\}
                 &\ll \delta^{1+\gamma}
                   &&(0<\delta<1),\label{up:trunc}
\end{align}
where $\gamma>0$. The second exponent is strictly larger than one.
\end{lemma}

\begin{proof}
Suspend $R_0$ in a single horizontal cylinder of circumference and
height one, gluing the top to the bottom by the exchange. Mark seam
vertices, endpoints and centers of the test intervals, retaining regular
marks. Shear by $(x,y)\mapsto(x-\theta y,y)$, then apply
$\operatorname{diag}(B,B^{-1})$, $B\ge1$. Vertical return to the
seam realizes $F_\theta$. The marked geometry is periodic in $\theta$
of period one. All nonhorizontal saddles have undeformed absolute
vertical displacement an integer at least one.

We need a version of the short-complex argument for nondivergence
(cf.\ Minsky--Weiss \cite[\S6]{upMW}). Ordinary systoles cannot be used:
arbitrarily short horizontal saddles may persist under all the twists.
Bound the size of any interior-disjoint family by $M$ from topology.
Write $\alpha_j$ for the minimum possible longest edge in maximum norm
among $j$-edge families containing at least one nonhorizontal edge,
with value infinity for an empty choice. Put $\alpha_{M+1}=\infty$.
We claim that for $1<s<2$,
\begin{equation}\label{up:moment}
         \sup_{B\ge1}\int_0^1\alpha_1(B,\theta)^{-s}\,d\theta
                       \ll_s1 .
\end{equation}

We first record an isolation fact. Suppose such a family has longest
norm $d<\rho$ for a small constant $\rho$, and no new disjoint saddle
has norm below $U>10d$. Cut along the family. The disks have total
area $O_M(\rho^2)$: each perimeter is $O_M(\rho)$ and on a disk the
translation forms have primitives even across zeros, so the boundary
integral of $x\,dy$ gives this bound. Some nonhorizontal edge $\delta_0$
is incident to a nondisk; otherwise the union of edges and closed
disks has boundary on the horizontal seam, yet meets the connected
open cylinder and does not have full area. All nondisk corners have
angle at least $\pi$ by the two-edge shortening argument. An edge
crossing $\delta_0$ has norm at least $U/3$. Indeed follow it through
the nondisk to the first boundary contact or its endpoint. In the
universal cover this joins different boundary lines or ends at an
interior mark, by geodesic uniqueness. Append pieces to nearest
boundary vertices and tighten. If its norm were less than $U/3$
the length would be below $\sqrt2 U/3+\sqrt2 d<U$, giving an
interior saddle. This proves the fact also with regular marks.

Take a step to $(LB,\theta+h/B^2)$, $L\ge2$, $h$ uniform on $[-1,1]$.
The vector change is $(x,y)\mapsto (L(x-hy),y/L)$. Norms change
by factors in $[(2L)^{-1},2L]$, and for a fixed edge of norm $d$,
\[
       \mathbb E_h (d')^{-s}\le C_s L^{s-2} d^{-s}.
\]
For $|y|<d/2$ use $|x-hy|\ge d/2$; otherwise integrate the inverse
$s$th power of $\max(L|h-x/y|,1/L)$ over the real line after factoring
out $|y|$. We deduce
\[
 \mathbb E_h(\alpha_j')^{-s}
 \le C_s L^{s-2}\alpha_1^{-s}
            +C_{L,M,s}(1+\alpha_{j+1}^{-s}).
\]
Indeed elementary distortion suffices if $\alpha_j\ge\rho$ or
$\alpha_{j+1}\le100L^2\alpha_j$. Otherwise take a minimizing family
before the step and use the isolation fact with $U=20L^2\alpha_j$.
Every minimizing family after the step has old norms at most
$4L^2\alpha_j$, so cannot cross $\delta_0$. It must include that edge
or we could adjoin it and violate the gap at index $j+1$. Now use
the fixed-edge estimate and $d_{\delta_0}\ge\alpha_1$.

Let $A_j$ be the supremum of the integrals of $\alpha_j^{-s}$ on
$1\le B\le B_0$. They are finite by $\alpha_1\ge1/B$. Periodicity in
$\theta$ and the trivial bound for $B<L$ yield
\[
 A_j\le C_s L^{s-2} A_1+C'_{L,M,s}(1+A_{j+1}).
\]
Use a separate $L_j$ for each inequality. Choose them successively so
the coefficient of $A_1$ times all preceding second coefficients is at
most $1/(2M)$. Substitution gives $A_1\le A_1/2+O_{M,s}(1)$, proving
\eqref{up:moment} independently of $B_0$.

A return in \eqref{up:first} gives, at $B=\sqrt{L/f}$, a path
between marked centers of length at most $2\sqrt{Lf}$ by adding two
horizontal seam segments. It has nonzero vertical displacement.
Straighten it in its relative homotopy class; some member of the
resulting saddle chain is nonhorizontal. Apply \eqref{up:moment}
with $s$ close to two to obtain \eqref{up:first}.

For \eqref{up:trunc} use the sheared geometry at $B=1$. For almost
all twists no vertical connection exists, since each nonhorizontal
class has at most one vertical shear parameter modulo a fixed lift.
Cut the return towers at all backward singular prongs and tracks
from marked points. There are at most a bounded number $D$ of towers,
with widths $w_i$ and integer heights $n_i$: each backward prong
cuts the base at most once before its first hit. They fill the
surface by minimality. Each tower side contains a mark, possibly
at a base or roof endpoint, and no two marks, by absence of vertical
connections. The cutting uses actual marked tracks only.

Put $\beta=1/(4D+4)$. If the integral is at most $\delta$, towers
of height at least $1/f$ have total width at most $\delta f$.
The largest width is at least $f/D$. Choose a gap so that a nonempty
collection of wide towers have widths at least $W\ge\delta^{1/2}f$
and the other widths are at most $\delta^\beta W$. Such a gap exists
for small $\delta$ by following the at most $D$ successive ratios
downward, allowing the last gap to zero. Wide towers have total area
at most $\delta$ and heights at most $\delta/W$.

There must be a nonhorizontal saddle whose absolute components are at
most
\begin{equation}\label{up:small}
                  C_D\delta^\beta W,\qquad C_D\delta/W .
\end{equation}
Otherwise no path between marks of nonzero net vertical displacement
can have total horizontal and vertical variations bounded by
$D\delta^\beta W$ and $2\delta/W$, respectively: scale the two bounds
to equality and straighten, choosing $C_D$ sufficiently large.

Consider a wide tower's right side, with its mark at integral height
$l$. Below the mark use the order of base intervals, above it the
order of their return images traced back from the roof. If $l>0$,
look to the right across the gap of narrow bases up to the next wide
base or the end of the component of $I$. Its length is at most
$D\delta^\beta W$. Both bounding tracks have to reach their marks
at the same positive height: joining the marks by the two tracks and
the short gap would otherwise give the forbidden path. A component
endpoint has height zero, so there is a next wide interval. No interior
point of the gap can meet a mark sooner by the same test. Hence the
gap develops horizontally up to just below height $l$. The reversed
argument in the roof order applies to the side above $l$, including
zero gaps. At the half-integer levels, all on the same horizontal
circle of the original cylinder, each right endpoint of a wide
interval therefore has another wide interval within $D\delta^\beta W$
on its right. The disjoint intervals each have width at least $W$,
and their total length is the wide area at most $\delta$. Counting
the gaps gives circumference at most $(1+D\delta^\beta)\delta$,
a contradiction. This proves \eqref{up:small}.

There are $O(1+\log(1/\delta))$ dyadic choices for $W$ between
$\delta^{1/2}f$ and $f$. At each, apply \eqref{up:moment} with the
scale equalizing the two bounds in \eqref{up:small}; it is at least
one whenever the saddle is possible, by the integral vertical
displacement and small horizontal bound. The probability is
$O_s(\delta^{(1+\beta)s/2})$ per choice. Choose $s$ sufficiently
close to two and absorb the logarithm, obtaining
\eqref{up:trunc} with $0<\gamma<1/4$.
\end{proof}

\subsection{Horizontal passages through several cylinders}

Select $a\ge2$ cylinders among the short annuli and the cylinders
in the capped tori just constructed. They are disjoint and their
waists are pairwise nonparallel. Each capped torus meets no other
selected cylinder. Write
\[
 q_i=(X_i,Y_i),\quad 0<Y_i\le K_2,\qquad
 A_i=\text{cylinder area},\qquad L_i=A_i/Y_i.
\]
Here $K_2$ is fixed after the box estimate. The time to traverse
the cylinder horizontally is $L_i$. For ordinary annuli $|X_i|$
is bounded; for tori only $|X_i|h_i$ is bounded, $h_i$ being the
cap height. All constants in this subsection are uniform subject
to these bounds. A twist means the relative translation of the banks
by a fraction of the waist, uniform modulo one. On a torus change
the lattice companion by this fraction of $q_i$: in the strip cover
modulo $q_i$ the cap sits in its fixed cap strip and the intervening
cylinder alone is twisted. Distinct translates of the cap by powers of
the companion have disjoint transverse ranges; intersections with its
own $q_i$-translates are unaffected. Thus this is an unrestricted
twist even if the collar or the original comparison does not persist.

\begin{proposition}\label{up:charge}
Suppose $A_1\ge\cdots\ge A_a\ge1$. For fixed remaining data and
independent uniform twists, up to the conull restrictions on the
surfaces, the probability of existence of a comparison
\eqref{up:test} is
\begin{equation}\label{up:twists}
             \ll \frac{A_2^{-\sigma}}{A_2\cdots A_a}
                      \qquad\text{for some }\sigma>0 .
\end{equation}
\end{proposition}

We first describe the horizontal bands joining outgoing banks to
incoming banks, before any further selected traversal. Their directed
graph is strongly connected by minimality, and the widths $l_e$ are
measured in the vertical direction. The sum of incoming and the sum
of outgoing widths at $i$ both equal $Y_i$. The bands are independent
of the selected twists. With bank cuts at their marks, there are
exactly $k-1$ bands and the only rational linear relations on their
widths are the conservation relations. Indeed there are $k-1$
incoming horizontal prongs. Of these, $a$ run backwards inside the
cylinders; the rest followed backwards to the first outgoing bank
account for all possible interior cuts. This gives at most $k-1$
bands including one initial interval at each bank. Conversely, their
widths and one transversal ordinate per cylinder generate the relative
vertical periods over $\mathbb Q$. To see this, take origins at the
bank marks. The bank endpoint coordinates are partial sums of widths;
in each exterior band the vertical coordinate is transported unchanged
up to differences of these sums. Marks along the critical horizontal
sides have the corresponding endpoint ordinates. Across the cylinders
one needs just the transversal ordinate and the waist ordinate, the
latter already a sum of widths. Subdivide any relative path at these
seams. The rank is $k$ by genericity, and the connected graph gives
$a-1$ independent conservation equations. This proves the count and
the assertion about relations. In particular each width of a band
from a label to itself is independent of all other widths.

For any retained set of labels let $w_i>0$ be the total outgoing
width from $i$ to other labels, also the total incoming width from
others. Let $n_i$ be the least number of traversals in a run at $i$
from arrival from a different label until departure to a different
label, allowing all intervening passages from $i$ to itself. Count
only regular runs. Define
\[
             Q_i=\min(1,n_iw_i/Y_i).
\]
These variables are independent conditional on the other data, and
\begin{equation}\label{up:quality}
                 \Pr\{Q_i<z\}\ll_\epsilon z^{1-\epsilon}
                 \qquad (0<z<1).
\end{equation}
Indeed complete the partial exchange from outgoing to incoming
points at $i$ by matching the outgoing gaps leading elsewhere in
order onto the gaps arriving from elsewhere. Traversal from entrance
to exit is an independent uniform rotation of the circle of length
$Y_i$. A run gives a return of the completed exchange to the incoming
gaps of total length $w_i$. Use \eqref{up:first} after normalization
with $L=zY_i/w_i$, the event being empty if $L<1$.

For $i\ne j$ let $f=f_{ij}$ be the width of changes from $i$ to $j$
on retaining just those two labels; thus the connector can traverse
any other cylinders but neither endpoint cylinder. By conservation
$f_{ij}=f_{ji}$, and $f\le\min(w_i,w_j)$. We prove
\begin{equation}\label{up:pair}
                 f\min\{A_i Q_i/w_i,A_j Q_j/w_j\}\ll1 .
\end{equation}
The $w$'s and $Q$'s here refer to the full retained set. The proof
also gives a stronger estimate when only two labels are retained.

\paragraph{Pairing the endpoints of long paths.}
Let $D$ bound the number of connector pieces, including after reducing
to two labels. Take a piece of width at least $f/D$, a sufficiently
large constant $J$, and $P=J/f$. If \eqref{up:pair} fails with
sufficiently large constant, then for $h=i,j$
\begin{equation}\label{up:smallratios}
        P/L_h\le\delta n_h,\qquad (P/L_h)w_h\le\delta Y_h,
                       \qquad A_h\ge J/\delta ,
\end{equation}
where $\delta>0$ may be made as small as needed. For each exit $z$
of the chosen piece and $0<p<P/4$, run backwards from $z$ counting
only horizontal time in $i$, and forwards from the opposite end
counting only time in $j$. The time to accumulate at either label
is $p$, with a modification specified below. The corresponding numbers
of complete visits are at most $4p/L_h$, hence less than $n_h$.
Consequently these runs meet no other retained label: otherwise
there would be a complete run at the corresponding endpoint label
shorter than its minimum. Each endpoint is separately an injective
area parametrization by $(z,p)$. Indeed the next change away from $i$
or the preceding change into $j$ identifies the connector, and the
time recovers $p$. On each itinerary the bank ordinate is a translate
of $z$ and elapsed cylinder time has absolute derivative one in $p$,
giving area Jacobian one.

Take an integer $A>10K_2+10$, fixed, and use vertical shifts $aAt$,
$0\le a\le D$. At both endpoints impose the equalities
$V_{aAt}=H_{aAs}$. By telescoping and the two area parametrizations
this costs $O(1)$ in the parameter domain. Thus each shifted start
reaches the shifted end in the original horizontal duration by the
horizontal group law. That duration may depend on $(z,p)$ and be
arbitrarily long. Applying \eqref{up:comm} at a variable time would
not justify this step.

We specify the additional restrictions. For a short annulus discard
points whose vertical track hits a bank or a middle core, at bounded
cost by the horizontal span. For a torus cylinder with
$A_h\ge C_* |X_h|$, where $C_*$ is sufficiently large after $D,A$,
replace $p$ by the point of cumulative length $p$ in the set
\[
       \bigcup_{n\ge0}(nL_h+L_h/8,\ nL_h+3L_h/8).
\]
This is increasing and piecewise of derivative one with complete
count at most $4p/L_h$. These points remain on the same side of the
core inside the cylinder, since the change of horizontal time
coordinate is at most $2DA |X_h|/Y_h<L_h/8$. For all remaining
torus endpoints, called long endpoints, take $p$ unchanged.
At both endpoints require the whole vertical track to avoid all cap
boundaries, and require each shifted torus endpoint to lie in its
cylinder. For the latter discard the cap strip, whose area is bounded.
For the former sweep the cap sides; their total horizontal variation
is twice the cap span, even for a slit. These losses are bounded.
If there is a long endpoint, also impose the comparison at both
endpoints for the shifts $\pm Mt$ with an integer $M>100C_*$
fixed before $J$. Extend the cap avoidance and the cylinder endpoint
requirements to these shifts, and sweep banks and cores for short
annuli as before. We do not use the depth margin for torus endpoints
at these extra shifts. All exceptions together cost $O(1)$ independent
of $J$ and the connector length. The parameter area is at least
$J/(4D)$, so a regular pair survives.

\paragraph{Counting traversals.}
The loop comparing a path and its shifted partner has zero holonomy
and hence zero absolute class. Intersect it with each of the two
middle cores. At an endpoint where the vertical segment does not
cross the core or leave the cylinder, the numbers of complete
traversals agree because the partial crossings agree. The other
vertical segment misses this core by the track requirements.

For a long endpoint omit the label and write $q=(X_1,Y_1)$,
$B$ for its cylinder area, $\widehat B=B+O(1)$ for the full torus
area. Take the coordinate $d=Y_1 x-X_1 y$ from the incoming bank,
so $0<d<B$ in the cylinder, and choose a companion $p_0$ of
transverse increment $\widehat B$. For a shift $\Delta$ write
\[
 d-X_1\Delta=d'+\nu\widehat B,\qquad 0<d'<B.
\]
The signed core count is
$\nu+\mathbf1_{d'>B/2}-\mathbf1_{d>B/2}$. The two partial horizontal
counts are given by $1-\mathbf1_{d>B/2}$ at an initial endpoint
and $\mathbf1_{d>B/2}$ at a final one, and likewise with $d'$.
Thus the change $m'-m$ in the complete horizontal count is $-\nu$
at an initial endpoint, $+\nu$ at a final one. This computation
requires no assumption on the intermediate itinerary. At one of the
two extra shifts the count is at most $m-M|X_1|/(3B)$, since
$\widehat B\le2B$ and $|X_1|/B>1/C_*$. Nonnegativity gives
\begin{equation}\label{up:long}
       1\le m\le P/L_h,\qquad |X_1|/B\ll P/L_h .
\end{equation}
The main shifts therefore have $O(P/L_h)$ complete visits at either
endpoint. With $\delta$ small in \eqref{up:smallratios}, all these
counts are less than $n_h$. Each partner must consist of passages
from $i$ to itself, a single reduced connector to $j$, then passages
from $j$ to itself. Indeed any return to $i$ after a change, or
departure from $j$ after an arrival, contains a full intervening run
at that label.

\paragraph{Comparing ordinates.}
Two main shifts use the same connector piece. Let $\Delta>10K_2$
be their vertical difference and $Z$ the difference of their connector
exit ordinates at $i$, equally their entrance difference at $j$.
Thus $|Z|\le Y_h$ for $h=i,j$. In either label
\begin{equation}\label{up:ordinate}
 Z=\Delta-m_hY_h+\sum_{e:h\to h} c_e\beta_e+E_h,\qquad
   m_h,c_e\in\mathbb Z,\quad \sum_e|c_e|\ll P/L_h,
\end{equation}
where $\beta_e$ is the displacement of a direct self-passage in
ordinary bank coordinates. If the endpoint is not long then $E_h=0$:
project to the first exit at $i$ or the last entry at $j$, and the
rotation contributions from complete traversals cancel by equality
of their numbers. Reading backwards at $j$ just reverses signs.

For a long endpoint the projected ordinate change modulo $Y_h$ is
$\Delta+\nu R_h$, where $R_h=-(p_0)_y\bmod Y_h$ is the rotation of
a full torus traversal. This follows by subtracting $\nu p_0$ in the
lift. If $\rho_h$ is the rotation through the cylinder, the change
in complete counts gives $-\nu\rho_h$ at either end, including the
reversal at $j$. The net extra term is therefore
$\nu(R_h-\rho_h)$ modulo $Y_h$. Here $\nu$ is the difference of
the two shift indices and $|\nu|\ll |X_h|/A_h$ by the long condition.
We claim this term has a representative
\begin{equation}\label{up:weighted}
 E_h=\sum_e b_e l_e,\qquad b_e\in\mathbb Z,\qquad
             \sum_e |b_e|l_e\le2|\nu|h_h\ll 1/A_h ,
\end{equation}
where $h_h$ denotes the vertical span of the corresponding cap.
Indeed $R_h-\rho_h$ is the virtual displacement across the cap strip,
given by the difference of the ordinates of the two supporting vertices
of the lifted cap, modulo $Y_h$. This does not assume any horizontal
line actually traverses the strip without hitting the cap. Join the
vertices along the boundary. The arc has vertical variation at most
twice the span, and lies outside all selected interiors. Cut it at
the critical horizontal sides of the exterior bands. Between contacts
with those sides a full transverse crossing contributes $\pm l_e$,
a return to the same side contributes zero. Along a bank use the
adjacent exterior partition. This is a finite subdivision by piecewise
straight arcs and the finitely many finite critical horizontal tracks.
Multiplication by $\nu$ gives \eqref{up:weighted}.

Each $\beta_e$ is a difference of two prefix sums of band widths at
$h$, involving no self-width at another label and at most $2w_h$
in absolute weighted non-self contributions. Subtract the two instances
of \eqref{up:ordinate}. Every coefficient on a self-width vanishes
by rational independence from the other widths. With no long endpoint,
if $h$ has a self-width its coefficient in $Y_h$ is one, so
$|m_h|\ll P/L_h$. Its equation then gives
$|Z-\Delta|\ll(P/L_h)w_h\le\delta Y_h$ up to a fixed factor,
impossible. If neither label has such a width, the equations give
$m_iY_i=m_jY_j$ with both integers positive, impossible for generic
nonparallel waists.

If an endpoint $h$ is long, \eqref{up:long} and
\eqref{up:smallratios} give $w_h\le\delta Y_h$, so one self-width
is $\gg Y_h$. Write $E$ for the sum of both weighted bounds in
\eqref{up:weighted}. The coefficient at this large width gives
$|m_h|\ll P/L_h+E/Y_h$. The entire remaining self-width contribution
at $h$ in its own equation is bounded by $E$, since the other
equation involves these widths only through its extra form. Thus
\[
       |Z-\Delta|\ll (P/L_h)w_h+E\ll\delta Y_h+O(1/J).
\]
This contradicts the size of $\Delta$ upon taking $\delta$ small
and $J$ large. This proves \eqref{up:pair} without assuming any
bound on the abscissae of the torus periods.

\subsection{The extra power from the last two labels}

\begin{proof}[Proof of Proposition~\ref{up:charge}]
Retain first just $i,j$, leaving everything else fixed; $w_i=w_j=f$.
We claim, for $b=\min(A_i,A_j)$ large,
\begin{equation}\label{up:last}
            \Pr\{\text{a comparison as in \eqref{up:test}}\}
                                  \ll b^{-1-\gamma'}
\end{equation}
for some $\gamma'>0$. For an exit $z$ changing from $i$ to $j$
let $n(z)$ count the complete traversals of $i$ from its last arrival
from $j$ to this departure. In the completed circle exchange above
this is distributed as the return time to the matching incoming
gaps, with Lebesgue measure on those gaps: the induced map preserves
the measure, and the matching identifies the last exits with the
incoming set.

With a sufficiently small fixed $\epsilon_0>0$, put
\[
          P=\epsilon_0\min(A_i,A_j Q_j)/f .
\]
We have the following consequence of a comparison:
\begin{equation}\label{up:duration}
                     \int\min(n(z)L_i,P)\,dz\ll1 .
\end{equation}
Indeed repeat the endpoint experiment over all such exits with
$0<p<\min(n(z)L_i,P)/20$, using the same modification of accumulated
time for deep endpoints. Complete visit counts at the two ends are
at most $4p/L_h$, strictly below $n(z)$ on the left and $n_j$ on
the right. Both parametrizations are still injective with unit area
Jacobian, by the next or last change. If \eqref{up:duration} fails
with a large constant, a common good pair survives the same bounded
costs for the main and extra shifts. The core count argument, including
\eqref{up:long}, gives $O(P/L_h)$ complete visits in each partner for
the main shifts. These counts at $j$ alone are less than $n_j$:
in fact $P/L_j\le\epsilon_0n_j$. With only two labels, any extra
changes include a complete run from $i$ through $j$ and back to $i$.
Thus all main partners have a single change, without any bound in
terms of the minimum run at $i$. Two use the same connector piece.
Now $(P/L_h)f\le\epsilon_0 Y_h$ at both ends and the two extra
forms cost $O(1/b)$ by \eqref{up:weighted}. The contradiction in
\eqref{up:ordinate} applies unchanged. This proves
\eqref{up:duration}.

Normalize the $i$ circle to length one and denote the entrance set
by $I_i$ of length $f/Y_i$. Since $L_i=A_i/Y_i$,
\[
 \int_{I_i}\min(\tau_i,Y_i/f)\,dx
               \ll 1/\min(A_i,A_j Q_j).
\]
Indeed $\min(n,Y_i/f)\le
 A_i\min(n,PY_i/A_i)/(\epsilon_0\min(A_i,A_j Q_j))$.
Take $\eta=\gamma/4$ with $\gamma$ from \eqref{up:trunc}.
If $Q_j\ge b^{-\eta}$, that estimate costs
$O(b^{-(1-\eta)(1+\gamma)})$ on twist $i$ alone. The reversed
argument handles $Q_i\ge b^{-\eta}$. If both are smaller,
\eqref{up:pair} requires one of them to be $O(1/b)$, so by
independence and \eqref{up:quality} the cost is
$O_\epsilon(b^{-(1+\eta)(1-\epsilon)})$. Both exponents exceed
one for sufficiently small $\epsilon$, proving \eqref{up:last}.

For any retained subset $S$ of at least three labels choose one
minimizing $A_iQ_i/w_i$, computed in that subset. A different label
$j$ receives direct width at least $w_i/(|S|-1)$, so $f_{ij}$ is at
least this large. By \eqref{up:pair} we have $A_i Q_i\ll1$. Remove
$i$ and repeat. For any proposed removal order the resulting
restriction on the newly removed twist has cost
$O_\epsilon(A_i^{-1+\epsilon})$. Indeed direct passages at this
step depend only on already removed twists and fixed exterior data,
and $Q_i$ additionally uses just twist $i$. Hence integrate the
last two twists first using \eqref{up:last}, then the preceding
ones in reverse removal order. Sum over the bounded number of orders.

To control the losses even for very unequal sizes, put
$b_i=\log A_i$, $b_{a+1}=0$, and assume $b_2$ large. Choose
$0<\delta<1$ with $a\delta<\gamma'/4$ and let $j\ge2$ be the
first index with $b_{j+1}\le\delta b_j$. Use just the first $j$
labels, thus conditioning on all smaller ones. The probability
is at most
\[
 C_\epsilon\exp\left(-(1-\epsilon)\sum_{h=2}^j b_h-\gamma' b_j\right),
\]
since the one uncharged larger label in the last pair has log area
at most $b_1$, and the smaller one has log area at least $b_j$.
Now $b_j\ge\delta^a b_2$ and omitted log areas sum to at most
$a\delta b_j$. Choose $\epsilon a<\gamma'\delta^a/4$ to obtain
\eqref{up:twists} with $\sigma=\gamma'\delta^a/2$. The bounded
$b_2$ case follows on enlarging the constant.
\end{proof}

\subsection{Integrating the areas and the common time}

Suppose there are $p$ annuli and $b$ capped tori. For sufficiently
large $N$ at least one is present, since all disk areas are bounded.
In addition to one transversal per annulus and two lattice generators
per torus, take $k-p-2b$ independent small complex graph periods.
Indeed, with $e$ graph edges and $d_0$ disk triangles the relative
rank is $e-(p+b+d_0)+1$, by the boundary relations of the cut
pieces, and Euler's formula gives the claimed number. Equivalently
reduce paths to these generators by closing their torus portions
along the sole cap and using the annulus banks already in the graph.
The graph has boundedly many combinatorial choices, and the
corresponding fixed lattice indices suffice for upper bounds.
The graph periods range in bounded boxes. A specified cap span
$\le z$ costs $O(z)$ by a nonzero side ordinate, and $O(z^2)$ for
a nonslit by two nonparallel side classes.

An annulus transversal contributes $dA_i\,d\theta_i$ in area and
unit twist by the parallelogram determinant. For a torus with
$p_i=\pm n_i q_i$ as in Lemma~\ref{up:sync}, the coordinates
contribute
\[
               n_i^{-2}\,d^2p_i\,d\widehat A_i\,d\theta_i ,
\]
with $\widehat A_i$ the filled area and $\theta_i$ the unit twist
of the companion modulo $q_i$. We overcount by marking such a
period. The transverse width removed to pass to $A_i$ depends only
on $q_i$ and the graph, so the area derivative is one. The data
recover the pieces, placing the convex caps modulo torus translation
and using the stated graph identifications; choosing different lattice
bases has unit determinant. Total area sets $\sum A_i=N-O(1)$,
the remainder determined by graph and marked periods. Eliminate
one area with derivative one.

For fixed graph put $h_*=\min(1,\min_i h_i)$ over the torus caps,
taking $h_*=1$ if there are no tori. Cover the \emph{single} interval
$[\ell,2\ell]$ for $T$ by a grid of mesh $h_*$, of size $O(1/h_*)$.
For each grid point double the ordinate tolerances in
Lemma~\ref{up:sync}. Each torus marking then costs $O(1)$, since
its box has bounded planar area and $\sum n^{-2}<\infty$. These
boxes do not depend on the twists. We enlarge to the full twist
product and test existence of \eqref{up:test} there; the original
witness, or even its choice of graph, need not persist throughout.
The genericity conditions hold almost everywhere by Fubini in these
full-dimensional marked coordinates.

Apply Proposition~\ref{up:charge} to the selected cylinders of area
at least one. Smaller areas integrate at bounded cost. After eliminating
the largest area, integration of the others and all twists costs
$O(1)$ and has tail $O(M^{-\sigma'})$ if the second largest exceeds
$M\ge2$, for any $0<\sigma'<\sigma$: integrating the smaller ones
up to $A_2$ gives at most $(1+\log A_2)^{a-2}$ against
$A_2^{-1-\sigma}\,dA_2$. With just one large area no estimate
is needed. The single factor $h_*^{-1}$ integrates at cost
$O(\log N)$ down to $h_*=N^{-3k}$ by the graph estimate. Below
this cutoff ignore both twist and box restrictions. A torus lattice
at fixed area costs $O(N)$ by scaling the finite volume of the
area-one lattice space, each free area costs $O(N)$ and the graph
factor is $O(N^{-3k})$. The total there is $o(1)$.

We have proved a scaled volume bound $O(M^{-\sigma'}\log N)+o(1)$
when the second largest area exceeds $M$, and $O(1)$ in the absence
of tori. Choose $M$ sufficiently large. For bounded pieces use
unrestricted lattice integration. Thus a largest annulus costs
$O_M(1)$. A largest torus of cap height $h$ costs $O_M(1/h)$
by the box with ordinate merely bounded; this is integrable for
a nonslit. We are left with one large slit torus and exterior area
$E\le M'$ for a fixed $M'$.

\subsection{From a lattice approximation to the sharp defect}

Orient the slit as $(x,y)$ with $y>0$. We may take $J/N<y<\epsilon$
for fixed large $J$ and small $\epsilon$, increasing and decreasing
them later. The lower excluded range costs $O_J(1)$ by unrestricted
lattice volume and the graph factor; the upper one costs
$O_\epsilon(1)$ by the bound $O(1/y)$. In
Lemma~\ref{up:sync} now take $T=t$ itself since $y<1$. The constants
of this box are fixed before these further choices of $J,\epsilon$.
Exclude a nonzero lattice vector with
\[
                    |p_x|\le C_0/y,\qquad |p_y|\le4y
\]
for a fixed sufficiently large $C_0$. This costs $O(1)$ by the
primitive marking integral on a bounded-area box. Hence there is
a period $q=(a',b')$ with $|a'|\le C/y$ and $|b'-t|\le y$. Write
$q=n q_0$ with $q_0$ primitive. By summing $n^{-2}$ in this
$O(1/y)$-area box, and integrating against graph measure, discarding
$n>n_*$ costs $O((\log N)/n_*)$. Discard also $|a'|<\beta/y$ at
cost $O(\beta\log N)$. Fix $n_*$ large and $\beta>0$ small.

\paragraph{A longer observation.}
We claim that
\begin{equation}\label{up:precision}
                         |b'-t|\ll 1/N .
\end{equation}
Take $B=cN$ with $c>0$ sufficiently small. Any lattice vector with
$|p_x|\le4B+4K_1$, $|p_y|\le2y$ has determinant with $q$ smaller in
absolute value than $N-E$, by the bound
$(4cN+4K_1)(2+y)+2C$. It must be parallel to $q$, yet
$(q_0)_y>4y$ by the previous exclusion. Thus there is no nonzero
such vector. Sweep the slit backwards horizontally from the torus
side for time $B/2$. This parametrizes starts injectively, with
area element elapsed time times slit ordinate differential. No
horizontal path of length $B$ can make a complete torus visit between
two slit contacts, by the same exclusion and transversality.

Discard initial vertical tracks meeting the slit and failures of
commutation with $H_B$, costing $O(1)$ by the sweep and
\eqref{up:comm}. The shifted horizontal path must hit the slit as
well. Indeed if it missed, the original path, which hits, would have
to return to the torus by the end of its horizontal and terminal
vertical legs. In making this argument one must also exclude terminal
vertical tracks meeting the slit; this costs $O(1)$ since $H_B$
preserves area. To see the contradiction, project the closed
commutator to the filled torus with the slit collapsed to a point,
sending the entire exterior there. Collapsing this embedded interval
induces an isomorphism in absolute first homology, even when its
endpoints had been identified on the glued surface. To compute the
projected period retain the torus arcs and replace the exterior
excursion by the slit subsegment between the contacts. The commutator
has zero absolute class by genericity. Its projected period would
therefore require this subsegment to equal a strictly positive
horizontal displacement, impossible.

The first-hit lattice indices of the two paths differ by a vector
of abscissa bounded by $B+2K_1$ and ordinate within $y$ of $t$.
Subtracting $q$ puts it in the enlarged exclusion above for $J$
large, since $C/y<CN/J$. Thus the difference is exactly $q$.
A first hit at ordinate $z\in(0,y)$ measured from the lower endpoint
requires $z+t-b'\in(0,y)$. An interval of length $|b'-t|$ is
excluded throughout the sweep. Hence
$(B/2)|b'-t|\ll1$, giving \eqref{up:precision}.

\paragraph{Time in the exterior.}
At arbitrarily small relative cost require every uninterrupted
regular horizontal segment in the exterior to have length at most
$C_1/y$. Use Section~\ref{up:surgery} and count all residual surfaces with
the indicated marked oriented saddle, $0<E\le M'$, dropping other
restrictions on the small pieces. By the finite Siegel--Veech
integral for saddle connections \cite{EMZ}, including the marked
reductions, the density in the vector element $dx\,dy$ is finite:
the area integral is proportional to
$\int_0^{M'} E^{k-4}\,dE$, by scaling in rank $k-2$. For the
remaining lattice the bound is $O(1/y)$.

For fixed vector $(x,y)$ apply the determinant-one matrix
$\left(\begin{smallmatrix} y&-x\\0&1/y\end{smallmatrix}\right)$
to the residual surface. It sends the vector to $(0,1)$ and
multiplies horizontal lengths by $y$. Use the primitive marked
class as first period coordinate; the other periods have unchanged
Lebesgue measure under this map at each fixed vector. Thus the
normalized fiber carries a common finite measure: the coordinate
changes identify the marked domains, and almost every original
fiber has finite measure. Almost surely on this fiber there are no
horizontal saddle connections. A multiple of the marked class has
nonzero ordinate, and otherwise the condition is a proper hyperplane
in the remaining coordinates.

On such a surface there is a finite bound on the duration of regular
horizontal segments missing the open saddle. Otherwise compactness on
finite time intervals gives a forward limiting path missing its
interior, by transversality. It cannot stall at a vertex: an
uninterrupted passage in a cone ball of radius $r$ lasts at most $2r$
by development. Visits to marks are isolated and there cannot be
two since there are no horizontal connections. The regular tail,
possibly an outgoing separatrix, must hit the open saddle by
minimality. This is a contradiction. By finiteness of the common
measure, take $C_1$ large so that the exceptional tail, integrated
against $dx\,dy/y$ for bounded $x$, costs an arbitrarily small
multiple of $\log N$.

\paragraph{Removing the unknown horizontal time.}
Put
\[
 U=V_{b'}H_{a'},\qquad Z=V_{b'-t}H_{s+a'},\qquad
 D=\{U\ne\mathrm{id}\},\qquad F=\{Z\ne\mathrm{id}\}.
\]
By bi-invariance of disagreement area, $d(U,Z)\le1$. The complement
of the exterior and the two torus slit sweeps is fixed by $U$ since
$q$ is a period. Hence $m(D)\le E+y|a'|+|x|b'=O(1)$ and
$m(F)=O(1)$. In the torus, $D$ is contained in the projection of
a rectangle about the slit of size $O(1/y)$ by $O(1)$; this
rectangle itself need not have bounded area.

For $0<f\le L=\kappa N\le B$,
\[
 m(F\triangle H_fF)
       \le d(Z,H_fZH_{-f})\ll|b'-t|f\ll\kappa .
\]
Indeed commute just the short vertical leg in $Z$. A failure requires
a developed rectangle to encounter a singularity; developing backwards
from a first collision bounds the area by the rectangle area times
the number of sheets at all zeros. A horizontal path of duration $L$
has at most one exterior portion. On either of its at most two
uninterrupted torus legs, two relevant translates of the enclosing
rectangle differ by a vector with components bounded by
$L+O(1/y),O(1)$. Its determinant with $q$ is
$O((\kappa+1/J)N)$, smaller than the covolume. Thus the difference
is a multiple of $q_0$, with ordinate spacing $\gg1/n_*$. Only
$O(n_*)$ translates occur, each costing $O(1/y)$ time. Averaging
in $f$ therefore gives
\[
 m(D\cap F)\le O(\kappa)+
  \frac1L\int_F\int_0^L\mathbf1_D(H_f p)\,df\,dm(p)
            \ll \kappa+\frac{n_*+C_1}{\kappa J}.
\]
Choose $\kappa$ small after $n_*,C_1,\beta$, then $J$ large and
$\epsilon$ small. Since $D\setminus F$ is a disagreement set,
\begin{equation}\label{up:support}
              d(V_{b'},H_{-a'})=m(D)\le1+\xi/2 .
\end{equation}

\paragraph{Recovering the threshold.}
Neither of these separate motions can complete a slit-to-slit visit
in the torus. The corresponding lattice vector would have components
$O(1/y),O(1)$, hence determinant $O(1/y)<N-E$ with $q$. But a
nonzero multiple of $q_0$ has ordinate too large for a horizontal
visit, and abscissa at least $\beta/(n_*y)>|x|$ for a vertical visit.
The two torus sweeps consequently have their full respective areas
$|x|b'$ and $y|a'|$. Their overlap is $O_{n_*,K_1}(y)$: the
vertical sweep occupies a bounded box and the horizontal sweep a strip
of height $y$; the same determinant and spacing test leaves only
$O(n_*)$ overlapping translates.

All agreement loops have the same absolute class by period injectivity.
Their projection to the filled torus is $q$, as seen on the large
set missing both sweeps. A torus start hitting the slit on just one
leg cannot agree: the missing displacement during its exterior
excursion would have to equal a slit subvector by projection,
contrary to transversality. An exterior start agreeing in the exterior
would have both paths entirely outside the torus, contradicting the
projection. For agreement in the torus both enter it once. Writing
$\tau$ for the initial vertical time to entry, $z_V,z_H$ for entry
ordinates, the projected ordinate is $b'-\tau+z_V-z_H=b'$. Thus
$\tau\le y$ and these starts cost at most $|x|y$ by backward sweep.
By \eqref{up:support},
\[
        E+|x|b'+y|a'|\le1+\xi/2+O_{n_*,K_1}(y)\le1+\xi .
\]
Passing to $q_0$ only improves the bound. Its ordinate is bounded
above and away from zero. The product restrictions in
\eqref{up:scaled} follow from $\beta/y\le |a'|\le C/y$,
$n\le n_*$ and $J/N<y<\epsilon$, increasing $J$ for the specified
$p_*$.

\begin{proof}[Conclusion of the proof of Proposition~\ref{up:restriction}]
The scaled discards have total volume at most $\xi\log N$ after
the successive choices, allowing smaller error budgets throughout.
Scaling back gives \eqref{up:diamond} outside flow probability
$O_X(\xi u^{k-1}\log(1/u))$. A return satisfying the hypothesis but
admitting no such instant spends at least $\log 2$ units of flow
time in this exceptional set. Suspension disintegration therefore
bounds its return probability by the flow bound times $\chi/\log 2$.
\end{proof}

\section{Which components can attain the leading term?}\label{cp:classification}

A comparison can cover several large cylinders at once if their waist
curves represent one absolute class. This changes the \emph{power} of the
small parameter. We first use this observation to remove the components
where the dimension loss is too large. We will then count individual
slits in the other components; there it will matter that a count of
slits and a probability of a return are different quantities.

Write $\mathcal R$ for a Rauzy class on $k$ letters, $g\ge2$ for its genus,
$s$ for the number of genuine zeros and $r$ for the number of regular
marks. Put $D=2g+s-1$, so $k=D+r$. Work at first on the component $X$
obtained by forgetting the regular marks. By a cylinder we mean a
maximal open cylinder of closed regular geodesics. Homology of its
oriented core will always mean absolute homology.

\begin{proposition}\label{cp:components}
Suppose $X$ contains a surface with $p$ distinct cylinders with
homologous oriented cores. Then
\begin{equation}\label{cp:exclude}
 k-1-P_{\mathcal R}(u)\gg_{\mathcal R}
            \frac{u^{D-p}}{\log(1/u)} .
\end{equation}
Except for the following list, one can take $r+p\ge2$:
\begin{enumerate}
\item $r=0$, $k=2g$: all components of $\mathcal H(2g-2)$;
\item $r=0$, $k=2g+1$: all components of $\mathcal H(a,b)$ with
$a,b$ positive odd, $a+b=2g-2$, and also the hyperelliptic component of
$\mathcal H(g-1,g-1)$ when $g$ is odd.
\end{enumerate}
On each listed component no two distinct cylinders have homologous
oriented cores.
\end{proposition}

\begin{proof}
\emph{The volume estimate.}
Use a relatively compact period chart of positive cone measure around
the given surface, retaining a subcylinder of each cylinder. To see
persistence, develop a narrow band around a central core in the cyclic
cover, for slightly more than one turn. In triangulation coordinates
the developments on this rectangle change by piecewise affine maps
with derivatives uniformly close to the identity. Integration on
straight segments gives a lower Lipschitz bound, and an inner rectangle
stays in the image by the distance to the boundary. The segments to
the translates by the deformed core vector therefore still close on
the surface and avoid zeros. Narrow the bands to keep them disjoint.
They do not now belong to the same maximal cylinder: two of the original
cores cannot cobound an annulus without a zero. Indeed on such an
annulus the transverse translation form integrates to a height function
with no critical points, constant on each boundary, giving a foliation
by parallel circles. The topological distinction relative to the zeros
persists.

Rotate the chart so that the common oriented holonomy $v=(-S,T)$ has
$T>0$ and both components have absolute values bounded above and away
from zero. Let $A_0$ bound area from above, and let
$0<\ell_0\le |v|\le\ell_1$. Extend the cylinders at their central
cores by heights $H_i$, without twist. The deformation stays in $X$.
Writing the plane as $\mathbb C$, a relative cycle $\gamma$ acquires
the additional period
\[
 \sum_{i=1}^p(\gamma\cdot c_i)H_i\,\frac{\mathrm i v}{|v|},
\]
with the consistent choice of crossing signs; the $c_i$ here are
represented away from the zeros. The intersections with \emph{relative}
paths distinguish the cores: cross a single cylinder from one boundary
zero to another. Since the waist period itself is unchanged and all
increments depend only on it, each fixed extension has Jacobian one.

Take $N=1/\epsilon$ large and independently choose $H_i$ from the
multiples of a fixed $K>A_0/\ell_0+1$ in $[N,2N]$. These
$\gg N^p$ images have bounded multiplicity even after forgetting all
core markings. Indeed the new area is at most $A_0+2p\ell_1 N$,
and every candidate cylinder has area at least $\ell_0 N$.
Two transverse candidates cannot intersect, since a closed core of
length at most $\ell_1$ would have to traverse a height at least $N$.
Thus there are boundedly many candidate tuples. Each new height
determines its grid increment since the old height was at most
$A_0/\ell_0$. Removing the increment with zero twist recovers the
old surface, independently of the position of the cut. Only a bounded
local orbifold multiplicity remains.

Dilate by $N^{-1/2}$. The union has cone measure $\gg N^{p-D}$ and
lies in a fixed area annulus separated from zero. Radial integration
gives probability $\gg\epsilon^{D-p}$ on the area-one locus. On these
surfaces $T,|S|\asymp\sqrt\epsilon$ after rescaling, and outside the
extended cylinders the area is $O(\epsilon)$. Omit also the strips of
transverse width $|S|+T$ at both rims of each cylinder, of total area
$O(\epsilon)$. On the remainder vertical motion by $T$ and horizontal
motion by $S$ end at the same point, and closing one path by the other
gives the \emph{same} absolute class in all cylinders. The defect is
therefore at most $C\epsilon$.

Each regular mark disintegrates over an area-one surface as an area
point, using the relative period to the mark as local coordinate.
It does not change this probability or any comparison up to null sets.
Nor does a finite framing change the normalized pushforward from the
flow suspension of Section~\ref{sec:absolute}. Equivalently, this
pushforward is an invariant probability absolutely continuous in
period coordinates, so equals the component probability by ergodicity
\cite{Masur82,Veech82}.

\emph{From flow time to returns.}
Let $\mathfrak m$ be the section probability, $R$ its return time,
$\chi=\int R\,d\mathfrak m$ and $h(u)=\mathfrak m(E_u)$.
Under the forward diagonal flow horizontal distances expand and
vertical distances contract. At the preceding split the horizontal leg
is still small, and the vertical time is at least a constant times
$\sqrt\epsilon$. If it were at most the cutoff $a$, the short-leg
cone estimate would make it $O(\epsilon)$, a contradiction. At the
next split it is below $a$. Hence the return containing the point is
in $E_{C\epsilon}$, since simultaneous diagonal rescaling preserves
the defect. Truncate the roof at a sufficiently large multiple of
$\log(1/\epsilon)$ using its exponential moment. We obtain
\[
 \epsilon^{D-p}\ll
 \frac{1}{\chi}\int R\,\mathbf 1_{E_{C\epsilon}}\,d\mathfrak m
 \ll \log(1/\epsilon)h(C\epsilon)+o(\epsilon^{D-p}).
\]
Use the coarse bound in Theorem~\ref{thm:transfer} at $cu=C\epsilon$
to obtain~\eqref{cp:exclude}. In particular when $r+p\ge2$ the loss
divided by $u^{k-1}\log(1/u)$ tends to infinity.

\emph{The list.}
A rational period point, after scaling, covers the square torus by
integration modulo the lattice. Lifting circles avoiding branch values
gives a cylinder. This takes care of $r\ge1$.

For $r=0$, two homologous cores cut the surface into two pieces, each
with two geodesic boundaries: each core is nonseparating since it has
nonzero period, and the pair separates by homology. Each piece must
contain a genuine zero, by the annulus argument and Gauss--Bonnet.
The sum of the orders on each side is even, again by Gauss--Bonnet.
This rules out the pair in the one-zero and two-odd-zero cases.
In the two-zero hyperelliptic case there can be at most two such
cylinders in one class: further parallel homologous cores would give
further regions, each requiring a zero. To see the region count, cut
along one core; each other core now separates its two copies.
If a pair existed, vary the heights to be distinct, a deformation
inside the component. The involution acts by minus the identity on
absolute homology, so preserves the two cylinders individually and
reverses each central core. It interchanges the two complementary
pieces, leaving at most four fixed points on the cores, rather than
$2g+2$.

We give the converse construction to check also the spin components.
Use the classification in \cite[Theorems 1--2]{KZ} and the
figure-eight and pair-of-holes constructions in
\cite[\S\S12--14, especially Lemma 12.2 and (29)--(30)]{EMZ}.
Group the desired orders into singleton even orders $m$ and pairs
of odd orders $(m,n)$. Outside the list there are at least two groups.
For an even singleton take a surface in $\mathcal H(m-2)$ and perform
the figure-eight construction with sector parameters $a'+a''=m-2$.
For an odd pair take $\mathcal H(m-1,n-1)$ and use the two holes.
A zero entry means a distinct regular mark, including on a torus.
The starting genera sum to $g-1$. Use one sufficiently small common
vector and join the blocks cyclically with a cylinder at \emph{every}
junction. The order rules restore $m$ or $(m,n)$, respectively.
The resulting cylinders are distinct, with critical boundaries, and
successive cores with the indicated orientations bound the intervening
piece. If an odd order occurs, the stratum in question is connected
since the case of just two odd orders was excluded.

In the all-even case the spin formula
\cite[Lemma 14.2]{EMZ} is
\[
 \phi=1+\sum_i\phi_i+\sum_i(a'_i+1)\pmod 2 .
\]
For some $m\ge4$ we may change $a'$ from zero to one, giving both
parities. Neither construction can belong to the two-zero
hyperelliptic component just ruled out. If instead all $s\ge2$ orders
are two, the constituent marked tori have $\phi_i=1$ and $a'_i=0$,
giving odd spin. For $s=2$ this is the only nonhyperelliptic component.
For $s\ge3$ replace two singleton blocks by a pair of holes from
$\mathcal H(1,1)$, leaving at least two cylinders. The two choices of
initial prong at one of the simple zeros have opposite spin
\cite[Lemma 14.4]{EMZ}. This realizes the remaining even component.
\end{proof}

\section{The measure of the marked slit family}\label{cp:rate}

Fix a component $X$ on the list of Proposition~\ref{cp:components}.
Write $V_X$ for its Masur--Veech volume on area one, in integral
relative-period coordinates with \emph{numbered} zeros, as in
\cite[Table 1]{EMZ}. Use the whole inverse image under labelling
when it is disconnected. Use the same convention on the target and
on the lower-genus surfaces.

\subsection{The counting measure}

Take a reduction $I$ and a residual component $Y$ as
in~\eqref{eq:constant}. A closed saddle at a specified label reduces
that order by two when the torus is removed. An open saddle between
the two labels reduces both orders by one. Indeed cutting along the
saddle and joining across the two banks of a torus slit adds $2\pi$
for each slit endpoint at its label. An order reduced to zero is
retained as a mark. Count all \emph{individual oriented} saddles on
$Y$ of the indicated type, retaining the ones which give component
$X$ upon gluing. Denote their area-one Siegel--Veech constant by
$c_{I,Y\to X}$.

For a given oriented saddle of vector $v$, take a torus with a
primitive waist $W$ transverse to $v$, with transverse torus height
larger than the absolute transverse projection of $v$. Cut along
$v$ starting at the origin and glue the opposite banks by translation.
After choosing the sign of $W$ to make $\det(W,v)>0$, its choices
form a half-plane; the heights satisfying the inequality and
the twists modulo one turn give connected fibers. Thus the component
is independent of these choices. The construction commutes with
orientation-preserving linear maps. Reversing the saddle gives the
same test by translating the origin of the slit to its other endpoint.

It follows that the expected counting measure of the retained vectors
on area-one $Y$ is $c_{I,Y\to X}\,d^2v$. Indeed it is invariant under
$\mathrm{SL}_2(\mathbb R)$ and dominated by the unrestricted saddle
measure, locally finite in expectation by the Siegel--Veech formula
\cite[\S3.3]{EMZ}. Invariance on the punctured plane and absence
of mass at zero give the assertion. Regular marks are handled by area
disintegration: a path ending at a free mark has area Jacobian one
in each outgoing sector, and the exceptional directions reaching a
mark early have measure zero. On a once-marked torus the closed
saddles are precisely primitive lattice vectors. At area $E$ the
expected measure is consequently $c_{I,Y\to X}\,d^2v/E$.
Thus the restriction is an ordinary finite constant determined by the
expected count in the unit disk divided by $\pi$.

Recall the period-coordinate Jacobian of the slit construction in
Section~\ref{up:surgery}. For an open slit the two absolute bases are retained
and the relative arc can be taken on $Y$. For a closed slit one
continues a dual of the slit through the bridge, changing its period
by a signed waist; a possible intersection with the new transversal
is removed by an integral waist correction. If there is a second
label, a relative path to it can be chosen with interior disjoint
from the slit, since a simple loop of nonzero period is nonseparating.
Thus the Jacobian has absolute value one also in this last case.

At fixed $W$ the torus companion vector has area element
$dA_T\,d\theta$, with $A_T$ the torus area and $0\le\theta<1$ the
fractional twist: the longitudinal and transverse scale factors
$|W|$ and $1/|W|$ cancel. Translating the initial endpoint to the
origin removes the translation freedom. Since $\dim_{\mathbb C}Y=k-2$,
the cone disintegration in area $E$ has density
$(V_Y/2)E^{k-3}\,dE$ times the scaled area-one probability. At total
area one, eliminate $A_T$ by $A_T+E=1$ and multiply by $2/V_X$.
After integration of the twist the measure on marked data is
\begin{equation}\label{cp:density}
 \frac{V_Y c_{I,Y\to X}}{V_X}\,
 E^{k-4}\,dE\,d^2v\,d^2W ,
\end{equation}
on the relevant ranges, counting with multiplicity. Take a
single orientation of $W$ and a single orientation of the slit $v$;
the latter restriction is essential since the saddle measure counts
both orientations. For an open slit impose no \emph{additional}
order on its endpoints. Retain labels even when unequal orders
become equal after reduction. The calculation uses countably many
injective local charts, with the usual orbifold weights. A choice of
one saddle in a group of homologous saddles on $Y$ is a marking in
its own right.

\subsection{Nonvanishing and the component test}

Put
\[
 B_k=(k-1)(k-2)(k-3),\qquad
 R_X=\sum_{I,Y}\frac{V_Y c_{I,Y\to X}}{V_X}.
\]
We show that $R_X>0$ for each $X$ under consideration. This check
is important because of the restriction on the retained saddles.

First consider hyperelliptic targets. A saddle reversed by the
residual hyperelliptic involution can be glued to the torus with
its half-turn about the slit midpoint. These maps fit together. The
two old midpoint fixed points are lost on the cut banks, giving a
net gain of two fixed points over the residual count. In the closed
case the old fixed zero remains fixed, and in the open case the two
labels are exchanged. The resulting involution has $2g+2$ fixed points.
Such closed saddles occur with positive rate in the residual minimal
hyperelliptic component: use the single noncylinder configuration in
\cite[Formula 14.1(i), Example 14.7]{EMZ}. For open saddles use the
multiplicity-one configuration of \cite[Formula 10.1]{EMZ} in the
residual two-zero hyperelliptic component. For almost every such
surface uniqueness in the given class forces invariance: coincident
holonomies not forced by homology impose proper period equations.
For an open segment the involution interchanges endpoints and negates
absolute homology; the negative of its image has the original relative
class, since their difference is absolute and has zero period for
generic data. For genus-one residuals use the involution fixing the
sole mark or interchanging the two marks, respectively.

For a minimal nonhyperelliptic target, use a cylinder boundary on a
residual minimal surface of the required spin. Here is the parity
calculation. Let $(2m+1)\pi$ be one of the sector angles at a closed
saddle in an even-order minimal stratum. The two choices give the
same parity of $m$. Gluing a torus along it changes the spin by $m$
modulo two. Indeed use the quadratic form
$q(\gamma)=1+\operatorname{ind}(\gamma)\pmod2$ on simple smooth
curves and the Arf formula as in \cite[\S14.1]{EMZ}. A push-off of
the slit in the chosen sector has $q=1+m$: the turn at the base is
the sector angle minus $\pi$ up to sign. Keep that push-off and
extend its dual, crossing transversely once, straight through the
bridge by taking the waist parallel to the crossing. Complete the old
pair by pairs away from the slit and dual. The new torus pair consists
of the waist and a straight transversal through the interior of the
bridge, choosing the twist for this purpose. Both have $q=1$.
The transversal meets the extended dual once; adding the waist to
the latter cancels this intersection and changes its $q$ by one
because they were disjoint. The change of Arf invariant is therefore
$1+(1+m)=m$ modulo two.

The cylinder side of a simple boundary gives $m=0$. Such a boundary
is available on a positive-measure patch in any required residual
minimal component: retain a cylinder in a period neighborhood as
in Proposition~\ref{cp:components} and take generic periods there.
All saddle loops along one rim must then have homology proportional
to the primitive core class (exclude countably many collinearity
equations). Their positive integral multiples add to one, so there
is only one loop. The needed residual spin exists by
\cite[Theorems 1--2, Proposition 7]{KZ}:
for $g=3$ only odd spin is needed and genus two supplies it; for
$g\ge4$ both occur in genus $g-1$, including the hyperelliptic
component if necessary. The glued surface is not in the
hyperelliptic component. To see this, choose the waist perpendicular
to the slit, much longer than the slit, and choose the cylinder
height much larger still. The cylinder missing the slit is the unique
one of its length and area; a transverse core would have to traverse
its height. The involution would interchange its rims, and the
perpendicular transit in the exterior between the rims would have
to map to the reverse transit. With this rectangular bridge the
transits fill exactly the bridge. Thus cutting it back off induces
a half-turn preserving the marked saddle on the residual piece and
exchanging its two sectors. Their angles are unequal, one being
$\pi$ and the other strictly larger.

For two unequal odd orders the target stratum is connected. A shortest
arc on the residual surface joining the two prescribed points gives a
suitable open saddle. For two equal odd orders $a\ge3$ the
nonhyperelliptic component can instead be reached by a closed saddle
on $\mathcal H(a-2,a)$ at the reduced label. For example, form a simple
cylinder between the two labels by the pair-of-holes construction on
$\mathcal H(a-3,a-1)$ with one cylinder, and use the rim at the first
label. The dominant cylinder on the glued surface then has both rims
at the same label, whereas the hyperelliptic involution would
interchange the labels and preserve this cylinder. These constructions
persist on positive-measure patches: a saddle with its endpoint sectors
persists in a small period neighborhood, as one sees by completing
it to a triangulation. This proves positivity.

\section{From slit counts to the probability of a return}\label{cp:flux}

Let
\[
 \Phi_k(u)=u^{k-1}\log(1/u),\qquad
 \kappa(X)=\frac{4R_X}{B_k}.
\]
We prove the classwise equivalent
\begin{equation}\label{cp:main}
                  h(u)\sim\chi\,\kappa(X)\Phi_k(u).
\end{equation}
Here $h(u)$ counts a return once even if there are many comparisons.
We first bound it above by an intensity. For the opposite bound
we will select a subfamily and estimate a second factorial moment.

\subsection{Upper bound: count primitive periods at balance}

The vertical time in $E_u$ exceeds $a$ at entry and is $O(u)$ at
exit by the short-leg estimate. It therefore decreases through the
whole range required by Proposition~\ref{up:restriction}. Fix $\xi>0$,
take $p_*>0$ sufficiently small and write $U=(1+\xi)u$. Except on
a set of return probability $O_X(\xi\Phi_k(u))$ we have
\eqref{up:diamond}. Both terms in the bound
$|x|b_0+|a_0y|\le U-E$, as well as $p=|a_0|b_0$, are invariant
under the diagonal flow.

The primitive period $W=(a_0,b_0)$ has a cylinder of area at least
$1-U$: omit the torus lines through the transverse projection of
the slit, of area $|\det(W,(x,y))|$. Its boundary geodesics through
the slit endpoints are saddle connections. Null configurations of
exact parallelism can be omitted in period measure. We claim that
$|a_0|=b_0$ at some instant in the same return. Indeed at exit the
vertical component is $O_{\xi,p_*}(\sqrt u)$, so the horizontal one
is bounded below by compactness of the section. At the observation
instant $|x|=O_{\xi,p_*}(\sqrt u)$. If $z$ is elapsed time from
entry, the length of the transported slit at entry is bounded below
by the section systole, so $e^z y$ is bounded below. Consequently
$e^{-z}|a_0|=O(u)$, and the vertical component at entry is bounded
below. This proves the claim. At balance the circumference is
$\sqrt{2p}$. Taking $p_*$ small enough, even a fixed short slab
of flow time on either side of balance cannot meet the section,
by the same systole bound.

For each sign of $a_0$ write the period at time $t$ from balance as
$(\pm\sqrt p\, e^t,\sqrt p\,e^{-t})$. Its planar area element is
$dp\,dt$. In the slit variable the area of
\[
           b_0|x|+|a_0 y|\le U-E,\qquad y>0
\]
is $(U-E)^2/p$: this is half the diamond, because the saddle count
already includes the two orientations. The waist, oriented upwards,
still has two possible horizontal signs. Thus~\eqref{cp:density}
gives the following upper bound per unit of diagonal time, allowing
multiplicity:
\begin{align*}
  2R_X\int_0^U E^{k-4}(U-E)^2\,dE
            \int_{c_*u}^{p_*}\frac{dp}{p}
   &= \frac{4R_X}{B_k} U^{k-1}\log\frac{p_*}{c_*u}.
\end{align*}
Indeed the beta integral on the left equals $2U^{k-1}/B_k$.
Equivalently, integrate the marked slabs in flow probability
and divide by their time length. Every return under consideration
contains a whole slab, and the suspension formula converts this
intensity to a bound on return probability by multiplying by $\chi$.
We have not counted additional windings of the original comparison.
First let $u\downarrow0$ with the auxiliary choices fixed and then
$\xi\downarrow0$. This gives the required upper bound in~\eqref{cp:main}.

\subsection{Lower bound: a family in which the marking is recoverable}

Put $L=|\log u|$ and $\ell_+=L^{-5}$. Retain a torus of area $1-ut$
and a primitive period $W$ at balance with
\[
  0<t<1,\qquad \sqrt u\,L^5\le\ell=|W|\le\ell_+ .
\]
Choose $W$ upwards. In orthonormal coordinates with first axis along
$W$ and second axis chosen so that positive vertical motion advances
transversely, take the slit vector to be
\[
 v=\frac u\ell(d,h),\qquad 0<h<1-t,\quad |d|<1-t .
\]
The torus twist is free. The slit is embedded, since its transverse
span is less than $(1-ut)/\ell$. Glue it to the indicated residual
saddle. Consider the vertical and signed horizontal motions whose
difference is $W$. Off the residual piece and the two backwards
sweeps of the slit these motions end at the same point and close in
the absolute class of the waist. Indeed the torus slit complement
carries the two torus generators and a loop around the whole slit is
null in absolute homology. The two swept areas counted with
multiplicity are the absolute determinants with $v$; their sum is
\[
       \frac u2\bigl(|h-d|+|h+d|\bigr)=u\max(h,|d|).
\]
Even after adding $ut$ we obtain defect less than $u$.

Here the cylinder missing the slit has area $1-u(t+h)>1-u$.
Each boundary is a single saddle loop of length $\ell$ with a
unique vertex on that boundary. A cylinder of area $>9/10$ and
circumference $<1/2$ is unique: two would intersect, and a
transverse core would have to cross the other's height. Thus the
oriented waist and its two banks are intrinsic. We now verify that
the rest of the marking is recovered as well.

The region between the exit and entrance banks outside the cylinder
contains the parallelogram with sides $W,v$, its lateral edges
leading to the residual piece. Since $|v|/\ell=O(L^{-10})$,
a perpendicular transit from the middle half of the exit bank meets
the entrance bank after the transverse height of $v$. Its abscissa
relative to the other bank's vertex determines the longitudinal
component modulo $\ell$, hence exactly. This test uses first transit
and so gives the same $v$ in any second presentation. Developing
the segment of vector $v$ from each interior point of the exit bank
now recovers the parallelogram. Identifying the two lateral edges
on the torus side and the matching two on the residual side undoes
the surgery. In the closed case this reunites the two endpoints at
the residual vertex. The choice $h>0$ specifies which endpoint starts
the slit, and the torus twist is recovered modulo one turn.
Thus the slit is identified even if it belonged to a configuration
of several homologous saddles in $Y$.

At balance $p=\ell^2/2$ and $dp=\ell\,d\ell$.
The change $E=ut$, $d^2v=(u/\ell)^2\,dd\,dh$
in~\eqref{cp:density} gives the intensity of the selected crossings:
\begin{equation}\label{cp:lower}
 I(u)=R_X u^{k-1}
     \int_0^1 2(1-t)^2t^{k-4}\,dt
       \ \cdot\ 2\int_{\sqrt u\,L^5}^{\ell_+}\frac{d\ell}{\ell}
       \sim\kappa(X)\Phi_k(u).
\end{equation}
Here the two signs of the waist multiply a logarithmic range
$\tfrac12 L-10\log L$. The orientation convention for the slit
in these coordinates selects one half of a centrally symmetric
domain, just as in the upper bound. For a fixed sufficiently small
$b>0$, flow slabs of radius $b$ around the crossings have probability
$2bI(u)$. Indeed the other coordinates transport with Jacobian one,
and throughout a slab the short large-area cylinder is unique, hence
so is its balance instant and the marking at that instant.

\subsection{Why the intensity is a probability to first order}

Let $N$ be the number of selected crossings during a return.
For small $u$ the whole slab around each crossing stays in that return
by compactness of the section. At the preceding split the horizontal
leg is small and the vertical one exceeds $a$ by the systole bound;
at the next split the vertical leg is small. Hence $N\ge1$ implies
membership in $E_u$, and
\[
       \mathbb E_{\mathfrak m}N=\chi I(u),\qquad
       N\le 1+R/(2b).
\]
We show that $\mathbb E_{\mathfrak m}N(N-1)=o(\Phi_k(u))$.

First enlarge the slab to a rotation-invariant subset of the
area-one component. Permit all angles of the waist, enlarge the
circumference range by the factors $e^{\pm b}$, and allow residual
area at most $u$ and slit length $\le C u/\ell$. The enlarged set has
probability $O(\Phi_k(u))$: use~\eqref{cp:density} with angular
measure in place of time, counting with multiplicity for the upper
bound. We can forget finite framings in this estimate.

On a surface in this set there is one distinguished short cylinder
of area $>9/10$. Every other cylinder of area $>9/10$ has length
$\gg1/\ell_+$. More generally, two such cylinders of lengths
$L_1,L_2$ must intersect, and if distinct their directions have
angular separation modulo $\pi$ at least $c/(L_1L_2)$, since a
crossing must traverse a full height. Thus there are $O(1+B^2)$
such cylinders of length at most $B$. For any given other cylinder of
length $B'$ and integer $j\ge0$, the fraction of rotations permitting
it to balance with length $\le\ell_+$ at some time in $[j,j+1]$
is $O(\ell_+ e^{-j}/B')$, since its current horizontal component
must be at most $\ell_+ e^{-j}$. Also $B'\le e^{j+1}\ell_+$
is necessary. Summing over dyadic lengths from $\gg1/\ell_+$
up to this maximum gives $O(\ell_+^2)$ per unit time bin:
the shell of scale $B$ costs $O(B\ell_+ e^{-j})$.
For negative times interchange the two axes. A given cylinder has
only one balance time. The distinguished cylinder stays distinguished
under rotation at time zero and is omitted in these estimates.

Integrating over the enlarged set by rotation invariance, the integral
over the original slab of the number of \emph{other} selected
crossings within flow time $D_0$ is therefore
\[
                  O\bigl((D_0+1)\ell_+^2\Phi_k(u)\bigr).
\]
Take $D_0=L^4+2b$. On $R\le L^4$ each ordered pair in the same
return contributes for a whole interval of length $2b$ about the first
crossing to this integral, with normalization $1/\chi$.
On $R>L^4$ the exponential roof tail and the displayed bound on $N$
make the second moment smaller than any power of $u$.
Since $(D_0+1)\ell_+^2=o(1)$ this proves the factorial moment estimate.
Finally,
\[
 h(u)\ge\mathfrak m(N\ge1)\ge
     \mathbb E_{\mathfrak m}N-\tfrac12\mathbb E_{\mathfrak m}[N(N-1)] .
\]
Together with~\eqref{cp:lower} this proves~\eqref{cp:main}.
The count of individual saddles in the volume integral has thus
been retained, while repeated visits in a single return have been
controlled separately.

\subsection{The dimension and the free union}

By~\eqref{cp:main} and positivity of $R_X$, $h$ is regularly varying
at zero of positive index $k-1$. Theorem~\ref{thm:transfer} gives
\[
 k-1-P_{\mathcal R}(u)
 \sim \frac{h(u)}{2\chi}
 \sim\frac{2R_X}{B_k}\,u^{k-1}\log(1/u).
\]
The last factor $1/2$ converting intensity to dimension comes from
projective pressure, not from a choice of orientation.
Each listed component has a Rauzy realization
\cite[Appendix A]{KZ}. The other components have a larger order of
loss by Proposition~\ref{cp:components}; reducible and genus-one
orders give no positive partial mixing. Taking the maximum of the
dimensions over finitely many classes therefore takes the minimum
of the displayed coefficients. This proves the asymptotic
in~\eqref{eq:claim} with~\eqref{eq:constant}. The realizing classes
have no regular marks, so no artificial subdivision is needed.
Finally
\[
 \dim_{\mathrm H}\bigcup_{0<u<1}\mathcal P_k(u)
   =\dim_{\mathrm H}\bigcup_{n\ge2}\mathcal P_k(1/n)
   =\sup_{n\ge2}P_k(1/n)=k-1
\]
by monotonicity of the partial-mixing condition and countable
stability. For the simultaneous conditions monotonicity is not
needed: the dimensions at individual small levels tend to $k-1$,
and the ambient simplex gives the opposite bound.

\subsection{The first three dimension constants}\label{cp:arithmetic}

We give the arithmetic to clarify the distinction between an
unoriented configuration and the oriented saddle count used here.
The relevant volumes from \cite[Table 1]{EMZ} are
\[
\begin{array}{c|ccccc}
 X&\mathcal H(0)&\mathcal H(2)&\mathcal H(1,1)&
 \mathcal H^{\mathrm{hyp}}(4)&\mathcal H^{\mathrm{odd}}(4)\\ \hline
 V_X&\pi^2/3&\pi^4/120&\pi^4/135&
 \pi^6/6720&\pi^6/2430 .
\end{array}
\]
Adding a second numbered regular mark to the torus leaves the volume
unchanged by area disintegration.

For $k=4$ the primitive lattice-vector rate with both orientations
is $2/V_{\mathcal H(0)}=1/\zeta(2)$: unfold a torus with a marked
oriented primitive vector by integrating that vector over the plane
and its companion over one turn, using the area and twist Jacobian
above. For $k=5$, integrating the displacement of the
second mark modulo the lattice gives rate one for either prescribed
order of the two endpoints, hence two in total. Therefore
\[
 C_4=\frac{2}{6}\frac{\pi^2/3}{\pi^4/120}\frac1{\zeta(2)}
     =\frac{80}{\pi^4},\qquad
 C_5=\frac{2}{24}\frac{\pi^2/3}{\pi^4/135}\,2
     =\frac{15}{2\pi^2}.
\]

For $k=6$ the residual component is $\mathcal H(2)$.
The two types in \cite[Example 14.7]{EMZ} are a single loop
without a cylinder, with configuration rate $10/(3\zeta(2))$,
and a cylinder, with rate $5/(3\zeta(2))$.
The former gives the hyperelliptic target by invariance, and a
boundary of the latter gives the odd target by the sector argument
above. Multiply the first rate by two and the second by \emph{four}
(two loops, each with two orientations). Both oriented rates are
thus $20/(3\zeta(2))$. Since $B_6=60$, the two respective coefficients
$2R_X/B_6$ are
\[
 \frac{224}{3\pi^4},\qquad \frac{27}{\pi^4}.
\]
In particular $C_6=27/\pi^4$: at six letters the hyperelliptic
component does not minimize the loss.

\clearpage
\phantomsection
\end{document}